\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH,linktoc=all}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\vr}{vr}
\DeclareMathOperator{\ovr}{ovr}

\newcommand{\ind}{\mathbf1}

\title[Schatten subquotients and semidefinite lifts]{Sharp Schatten subquotient geometry\\and centrally symmetric semidefinite lifts}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{12 December 2026}
\hypersetup{pdftitle={Sharp Schatten subquotient geometry and centrally symmetric semidefinite lifts},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
We determine the sharp volume-ratio profile of every fixed weighted sum of rectangular Schatten spaces throughout $1\le p\le2$, including all subquotients and all output dimensions. The order is $\sqrt{\min\{r,p',1+\log(1+k/r)\}}$, where $k$ is the sum of the shorter block dimensions, and diagonal quotients attain the lower bound for $r\le k$; the remaining range is bounded. For general compact operator spaces, the full variance spectra of individually lifted ellipsoid contacts control every subquotient. Their Schatten-moment consequence replaces the first-trace budget by the best higher moment and applies without a Hilbert--Schmidt hypothesis. We determine the minimum size $2^k$ of centrally symmetric feasible semidefinite lifts of weighted real square trace-class balls, compared with ordinary lifts of size $2k$, and prove quantitative bounds for distorted or asymmetric lifts. Above the Hilbert exponent, the volume of every sum of Hilbert blocks is determined by a gamma formula and the entropy of the block dimensions. We also obtain covariance-optimized Fisher determinants and simultaneous matrix models preserving the trace form.
\end{abstract}
\maketitle
\tableofcontents
\begingroup
\small
\setlength{\LTpre}{10pt}
\setlength{\LTpost}{8pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.28\textwidth}>{\raggedright\arraybackslash}p{.47\textwidth}>{\raggedright\arraybackslash}p{.19\textwidth}@{}}
\caption{The strongest conclusions and their hypotheses. In the first row, $q=p/(p-1)$ and $k$ is the sum of shorter block sides. Every theorem number links to its statement and proof.}\label{tab:front-results}\\
\toprule
Input or hypotheses&Conclusion&Theorem and proof\\
\midrule
\endfirsthead
\toprule
Input or hypotheses&Conclusion&Theorem and proof\\
\midrule
\endhead
Fixed weighted rectangular Schatten blocks, $1\le p\le2$; every $r$-dimensional subquotient&Sharp profile $\sqrt{\min\{r,q,1+\log(1+k/r)\}}$, uniformly down to trace class&\hyperref[thm:Schatten-subquotient-profile]{Theorem~\ref*{thm:Schatten-subquotient-profile}}\\[3pt]
Operator-norm space with largest stable rank $\rho$; every subquotient&Sharp outer-volume bound $C\sqrt{\min\{r,1+\log(1+\rho/r)\}}$&\hyperref[thm:stable-rank-subquotients]{Theorem~\ref*{thm:stable-rank-subquotients}}\\[3pt]
Compact operator source; every subquotient&Full contact-variance spectrum, with the simpler bound $C\sqrt{\min\{r,\inf_{p\ge1}[p+\log_+(\Theta_p/r)]\}}$&\hyperref[VSP-thm:subquotients]{Theorem~\ref*{VSP-thm:subquotients}}\\[3pt]
Centrally symmetric feasible SDP lift; unrestricted auxiliary variables&Exponential obstruction in target volume ratio; minimum central size $2^{\sum d_j}$ for weighted real square trace class&\hyperref[thm:central-lift-volume]{Theorem~\ref*{thm:central-lift-volume}}; \hyperref[thm:block-trace-central-size]{Theorem~\ref*{thm:block-trace-central-size}}\\[3pt]
Complex $r$-dimensional Hilbert--Schmidt space with largest stable rank $\rho$&One matrix model preserves every amplification and the trace form; both sides $O(\varepsilon^{-1}r^2\rho)$&\hyperref[thm:complete-trace-embedding]{Theorem~\ref*{thm:complete-trace-embedding}}\\[3pt]
Hilbert blocks of fixed dimensions; $2\le p\le\infty$&Gamma formula, dimension entropy, and the maximizing and minimizing block dimensions&\hyperref[thm:Hilbert-block-volume]{Theorem~\ref*{thm:Hilbert-block-volume}}; \hyperref[cor:Hilbert-block-majorization]{Corollary~\ref*{cor:Hilbert-block-majorization}}\\[3pt]
Fixed real/complex trace-class blocks; arbitrary aspect ratios&Complete quotient profile in every output dimension, with diagonal lower examples&\hyperref[thm:rectangular-sharp-profile]{Theorem~\ref*{thm:rectangular-sharp-profile}}\\[3pt]
An entire matrix pencil; prescribed accuracy $\varepsilon$&Both norms and every mixed Gram product retained with side count $O(\varepsilon^{-2}(r+\rho))$&\hyperref[thm:stable-rank-compression]{Theorem~\ref*{thm:stable-rank-compression}}; \hyperref[thm:uniform-pencil-products]{Theorem~\ref*{thm:uniform-pencil-products}}\\[3pt]
Distorted cross-polytope lifts; quantified asymmetry&Necessary asymmetry of small lifts and matching exponential approximation scale&\hyperref[thm:lift-asymmetry]{Theorem~\ref*{thm:lift-asymmetry}}; \hyperref[prop:crosspolytope-approx-upper]{Proposition~\ref*{prop:crosspolytope-approx-upper}}\\[3pt]
Gaussian matrix series with a variance trace bound&Small-ball probability at every positive exponential target, using effective variance rank&\hyperref[RRS-thm:hereditary]{Theorem~\ref*{RRS-thm:hereditary}}\\[3pt]
Original John-normalized pencil and its Gram matrix&Fisher determinant bound, unique optimal covariance and semidefinite KKT certificate&\hyperref[SVR-thm:determinant]{Theorem~\ref*{SVR-thm:determinant}}; \hyperref[thm:optimized-det]{Theorem~\ref*{thm:optimized-det}}\\
\bottomrule
\end{longtable}
\endgroup

\section{Introduction}
The volume geometry of a matrix space can change under sections and
quotients, while a matrix representation can introduce arbitrarily many
auxiliary coordinates. We determine the sharp volume profile throughout
the subquotient class of every fixed rectangular Schatten block space
when $1\le p\le2$. For an operator-norm space, the same argument
depends only on its largest stable rank. This gives representation
obstructions which survive every projection of a centrally symmetric
spectrahedral feasible set.

Reis's question asks whether every full-dimensional image of the
$d\times d$ trace-class unit ball in $\R^d$ has bounded volume
ratio~\cite[Section~7, Conjecture~1]{R27-ReisZonotopes}. The September
proof~\cite[Section~9]{Ercan} established the rectangular estimate
$C\sqrt{1+\min(a,b)/r}$ and a quotient-specific Fisher determinant.
The sharp subquotient theorem below includes that conjecture and
determines the dependence on every output dimension, every aspect
ratio and every exponent down to trace class.

A subquotient is a quotient $F/G$ of one linear subspace by another, with its quotient norm. Any finite sequence of subspaces and quotients has this form. The bounds below depend on the original representing matrix space and the final dimension; intermediate dimensions and the number of operations do not enter.

For a symmetric convex body $L\subset\R^r$ with nonempty interior, let $E_L$ and $E_L^{\rm out}$ denote its John and L\"owner ellipsoids. Write
\[
 \vr(L)=\left(\frac{|L|}{|E_L|}\right)^{1/r},\qquad
 \ovr(L)=\left(\frac{|E_L^{\rm out}|}{|L|}\right)^{1/r}.
\]
Both quantities are invariant under invertible linear maps. All quotient dimensions are real dimensions. The nuclear norm $\|\cdot\|_*$ is the sum of singular values, and $B_X$ denotes the unit ball of a normed space $X$. Trace/operator duality identifies the polar of a trace-class quotient with an operator-norm section.

\begin{maintheorem}[The complete Schatten subquotient profile]
\label{thm:main-Schatten-subquotients}
Let $1\le p\le2$, $q=p/(p-1)$, and $q=\infty$ at $p=1$. Let
\[
 \begin{gathered}
 Y_p=\bigoplus_j M_{a_j,b_j}(\mathbb F_j),\qquad
 \|z\|_{Y_p}=\left(\sum_jw_j\|z_j\|_{S_p}^p\right)^{1/p},\\
 w_j>0,\quad \mathbb F_j\in\{\R,\mathbb C\},\qquad
 k=\sum_j\min(a_j,b_j).
 \end{gathered}
\]
For every $1\le r\le\dim_{\R}Y_p$,
\[
 \sup_{\substack{X\text{ a subquotient of }Y_p\\\dim_{\R}X=r}}
 \vr(B_X)\asymp\sqrt{\min\{r,q,1+\log(1+k/r)\}}.
\]
Every such $X$ has the same upper bound for $\ovr(B_{X^*})$.
The constants are universal in $p$, the aspect ratios, all positive
weights and the number of blocks. Diagonal quotients attain the
lower order when $r\le k$. Real symmetric and complex Hermitian
blocks, and finite-sided Hilbert-space blocks, satisfy the same result.
\end{maintheorem}

Theorem~\ref{thm:Schatten-subquotient-profile} gives the complete proof.
Sparse L\"owner contacts are lifted individually through the quotient.
An anticommutator normalization then has variance trace bounded by
twice the sum of the shorter block dimensions. Retaining that trace
in Sra's exponential Gaussian estimate~\cite[Appendix~B]{SraDet2026}
produces the finite-budget logarithm. Classical Schatten smoothness
gives the $q$ branch~\cite{BCL}. Explicit $\ell_p$ sums of coordinate
cubes provide the matching lower examples, with their John ellipsoids
and volumes calculated in Lemma~\ref{lem:lp-cube-sum}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,scale=1.35,transform shape]
\begin{scope}[scale=1.45,x={(1cm,0cm)},y={(.34cm,.45cm)},z={(0cm,.72cm)}]
\draw[gray!60] (1,0,1)--(0,1,1)--(-1,0,1)--(0,-1,1)--cycle;
\draw[gray!60] (1,0,-1)--(0,1,-1)--(-1,0,-1)--(0,-1,-1)--cycle;
\foreach \x/\y in {1/0,0/1,-1/0,0/-1}{
 \draw[gray!60] (\x,\y,-1)--(\x,\y,1);
 \draw[Teal!65,dashed] (\x,\y,0)--(0,0,0);
}
\fill[Coral] (1,0,.7) circle (.035) node[right] {$A_1$};
\fill[Coral] (-1,0,-.25) circle (.035) node[left] {$A_2$};
\fill[Coral] (0,1,-.6) circle (.035) node[right] {$A_3$};
\fill[Coral] (0,-1,.5) circle (.035) node[left] {$A_4$};
\node[align=center,text width=3.6cm] at (0,0,1.95) {Four individual\\contact lifts};
\node[align=center] at (0,0,-1.9) {$q(A_i)=u_i,\quad\|A_i\|\le1$};
\end{scope}
\draw[-{Latex},thick,Blue] (1.95,0)--(3.70,0)
 node[midway,above] {$q$};
\begin{scope}[shift={(5.20,0)},scale=1.25]
\fill[Teal!10] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\draw[Blue] (0,0) circle (1);
\draw[Teal,thick] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\fill[Coral] (1,0) circle (.035) node[right] {$u_1$};
\fill[Coral] (-1,0) circle (.035) node[left] {$u_2$};
\fill[Coral] (0,1) circle (.035) node[above] {$u_3$};
\fill[Coral] (0,-1) circle (.035) node[below] {$u_4$};
\node[align=center,text width=4.2cm] at (0,1.7) {Projected body in\\L\"owner position};
\node[align=center] at (0,-1.65) {$\frac12\sum_{i=1}^4u_iu_i^{\mathsf T}=I_2$};
\end{scope}
\end{tikzpicture}
\caption{Sparse contacts are lifted separately inside the unit ball of
the representing space. The displayed lifts need not be the values of
a linear section: the two lifts of opposite contacts may have different
heights. The Gaussian covariance is computed after projection, where it
is the retained contact covariance. This permits arbitrary
quotients without paying for a linear right inverse.}
\label{fig:individual-contact-lifts}
\end{figure}

For fixed $1<p\le2$, bounded volume ratio is classical in the uniformly
convex subquotient class~\cite{GordonJungeLp,KlartagMilmanTwoConvex}.
The finite-dimensional dependence above is uniform through the
trace-class endpoint. Its $q$ branch becomes active when the ratio
$k/r$ is exponential in $q$. The previous rectangular quotient theorem
is the following endpoint statement, whose original proof is retained. Above $p=2$, Theorem~\ref{thm:Hilbert-block-volume} computes the volume ratio of every $\ell_p$ sum of Hilbert blocks. Its entropy formula produces spaces with identical dimension and shorter-side budget whose extremal volume ratios differ without bound; see Corollary~\ref{cor:upper-Schatten-budget-insufficient}.

\begin{corollary}[The complete rectangular quotient profile]
\label{thm:main-rectangular-profile}
Let
\[
 X=\bigoplus_{j=1}^{\ell}M_{a_j,b_j}(\mathbb F_j),\qquad
 \|z\|_X=\sum_jw_j\|z_j\|_*,\quad
 w_j>0,\quad\mathbb F_j\in\{\R,\mathbb C\},
 \qquad k=\sum_j\min(a_j,b_j).
\]
For every $1\le r\le\dim_{\R}X$,
\begin{equation}\label{eq:main-rectangular-profile}
 \sup_{M:X\twoheadrightarrow\R^r}\vr(MB_X)
 \asymp \sqrt{\min\{r,1+\log(1+k/r)\}},
\end{equation}
with universal comparison constants. Each quotient also satisfies the stated upper bound for the outer volume ratio of its polar. The constants are independent of all aspect ratios, block counts and positive weights. Diagonal quotient maps attain the lower order when $r\le k$. The same conclusion holds with real symmetric or complex Hermitian square blocks, and for finite weighted sums of Hilbert-space trace-class blocks having one finite-dimensional side.
\end{corollary}

Theorem~\ref{thm:rectangular-sharp-profile} and Corollary~\ref{cor:Hilbert-rectangular-profile} give the proof, including the dimension range for Hilbert-space blocks. The lower bound comes from explicit $\ell_1$ sums of coordinate cubes. Gluskin's polyhedral theorem already gives the corresponding upper order for quotients of $B_1^k$~\cite[p.~86 and Theorem~2]{Gluskin}. Corollary~\ref{thm:main-rectangular-profile} extends this dependence to every quotient of each rectangular trace-class space and each fixed weighted block sum.

For a real matrix space $E$, its largest stable rank is
\[
 \rho(E)=\sup_{0\ne A\in E}\frac{\|A\|_F^2}{\|A\|_{\op}^2}.
\]
It is the supremum over all linear combinations in $E$. For a rectangular space it is at most the shorter side, and it can be substantially smaller.

\begin{maintheorem}[Sharp volume geometry from the entire pencil's stable rank]
\label{thm:main-stable-rank-profile}
Let $E$ be a real operator-norm matrix space, let $X$ be any
$r$-dimensional subquotient of $E$, and put $K=B_X$. Then
\begin{equation}\label{eq:main-stable-rank-profile}
 \vr(K^\circ)\le\ovr(K)
 \le C\sqrt{\min\{r,1+\log(1+\rho(E)/r)\}}.
\end{equation}
For every $r\ge1$ and $\rho\ge1$, the supremum of $\ovr(K)$ over
this class with $\rho(E)\le\rho$ has the same order; direct matrix
subspaces already attain the lower bound. In particular, the theorem
applies to $K=\{x:\|A(x)\|_{\op}\le1\}$ for every injective pencil
$A:\R^r\to E$. The upper bound extends to real spaces of complex
matrices and to spaces of Hilbert--Schmidt operators with the same
uniform largest stable rank.
\end{maintheorem}

The full spectral statement is Theorem~\ref{VSP-thm:subquotients}. For an operator-norm source $E$, set $\Theta_p(E)=\sup_{\|A\|\le1}\tr|A|^{2p}$. Every $r$-dimensional subquotient satisfies
\begin{equation}\label{VSP-eq:front-moment}
 \ovr(B_X)\le C\sqrt{\min\left\{r,
 \inf_{p\ge1}\bigl[p+\log_+(\Theta_p(E)/r)\bigr]\right\}}.
\end{equation}
Its stronger form keeps the complete variance spectrum of each lifted contact family. A finite coefficient remainder makes that form available even when no Schatten moment is finite. The theorem therefore extends the geometric argument beyond Hilbert--Schmidt representations.

The direct section proof in Theorems~\ref{thm:stable-rank-volume} and~\ref{thm:sharp-stable-rank-profile} has two geometric steps. Theorem~\ref{thm:stable-rank-subquotients} extends it to every subquotient by lifting only the finitely many contact points. First, Gaussian left and right multipliers embed the whole coefficient space into matrices with $O(r+\rho(E))$ rows and columns, with universal norm distortion. The same multipliers retain its Frobenius Gram matrix up to universal Loewner factors. Second, Batson--Spielman--Srivastava sparsification selects between $r$ and $4r$ John contacts. Their matrix images have bounded operator norm, so Kathuria's optimal matrix discrepancy theorem gives the Gaussian lower probability required for the outer-volume estimate. Anderson's inequality passes this probability through the retained contact covariance. The matrix size then enters only through $1+\log(1+\rho(E)/r)$.

The compression also admits arbitrary accuracy. Theorem~\ref{thm:uniform-pencil-products} retains every mixed Gram product on the coefficient space with additive spectral error $\varepsilon\|A\|_{\op}\|B\|_{\op}$ using $O(\varepsilon^{-2}(r+\rho))$ rows. It gives a two-sided embedding preserving both squared operator and Frobenius norms within $1\pm\varepsilon$ at that same side scale. The fixed-matrix Gaussian ingredients are classical~\cite{HMT,CNW}; a constant-radius net makes them hold for the entire pencil. Example~\ref{ex:equal-Gram-volume} shows that equal coefficient Frobenius Gram matrices can coexist with outer volume ratios differing by order $\sqrt r$.

Theorem~\ref{thm:main-stable-rank-profile} has a converse interpretation for direct matrix representations. If a symmetric body $K$ admits such a representation with distortion $D$ and largest stable rank $\rho$, then
\[
 \rho\ge r\left[\exp\left(\frac{\ovr(K)^2}{C^2D^2}-1\right)-1\right]_+.
\]
In particular, bounded-distortion direct operator-norm representations of $\ell_1^r$ require exponentially large stable rank. Corollary~\ref{cor:representation-stable-rank} retains the complete distortion range. The concluding section compares this consequence with the classical ambient-size obstruction and states the polynomial-image theorem that controls every singular value of a pencil.

\begin{maintheorem}[The cost of central symmetry in a semidefinite lift]
\label{thm:main-central-lifts}
Let $K\subset\R^r$ be a symmetric convex body. If a spectrahedral
lift has a centrally symmetric feasible set, its normalized pencil
has largest stable rank $\rho$, and its image represents $K$ within
distortion $D$, then
\[
 \ovr(K)\le CD\sqrt{\min\{r,1+\log(1+\rho/r)\}}.
\]
The number of auxiliary variables is unrestricted. For
\[
 Z=\bigoplus_{j=1}^{\ell}M_{d_j}(\R),\qquad
 \|z\|_Z=\sum_jw_j\|z_j\|_*,\qquad w_j>0,\qquad k=\sum_jd_j,
\]
the minimum size of an centrally symmetric feasible LMI lift
of $B_Z$ is $2^k$. There is an ordinary lift of size $2k$.
In particular, the minimum central sizes for $B_1^r$ and the real
$d\times d$ nuclear-norm ball are $2^r$ and $2^d$.
\end{maintheorem}

Lemma~\ref{lem:central-LMI-normalization} reduces every such lift,
including unbounded ones, to a quotient of an operator-norm matrix
space. Proposition~\ref{prop:exact-central-lift-size} uses the classical
projectivity of $\ell_1$ and the facet-degree obstruction. The direct
nuclear-norm representation of size $2^d$ is due to
Saunderson--Parrilo--Willsky~\cite[Theorems~1.2 and~1.4]{SPWRotation}.
The result extends its optimality to every centrally symmetric feasible
lift. Theorem~\ref{thm:block-trace-central-size} combines the direct
pencils by a Kronecker sum and proves the minimum-size statement for every
weighted real square block sum. Ordinary lifts have sizes $2r$ and
$2d$ in the two basic examples
\cite[Example~1.1]{FawziEtAlLifts}\cite[Example~1.5]{SPWRotation}.
Theorem~\ref{thm:lift-asymmetry} quantifies the asymmetry that small
lifts must have. The companion~\cite[Theorems~A--B]{ErcanLifts}
determines the joint logarithmic lift-size profile for the
cross-polytope and obtains an entropy regularizer and a
martingale-type bound for every symmetric target. The two volume
estimates are combined after Theorem~\ref{thm:lift-asymmetry}.
Central symmetry of the feasible set is distinct
from equivariance of a lift under a symmetry group of its output.

Matrix amplification asks for one representation to preserve every
block-matrix norm, with no bound on the level. The trace form imposes
an additional compatibility condition.

\begin{maintheorem}[Complete matrix models with the original trace form]
\label{thm:main-complete-trace}
Let $E$ be a complex $r$-dimensional space of Hilbert--Schmidt
operators between arbitrary Hilbert spaces, and let $\rho$ be its
largest stable rank. For $0<\varepsilon<1$, there is a linear map
$T:E\to M_{s,t}(\mathbb C)$ with
$s,t\le C\varepsilon^{-1}r^2\rho$ such that, for every $k\ge1$,
\[
 (1-\varepsilon)\|X\|_{\op}\le\|T^{(k)}X\|_{\op}\le\|X\|_{\op},
 \qquad \|T^{(k)}X\|_F=\|X\|_F
 \quad(X\in M_k(E)).
\]
The norm comparison passes to every matrix-level subquotient.
Some diagonal spaces require both target sides to be of order at
least $r\rho$ for any trace-preserving complete contraction.
\end{maintheorem}

Theorem~\ref{thm:complete-trace-embedding} proves the embedding by
spectral truncation and a trace-restoring block. Its input is the
given Hilbert--Schmidt representation, whose ambient Hilbert spaces
may be infinite dimensional. Proposition~\ref{prop:amplified-stable-rank-obstruction}
gives the lower bound by a Clifford amplification.
The scalar side count $O(r+\rho)$ and the complete side count
therefore have different sharp obstructions.

The lower Schatten range has a profile which depends only on output
dimension and the sum of the shorter block sides. The next result
identifies why those parameters cease to suffice above two.

\begin{maintheorem}[Dimension entropy above the Hilbert exponent]
\label{thm:main-Hilbert-entropy}
For $2\le p\le\infty$, let
$Y_p=(\bigoplus_{j=1}^k\ell_2^{n_j})_p$, where
$r=\sum_jn_j$, and put $\lambda_j=n_j/r$.
Its John ellipsoid is $B_2^r$ and
\[
 \vr(B_{Y_p})^r=
 \frac{\Gamma(1+r/2)}{\Gamma(1+r/p)}
 \prod_{j=1}^k\frac{\Gamma(1+n_j/p)}{\Gamma(1+n_j/2)}.
\]
Uniformly in the exponent and all block dimensions,
$\log\vr(B_{Y_p})=(1/2-1/p)H(\lambda)+O(1)$, where
$H(\lambda)=\sum_j\lambda_j\log(1/\lambda_j)$.
For every fixed $p>2$, spaces with identical $r$ and $k$ can have
volume ratios differing by an unbounded factor. At fixed $r$ and $k$,
balanced block dimensions maximize the volume ratio, and
$(r-k+1,1,\ldots,1)$ minimizes it. For $p>2$, these extremizers are
unique up to permutation.
\end{maintheorem}

Theorem~\ref{thm:Hilbert-block-volume} gives the gamma formula and
the explicit error term; Corollary~\ref{cor:Hilbert-block-majorization}
gives the extremizers. The rank-one rectangular examples show
that any general upper-range profile must retain information about
the distribution of block dimensions.

\paragraph{Analytic estimates and individual covariance geometry.}
The September theorem~\cite[Theorem~8.7]{Ercan} has logarithmic power $3/2$. Song--Zhang's September 21 version already gives a linear ambient logarithm and integrates independent derivative directions through completely positive maps~\cite[Proposition~5.1, Lemma~6.16]{SongZhang}. Their Section~8.13 retains variance trace in the barrier estimates. Theorem~\ref{RRS-thm:hereditary} gives the effective-rank formulation with the variance trace also retained at the diagonal endpoint, uniformly in the effective-rank to coefficient-count ratio. Its full proof remains in Section~\ref{RRS-sec:hereditary}.

The Fisher determinant from September~\cite[Theorems~9.1 and~9.3]{Ercan}, together with its covariance optimization, can improve a universal profile for an individual quotient. The optimized determinant has a unique positive-definite minimizer and a semidefinite KKT certificate. These results concern the original John-normalized pencil and remain part of the paper.

\FloatBarrier
\section{Sparse contact decompositions and sharp quotient bounds}
\label{sec:sparse-contacts}
The coefficient matrices in a John-normalized pencil can have large individual operator norm. Its contact matrices have operator norm at most one. Spectral sparsification selects only linearly many contacts while retaining a comparable Gaussian covariance. This makes the optimal rectangular matrix-discrepancy estimate applicable at the quotient dimension.

For $m\ge1$ and $D\ge1$, write
\[
 \mathcal L_m(D)=1+\log\frac{2\max\{m,D\}}m.
\]
The following is the Gaussian consequence of Kathuria's theorem already used in the companion Schatten manuscript. We give the deduction to specify the coefficient count and normalization.

\begin{lemma}[Gaussian consequence of rectangular matrix discrepancy]
\label{lem:optimal-Gaussian}
There are universal $C_0,c_0>0$ such that every family $C_1,\ldots,C_m\in\Sym_D(\R)$ satisfies
\begin{equation}\label{eq:optimal-Gaussian}
 \gamma_m\left\{z:\left\|\sum_{j=1}^m z_jC_j\right\|_{\op}
 \le C_0\sqrt{m\mathcal L_m(D)}\max_j\|C_j\|_{\op}\right\}
 \ge e^{-c_0m}.
\end{equation}
\end{lemma}
\begin{proof}
The zero family is immediate; normalize the maximum operator norm to one. Kathuria's theorem~\cite[Theorem~1.1]{Kathuria} gives discrepancy at most $C\sqrt{k\mathcal L_k(D)}$ for every subfamily of size $k$. The function $k\mapsto k\mathcal L_k(D)$ is increasing: its derivative is $\log(2D/k)>0$ below $D$, and it is linear above $D$. Thus all subfamilies have discrepancy at most $C\sqrt{m\mathcal L_m(D)}$.

We use the following precise implication from Reis--Rothvoss~\cite[Remark~3]{R19-RR}: if a symmetric convex body $J\subset\R^m$ contains, for every $S\subset[m]$, a vector in $\{-1,1\}^S\times\{0\}^{[m]\setminus S}$, then $\gamma_m(J)\ge e^{-c_0m}$ for a universal $c_0$. Apply it to the discrepancy body intersected with $[-2,2]^m$. Every hereditary signing witness belongs to this bounded convex body, including when the pencil has a kernel. Its probability lower bound holds for the original discrepancy set by inclusion. Kathuria states this Gaussian deduction explicitly after Theorem~1.1. Rescaling proves~\eqref{eq:optimal-Gaussian}.
\end{proof}

\begin{lemma}[A sparse John contact decomposition]
\label{lem:sparse-John}
Let $L\subset\R^r$ be a symmetric convex body with John ellipsoid $B_2^r$, and put $K=L^\circ$. There exist $m$ contacts $u_1,\ldots,u_m\in K\cap S^{r-1}$ and positive weights $w_j$ such that
\begin{equation}\label{eq:sparse-John}
 r\le m\le4r,\qquad
 I_r\preceq S:=\sum_{j=1}^m w_ju_ju_j^{\mathsf T}\preceq9I_r,
 \qquad 0<w_j\le9.
\end{equation}
\end{lemma}
\begin{proof}
John's theorem gives contacts $u_\ell$ and weights $c_\ell>0$ with $\sum_\ell c_\ell u_\ell u_\ell^{\mathsf T}=I_r$. Apply the Batson--Spielman--Srivastava sparsification theorem~\cite[Theorem~3.1]{BSS} with sparsity parameter $4$ to the vectors $\sqrt{c_\ell}u_\ell$. After multiplying its weights by the reciprocal of the lower spectral bound, the new covariance lies between $I_r$ and $9I_r$ and has at most $4r$ nonzero summands. Its rank is $r$, so there are at least $r$ such summands. Each positive summand is at most $S\preceq9I_r$. Testing it on the unit vector $u_j$ gives $w_j\le9$.
\end{proof}

\begin{theorem}[Gaussian estimates and subquotient volume]
\label{thm:Gaussian-subquotient-transfer}
Let $E$ be a finite-dimensional real normed space and let $r\ge1$.
Suppose that, for every integer $r\le m\le4r$ and every
$a_1,\ldots,a_m\in B_E$,
\[
 \mathbb P\left\{\left\|\sum_{i=1}^m g_i a_i\right\|_E
                   \le R_m\right\}\ge e^{-bm},
\]
where $b\ge0$, $R_m>0$, and the $g_i$ are independent standard
Gaussians. Every $r$-dimensional subquotient $X$ of $E$ satisfies
\[
 \vr(B_{X^*})\le\ovr(B_X)
 \le\min\left\{\sqrt r,\,
       3\sqrt e\,e^{4b}
          \max_{r\le m\le4r}\frac{R_m}{\sqrt r}\right\}.
\]
The statement also holds in a normed space with approximately
optimal quotient lifts, provided the Gaussian hypothesis holds on
each finite-dimensional span of the selected vectors.
\end{theorem}
\begin{proof}
Write $X=F/G$ and put $K=B_X$ in L\"owner position. By
Lemma~\ref{lem:sparse-John}, there are $r\le m\le4r$ contacts
$u_i\in K\cap S^{r-1}$ and positive weights $w_i\le9$ with
$I\preceq S=\sum_iw_iu_iu_i^{\mathsf T}\preceq9I$.
Lift $u_i$ separately to $a_i\in B_F$.
The hypothesis applied to $\sqrt{w_i}a_i/3$ gives
\[
 \mathbb P\left\{\sum_i\sqrt{w_i}g_i u_i\in3R_mK\right\}
 \ge e^{-bm}.
\]
The projected sum has covariance $S$. Anderson's inequality and
$S\succeq I$ imply $\gamma_r(3R_mK)\ge e^{-bm}$.
Since the maximum standard Gaussian density is $(2\pi)^{-r/2}$,
\[
 |K|^{1/r}\ge \frac{\sqrt{2\pi}}{3R_m}e^{-bm/r}.
\]
Divide $|B_2^r|^{1/r}\le\sqrt{2\pi e/r}$ by this bound and use
$m/r\le4$. John's containment gives $\ovr(K)\le\sqrt r$,
and Blaschke--Santal\'o gives the assertion for the polar.
If an optimal lift is unavailable, take lifts of norm at most
$1+\eta$, apply the same argument to their finite span, and let
$\eta\downarrow0$.
\end{proof}

The hypothesis concerns Gaussian sums of only $O(r)$ unit vectors.
The dimension of the source, the dimension of a quotient kernel and
the number of preceding sections or quotients do not enter.

\begin{theorem}[Outer volume of an operator-norm section]
\label{thm:sparse-contact-volume}
Let $B_1,\ldots,B_r\in\Sym_D(\R)$ be linearly independent and let
\[
 K=\left\{x\in\R^r:\left\|\sum_i x_iB_i\right\|_{\op}\le1\right\}.
\]
Then
\begin{equation}\label{eq:sparse-contact-volume}
 \ovr(K)\le C\sqrt{\min\{r,\,1+\log(1+D/r)\}}.
\end{equation}
Consequently every symmetric body whose polar has such a representation satisfies the same upper bound for its volume ratio.
\end{theorem}
\begin{proof}
An invertible change of quotient coordinates puts $L=K^\circ$ in John position. It preserves both the representation size $D$ and outer volume ratio. Write $B(x)=\sum_i x_iB_i$ in the new coordinates. Use Lemma~\ref{lem:sparse-John} and put
\[
 C_j=\sqrt{w_j}\,B(u_j),\qquad
 X=\sum_{j=1}^m\sqrt{w_j}\,g_ju_j\sim N(0,S).
\]
Because $u_j\in K$, we have $\|C_j\|_{\op}\le\sqrt{w_j}\le3$. Lemma~\ref{lem:optimal-Gaussian} therefore gives
\[
 \mathbb P\{X\in RK\}\ge e^{-c_0m},\qquad
 R=3C_0\sqrt{m\mathcal L_m(D)}.
\]
No coefficient-count padding is needed: the count satisfies $r\le m\le4r$. It follows directly that
\[
 m\mathcal L_m(D)
 \le4r\left[1+\log\frac{2\max\{r,D\}}r\right].
\]
Since $S\succeq I_r$, write $X=G+Z$ with independent centered Gaussians of covariances $I_r$ and $S-I_r$. Anderson's Gaussian translation inequality~\cite{Anderson} gives
\[
 \mathbb P\{X\in RK\}
 =\mathbb E_Z\gamma_r(RK-Z)\le\gamma_r(RK).
\]
This direction of comparison is needed: the larger covariance already gives the lower probability bound. Therefore
\begin{equation}\label{eq:sparse-contact-mass}
 \gamma_r\left(C_1\sqrt{r\mathcal L_r(D)}\,K\right)
 \ge e^{-4c_0r}.
\end{equation}
The maximum Gaussian density is $(2\pi)^{-r/2}$, so~\eqref{eq:sparse-contact-mass} implies
\[
 |K|^{1/r}\ge
 \frac{\sqrt{2\pi}\,e^{-4c_0}}{C_1\sqrt{r\mathcal L_r(D)}}.
\]
The L\"owner ellipsoid of $K$ is $B_2^r$, and $|B_2^r|^{1/r}\le\sqrt{2\pi e/r}$. Hence $\ovr(K)\le C\sqrt{\mathcal L_r(D)}\le C'\sqrt{1+\log(1+D/r)}$. John's containment gives the independent upper bound $\sqrt r$. Finally, the symmetric Blaschke--Santal\'o inequality gives $\vr(K^\circ)\le\ovr(K)$.
\end{proof}

\paragraph{Representation and intrinsic supports.}
Theorem~\ref{thm:sparse-contact-volume} applies to every real symmetric operator-norm representation of the same body. Thus its size can be minimized over those representations; this is an infimum over positive integers and is attained whenever any such representation exists. No claim about ordinary spectrahedral \emph{lifts} is made, because a projection can change the representation class.

For a rectangular pencil $A(x)=\sum_i x_iA_i$ with $A_i:\mathbb F^b\to\mathbb F^a$, define
\begin{equation}\label{eq:joint-supports}
 E=\operatorname{span}_{\mathbb F}\{\operatorname{ran}A_i:1\le i\le r\},
 \qquad
 F=\operatorname{span}_{\mathbb F}\{\operatorname{ran}A_i^*:1\le i\le r\}.
\end{equation}
Every $A_i$ vanishes on $F^\perp$ and takes values in $E$. Compression to $F\to E$ preserves every operator norm in the pencil. Put $e=\dim_{\mathbb F}E$, $f=\dim_{\mathbb F}F$. The symmetric dilation has size $e+f$ in the real case, and its realification has size $2(e+f)$ in the complex case. These joint dimensions are unchanged by a nonsingular change of coefficient coordinates and ignore redundant ambient rows and columns.

\begin{corollary}[Rectangular quotients with compressed supports]
\label{cor:compressed-quotient}
Let $M:\mathbb F^{a\times b}\to\R^r$ be a surjective real linear map and put $L=MB_{S_1}$. Take $E,F$ from~\eqref{eq:joint-supports} for the adjoint pencil, using the real Hilbert--Schmidt pairing when $\mathbb F=\mathbb C$. With $D=e+f$ for real matrices and $D=2(e+f)$ for complex matrices,
\begin{equation}\label{eq:compressed-quotient}
 \vr(L)\le\ovr(L^\circ)
 \le C\sqrt{\min\{r,1+\log(1+D/r)\}}.
\end{equation}
One may always use $D=a+b$ in the real case and $D=2(a+b)$ in the complex case. If $k=\min(a,b)$, the joint-support compression also gives $D\le (r+1)k$ in the real case and $D\le2(r+1)k$ in the complex case.
\end{corollary}
\begin{proof}
Trace/operator duality gives $L^\circ=\{x:\|M^*x\|_{\op}\le1\}$. Compression and dilation produce the real symmetric representation just described, so Theorem~\ref{thm:sparse-contact-volume} applies. If $b=k\le a$, then $f\le k$ and $e\le\sum_i\rank A_i\le rk$; the other case is identical after taking adjoints.
\end{proof}

Common-support compression gives the bound $C\sqrt{\log(2k)}$ independently of the longer side. Section~\ref{sec:stable-rank-sections} then compresses the entire coefficient space up to universal distortion, giving the sharp shorter-side square-root logarithm. The trace-sensitive interpolation and Fisher estimates retain additional information about the original pencil.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\node[draw=Blue,fill=Blue!5,align=center,minimum width=3.2cm,minimum height=1.0cm] (john) at (-5.2,0) {John contacts $u_j$\\$\|B(u_j)\|_{\op}\le1$};
\node[draw=Teal,fill=Teal!6,align=center,minimum width=3.3cm,minimum height=1.0cm] (sparse) at (0,0) {$r\le m\le4r$\\$I\preceq\sum w_ju_ju_j^{\mathsf T}\preceq9I$};
\node[draw=Purple,fill=Purple!5,align=center,minimum width=3.3cm,minimum height=1.0cm] (mass) at (5.2,0) {Gaussian mass $e^{-Cr}$\\radius $C\sqrt{r\mathcal L_r(D)}$};
\draw[-{Latex},thick,Teal] (john)--node[above] {BSS} (sparse);
\draw[-{Latex},thick,Purple] (sparse)--node[above,align=center] {Kathuria\\and Anderson} (mass);
\node[align=center] at (0,-1.35) {$w_j\le9$ bounds each contact coefficient;\quad $S\succeq I$ transfers its Gaussian mass.};
\end{tikzpicture}
\caption{The quotient dimension controls the number of Gaussian coefficients after contact sparsification. The covariance and individual coefficient bounds are both retained. This is the step that changes the square quotient estimate to the sharp square-root logarithm.}\label{fig:sparse-contacts}
\end{figure}

\section{Diagonal quotients attain the complete dimension dependence}
\label{sec:sharp-examples}
For a finite-dimensional real normed space $X$ and $1\le r\le\dim_{\R}X$, define
\begin{equation}\label{eq:quotient-profile}
 \mathcal V_X(r)=
 \sup\{\vr(MB_X):M:X\to\R^r\text{ is surjective and real linear}\}.
\end{equation}
The following explicit computation gives the lower bound. It uses only coordinate cubes and their $\ell_1$ sum; no probabilistic lower construction is required.

\begin{lemma}[Volume ratio of an $\ell_1$ sum of cubes]
\label{lem:cube-sum}
Let $b_1,\ldots,b_m$ be positive integers with $\sum_jb_j=r$, and set
\[
 L=\left\{(x^{(1)},\ldots,x^{(m)}):
 \sum_{j=1}^m\|x^{(j)}\|_\infty\le1\right\},
 \qquad x^{(j)}\in\R^{b_j}.
\]
Its John ellipsoid and volume are
\begin{align}
 E_L&=\left\{x:\sum_{j=1}^m\frac r{b_j}\|x^{(j)}\|_2^2\le1\right\},
 \label{eq:cube-sum-John}\\
 |L|&=\frac{2^r\prod_{j=1}^m b_j!}{r!}.
 \label{eq:cube-sum-volume}
\end{align}
Consequently
\begin{equation}\label{eq:cube-sum-ratio}
 \vr(L)=
 \left[\frac{2^r}{r!\,|B_2^r|}
 \prod_{j=1}^m b_j!\left(\frac r{b_j}\right)^{b_j/2}\right]^{1/r}
 \ge c\prod_{j=1}^m b_j^{b_j/(2r)}.
\end{equation}
Moreover, $L$ is a linear image of $B_1^N$, where
\begin{equation}\label{eq:cube-sum-count}
 N=\sum_{j=1}^m2^{b_j-1}.
\end{equation}
\end{lemma}
\begin{proof}
Uniqueness of the John ellipsoid and the coordinate sign changes and within-block permutations force its covariance matrix to be block diagonal with blocks $q_jI_{b_j}$, where $q_j>0$. For this ellipsoid,
\[
 \sup_{x\in E}\sum_j\|x^{(j)}\|_\infty
 =\sqrt{\sum_jq_j}.
\]
The upper bound follows from Cauchy--Schwarz and $\|x^{(j)}\|_\infty\le\|x^{(j)}\|_2$; equality uses one coordinate in each block. Hence inclusion in $L$ is equivalent to $\sum_jq_j\le1$. Maximizing $\prod_jq_j^{b_j/2}$ gives $q_j=b_j/r$ and proves~\eqref{eq:cube-sum-John}.

The cube of radius $t_j$ in block $j$ has volume $2^{b_j}t_j^{b_j}$. Integrating over $t_j\ge0$, $\sum_jt_j\le1$, gives the Dirichlet integral
\[
 |L|=2^r\int_{\sum t_j\le1}\prod_j b_jt_j^{b_j-1}\,dt
 =\frac{2^r\prod_jb_j!}{r!}.
\]
This proves the ratio. Using $b!\ge(b/e)^b$, $r!\le r^r$ and $|B_2^r|^{1/r}\le\sqrt{2\pi e/r}$ gives the lower estimate in~\eqref{eq:cube-sum-ratio} with a universal positive $c$.

Finally, $L$ is the convex hull of the block cubes embedded in their coordinate subspaces. Choose one representative from every antipodal pair of vertices in every block cube. Their total number is~\eqref{eq:cube-sum-count}. The linear map whose columns are these representatives sends $B_1^N$ onto $L$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=2]
\draw[->,gray] (-1.2,0)--(1.3,0) node[right] {$x_1$};
\draw[->,gray] (0,-1.15)--(0,1.25) node[above] {$x_3$};
\fill[Blue!6] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\draw[Blue,thick] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\draw[Teal,thick] (0,0) ellipse [x radius={sqrt(2/3)},y radius={sqrt(1/3)}];
\foreach \sx in {-1,1}{\foreach \sz in {-1,1}{\fill[Coral] ({\sx*2/3},{\sz/3}) circle (.025);}}
\node[anchor=west,align=left] at (1.55,.55) {$b_1=2$, $b_2=1$, $r=3$\\[4pt]$q_1=2/3$, $q_2=1/3$};
\node[anchor=west,align=left] at (1.55,-.25) {$E_L:\ \frac32(x_1^2+x_2^2)+3x_3^2\le1$\\[4pt]$|L|=2^3\frac{2!\,1!}{3!}=\frac83$};
\end{tikzpicture}
\caption{The section $x_2=0$ of $L=\{\max(|x_1|,|x_2|)+|x_3|\le1\}$ and of its three-dimensional John ellipsoid. The marked tangencies are $(\pm2/3,\pm1/3)$. The unequal block radii come from maximizing $q_1^{b_1/2}q_2^{b_2/2}$ under $q_1+q_2\le1$. The ellipse is the section of the full John ellipsoid, not the John ellipse of the planar diamond.}\label{fig:cube-sum}
\end{figure}

\begin{proposition}[Sharp diagonal lower bound]
\label{prop:diagonal-lower}
For every pair of integers $1\le r\le d$, there is a surjection $T:\R^d\to\R^r$ such that
\begin{equation}\label{eq:diagonal-lower}
 \vr(TB_1^d)\ge c\sqrt{\min\{r,1+\log(1+d/r)\}}.
\end{equation}
\end{proposition}
\begin{proof}
Set
\[
 t=\min\left\{r,\,1+\left\lfloor\log_2(d/r)\right\rfloor\right\},
 \qquad m=\lceil r/t\rceil.
\]
Partition $r$ into $m$ integers $b_j$ differing by at most one. Then $1\le b_j\le t$. If $t\ge2$, the inequality $r/m\ge t/2$ gives $b_j\ge\lfloor t/2\rfloor\ge t/3$; the case $t=1$ is immediate. The number of antipodal vertex pairs satisfies
\[
 N=\sum_j2^{b_j-1}\le m2^{t-1}\le r2^{t-1}\le d.
\]
Thus the cube sum from Lemma~\ref{lem:cube-sum} is a quotient of $B_1^d$, by appending zero columns if necessary. Its coordinate blocks span $\R^r$, so the map is surjective. Equation~\eqref{eq:cube-sum-ratio} gives $\vr(L)\ge c\sqrt t$. The integer $t$ is comparable, with universal constants, to $\min\{r,1+\log(1+d/r)\}$. This proves~\eqref{eq:diagonal-lower}, including the transition $d/r\approx1$.
\end{proof}

\begin{theorem}[Sharp volume ratios in every quotient dimension]
\label{thm:sharp-square-profile}
For $1\le r\le d^2$, set
\[
 \mathcal V_d(r)=\sup_{M:\R^{d\times d}\twoheadrightarrow\R^r}
          \vr(MB_{S_1}^{d\times d}),\qquad
 \Psi_d(r)=\sqrt{\min\{r,1+\log(1+d/r)\}}.
\]
There are universal $c,C>0$ such that
\begin{equation}\label{eq:sharp-square-profile}
 c\Psi_d(r)\le\mathcal V_d(r)\le C\Psi_d(r)
 \qquad(1\le r\le d^2).
\end{equation}
The upper bound also holds for the outer volume ratio of the polar of every quotient. The same profile holds for real symmetric matrices for $1\le r\le d(d+1)/2$, complex Hermitian matrices for $1\le r\le d^2$, and arbitrary complex square matrices for $1\le r\le2d^2$. For $r\le d$, diagonal quotient maps already attain the lower order.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-square-profile}]
Let $X=S_1^{d\times d}(\R)$. The upper bound follows from Corollary~\ref{cor:compressed-quotient} with $D=2d$, since replacing $d$ by $2d$ changes the logarithmic expression only by a universal factor. For the lower bound when $r\le d$, the diagonal projection maps $B_X$ onto $B_1^d$. Indeed,
\[
 \sum_{j=1}^d|A_{jj}|\le\|A\|_*
\]
by nuclear/operator duality, and every $\ell_1$ vector is attained by a diagonal matrix. Compose this projection with Proposition~\ref{prop:diagonal-lower}. When $d<r\le d^2$, a surjection exists and every volume ratio is at least one, while the asserted profile is universally bounded. This completes every quotient dimension.

For real symmetric, complex Hermitian, or arbitrary complex square matrices, diagonal projection onto real diagonal coordinates again gives $B_1^d$. The upper representations have real symmetric sizes at most $d$, $2d$, and $4d$, respectively. The same argument therefore proves the identical profile over their respective real dimension ranges.
\end{proof}

\begin{theorem}[Every weighted finite matrix algebra has the sharp profile]
\label{thm:algebra-sharp-profile}
Let
\[
 X=\bigoplus_{j=1}^s M_{d_j}(\mathbb F_j),\qquad
 \|x\|_X=\sum_{j=1}^s w_j\|x_j\|_*,\qquad w_j>0,
 \quad \mathbb F_j\in\{\R,\mathbb C\},
\]
viewed as a real normed space. Put $d_*=\sum_jd_j$. For every $1\le r\le\dim_{\R}X$,
\begin{equation}\label{eq:algebra-sharp-profile}
 c\sqrt{\min\{r,1+\log(1+d_*/r)\}}
 \le\mathcal V_X(r)
 \le C\sqrt{\min\{r,1+\log(1+d_*/r)\}}.
\end{equation}
The constants are independent of the number and sizes of the blocks and all positive weights. The same assertion holds for direct sums of real symmetric or complex Hermitian blocks, with their real dimension ranges.
\end{theorem}
\begin{proof}
The blockwise change $x_j\mapsto w_jx_j$ removes the weights by an isometry. The polar of a quotient has norm $\max_j\|A_j(x)\|_{\op}$. A direct sum of symmetric dilations, realifying complex blocks, gives one real symmetric pencil of size at most $4d_*$. Theorem~\ref{thm:sparse-contact-volume} proves the upper bound.

Taking the real diagonal in every block maps $B_X$ onto $B_1^{d_*}$. The contraction follows from $\sum_k|\operatorname{Re}(x_j)_{kk}|\le\|x_j\|_*$; real diagonal matrices attain every vector in that ball. Proposition~\ref{prop:diagonal-lower} gives the lower bound for $r\le d_*$. For $r>d_*$ the logarithmic profile is bounded and $\mathcal V_X(r)\ge1$. Real symmetric and complex Hermitian blocks have the same real diagonal retraction, and their polar pencils need no rectangular dilation, so the proof is unchanged.
\end{proof}

Gluskin's polyhedral volume estimate already gives the square-root logarithmic upper bound for a symmetric $r$-polytope with $2N$ vertices~\cite[p.~86 and Theorem~2]{Gluskin}. The explicit cube sums above exhibit the matching scale within that classical class. Theorem~\ref{thm:algebra-sharp-profile} extends this dimension dependence to every quotient of each finite matrix algebra.

For $r\le d_*$, the extremal order is therefore attained by diagonal quotients of the same algebra. For $r>d_*$, every quotient has bounded volume ratio. In particular, the complete extremal profile depends on the algebra only through the sum of its matrix sizes and its real dimension range; all positive trace weights disappear.

\section{Operator-norm sections with bounded stable rank}
\label{sec:stable-rank-sections}
The dimension of a matrix representation can be reduced before applying
Theorem~\ref{thm:sparse-contact-volume}.  The relevant parameter is the largest
stable rank of a matrix in the entire coefficient space.  For a nonzero
real matrix space $E$, define
\begin{equation}\label{eq:pencil-stable-rank}
 \rho(E)=\sup_{0\ne A\in E}
       \frac{\|A\|_F^2}{\|A\|_{\op}^2}.
\end{equation}
Thus $1\le\rho(E)\le\min(a,b)$ when $E\subset\R^{a\times b}$.
The supremum in~\eqref{eq:pencil-stable-rank} concerns every linear
combination of the coefficient matrices.

The Gaussian matrix estimates used below are classical.  In particular,
Halko--Martinsson--Tropp~\cite[Propositions~10.1 and~10.3]{HMT} give
the expectation and concentration bounds in the proof.  Stable-rank
dimensionality reduction for approximate matrix products was developed
by Cohen--Nelson--Woodruff~\cite{CNW}.  We give the simultaneous subspace
argument because its two norm comparisons and its dimension dependence
are what the volume theorem requires.

\begin{lemma}[One-sided compression of a matrix space]
\label{lem:stable-rank-left}
There is a universal constant $C_1$ with the following property.  If
$E\subset\R^{a\times b}$ has dimension $r\ge1$ and $\rho(E)\le\rho$,
there is a real matrix $P\in\R^{s\times a}$, with
$s\le C_1(r+\rho)$, such that every $A\in E$ satisfies
\begin{align}
 \tfrac12\|A\|_{\op}&\le\|PA\|_{\op}\le2\|A\|_{\op},
 \label{eq:left-op-compression}\\
 \tfrac12\|A\|_F^2&\le\|PA\|_F^2\le\tfrac32\|A\|_F^2.
 \label{eq:left-F-compression}
\end{align}
In particular, $P$ is injective on the coefficient space and
$\rho(PE)\le6\rho$.
\end{lemma}
\begin{proof}
Let $G$ be an $s\times a$ matrix of independent standard real Gaussian
entries and set $P=G/\sqrt s$.  We choose a single outcome satisfying
two uniform estimates.

First give $E$ its operator norm.  Its unit sphere has a $1/16$-net
$\mathcal N$ with $|\mathcal N|\le33^r$ in that norm.  For a fixed
$A\in\mathcal N$, the Gaussian matrix expectation inequality gives
\begin{equation}\label{eq:Gaussian-sketch-mean}
 \E\|PA\|_{\op}
 \le\|A\|_{\op}+\frac{\|A\|_F}{\sqrt s}
 \le1+\sqrt{\rho/s}.
\end{equation}
The function $G\mapsto\|GA\|_{\op}$ is $1$-Lipschitz for the Frobenius
metric.  If $s\ge16\rho$, Gaussian concentration therefore yields
\[
 \mathbb P\{\|PA\|_{\op}>3/2\}\le e^{-s/32}.
\]
Choose a right singular unit vector $v_A$ with $\|Av_A\|_2=1$.
Then $\sqrt s\,PAv_A$ is a standard Gaussian vector in $\R^s$.
The elementary chi-square Chernoff bound consequently gives
\[
 \mathbb P\{\|PAv_A\|_2<3/4\}\le e^{-c_1s}
\]
with a universal $c_1>0$.  A union bound over $\mathcal N$ shows that,
except on a set of probability at most
$33^r(e^{-s/32}+e^{-c_1s})$, every net point satisfies the preceding
upper bound and has this lower witness.

For any such outcome, put
$R=\sup_{A\in E,\,\|A\|_{\op}=1}\|PA\|_{\op}$.  This number is
finite because $E$ is finite dimensional.  Approximating an arbitrary
unit $A$ by $A_0\in\mathcal N$ gives
\[
 R\le\tfrac32+\tfrac1{16}R,
 \qquad\text{hence}\qquad R\le\tfrac85<2.
\]
Using the lower witness of the same $A_0$ gives
\[
 \|PA\|_{\op}\ge\|PA_0v_{A_0}\|_2
               -\|P(A-A_0)\|_{\op}
 \ge\tfrac34-\tfrac1{16}\tfrac85>\tfrac12.
\]
Homogeneity proves~\eqref{eq:left-op-compression} on this event.

For the second comparison, give $E$ the Frobenius norm and take a
$1/4$-net $\mathcal M$ of its unit sphere, with $|\mathcal M|\le9^r$.
For a fixed $A\in\mathcal M$, diagonalize $AA^{\mathsf T}$ and write
its nonzero eigenvalues as $\lambda_i$.  Then $\lambda_i\ge0$,
$\sum_i\lambda_i=1$, and
\[
 Z_A:=\|PA\|_F^2-1
   =\frac1s\sum_{j=1}^s\sum_i\lambda_i(g_{ji}^2-1).
\]
For $|t|\le1/4$, the Gaussian moment generating function gives
\[
 \log\E e^{tsZ_A}
 =s\sum_i\left[-t\lambda_i-\tfrac12\log(1-2t\lambda_i)\right]
 \le2st^2\sum_i\lambda_i^2\le2st^2.
\]
Taking $t=\delta/4$ and then $t=-\delta/4$ proves
\begin{equation}\label{eq:Frobenius-sketch-tail}
 \mathbb P\{|Z_A|>\delta\}\le2e^{-s\delta^2/8}
 \qquad(0<\delta\le1).
\end{equation}
With probability at least $1-2\,9^r e^{-s/128}$, therefore,
$|Z_A|\le1/4$ for every $A\in\mathcal M$.

The quadratic form $q(A)=\|PA\|_F^2-\|A\|_F^2$ on the Frobenius
Hilbert space $E$ has a symmetric representing operator.  If
$Q=\sup_{\|A\|_F=1}|q(A)|$, its associated bilinear form has norm
$Q$.  For two unit vectors at distance at most $1/4$,
$|q(A)-q(A_0)|\le Q/2$.  Consequently $Q\le1/4+Q/2$, so $Q\le1/2$.
This proves~\eqref{eq:left-F-compression}.

Choose $s=\lceil C_2(r+\rho)\rceil$ with a universal $C_2$ large enough
that the sum of the three failure bounds is less than one.  The two
events then hold for one and the same $P$.  Finally,
\[
 \frac{\|PA\|_F^2}{\|PA\|_{\op}^2}
 \le\frac{3/2}{(1/2)^2}\,
       \frac{\|A\|_F^2}{\|A\|_{\op}^2}\le6\rho.
\]
The ceiling is absorbed into $C_1$ because $r,\rho\ge1$.
\end{proof}

\begin{theorem}[Two-sided compression with both norm comparisons]
\label{thm:stable-rank-compression}
Let $E\subset\R^{a\times b}$ have dimension $r\ge1$ and
$\rho(E)\le\rho$.  There are real matrices $P\in\R^{s\times a}$ and
$Q\in\R^{b\times t}$, where $s,t\le C(r+\rho)$, such that for every
$A\in E$,
\begin{align}
 \tfrac14\|A\|_{\op}&\le\|PAQ\|_{\op}\le4\|A\|_{\op},
 \label{eq:two-sided-op}\\
 \tfrac14\|A\|_F^2&\le\|PAQ\|_F^2\le\tfrac94\|A\|_F^2.
 \label{eq:two-sided-F}
\end{align}
For any basis $A_1,\ldots,A_r$ of $E$, the coefficient Frobenius Gram
matrices satisfy
\begin{equation}\label{eq:compressed-Gram}
 \tfrac14\Gamma\preceq\widetilde\Gamma\preceq\tfrac94\Gamma,
 \qquad
 \Gamma_{ij}=\tr(A_i^{\mathsf T}A_j),\quad
 \widetilde\Gamma_{ij}=\tr((PA_iQ)^{\mathsf T}(PA_jQ)).
\end{equation}
\end{theorem}
\begin{proof}
Choose $P$ by Lemma~\ref{lem:stable-rank-left}.  The transpose space
$(PE)^{\mathsf T}$ has dimension $r$ and largest stable rank at most
$6\rho$.  Apply that lemma again to obtain a left multiplier $Q^{\mathsf T}$
on this space, with $t\le C_1(r+6\rho)$.  Multiplication of the two
operator-norm inequalities gives~\eqref{eq:two-sided-op}; multiplication
of the squared Frobenius inequalities gives~\eqref{eq:two-sided-F}.
Applying the latter inequality to $\sum_i x_iA_i$ for every $x\in\R^r$
is the Loewner comparison~\eqref{eq:compressed-Gram}.
\end{proof}

\begin{theorem}[Uniform approximate products and arbitrary accuracy]
\label{thm:uniform-pencil-products}
Let $E\subset\R^{a\times b}$ have dimension $r\ge1$ and
$\rho(E)\le\rho$.  For every $0<\varepsilon<1/2$ there is
$P\in\R^{s\times a}$ with $s\le C\varepsilon^{-2}(r+\rho)$ such that
\begin{equation}\label{eq:uniform-pencil-products}
 \|A^{\mathsf T}(P^{\mathsf T}P-I)B\|_{\op}
 \le\varepsilon\|A\|_{\op}\|B\|_{\op}
 \qquad(A,B\in E),
\end{equation}
and simultaneously
\begin{equation}\label{eq:accurate-left-F}
 (1-\varepsilon)\|A\|_F^2
 \le\|PA\|_F^2\le(1+\varepsilon)\|A\|_F^2
 \qquad(A\in E).
\end{equation}
There are also two multipliers $P\in\R^{s\times a}$,
$Q\in\R^{b\times t}$ with $s,t\le C\varepsilon^{-2}(r+\rho)$ such that
\begin{equation}\label{eq:accurate-two-sided}
 (1-\varepsilon)\|A\|_\nu^2
 \le\|PAQ\|_\nu^2\le(1+\varepsilon)\|A\|_\nu^2
 \qquad(A\in E,\ \nu\in\{\op,F\}).
\end{equation}
In the latter assertion, the Frobenius Gram matrices satisfy
$(1-\varepsilon)\Gamma\preceq\widetilde\Gamma
\preceq(1+\varepsilon)\Gamma$.
\end{theorem}
\begin{proof}
We use the following fixed-pair consequence of
Cohen--Nelson--Woodruff~\cite[Theorem~1, Section~2.1 and Appendix~A.1]{CNW}.
If $A,B$ have stable ranks at most $\rho$, a Gaussian matrix
$P=G/\sqrt s$ satisfies
\begin{equation}\label{eq:CNW-fixed-pair}
 \mathbb P\{\|A^{\mathsf T}(P^{\mathsf T}P-I)B\|_{\op}
 >\eta\|A\|_{\op}\|B\|_{\op}\}\le\delta
\end{equation}
provided $s\ge C\eta^{-2}(\rho+\log(1/\delta))$.
Indeed, choose the integer parameter $k=\lceil\rho\rceil$ in their
Theorem~1 and its error parameter $\eta/2$.  Each factor
$\|A\|_{\op}^2+\|A\|_F^2/k$ is at most $2\|A\|_{\op}^2$.
The subgaussian specialization in their Section~2.1 gives the
stated row count.  This records the fixed-matrix input.

Take a $1/8$-net $\mathcal N$ of the operator-norm unit sphere of $E$,
with $|\mathcal N|\le17^r$.  Apply~\eqref{eq:CNW-fixed-pair} to all
ordered pairs in $\mathcal N^2$, at error $3\varepsilon/4$ and
failure probability $1/(4|\mathcal N|^2)$ per pair.  With probability
at least $3/4$, the net bounds all hold when
$s\ge C\varepsilon^{-2}(r+\rho)$.
For a fixed outcome write
\[
 R=\sup_{\substack{A,B\in E\\
                   \|A\|_{\op}=\|B\|_{\op}=1}}
       \|A^{\mathsf T}(P^{\mathsf T}P-I)B\|_{\op}.
\]
The map inside the norm is bilinear.  Approximating both unit arguments
by net points gives $R\le3\varepsilon/4+R/4$, hence $R\le\varepsilon$.
Thus~\eqref{eq:uniform-pencil-products} holds for every pair in $E$.

Use a $1/4$-net of the Frobenius unit sphere and
\eqref{eq:Frobenius-sketch-tail} with $\delta=\varepsilon/2$.
The quadratic-form extension in Lemma~\ref{lem:stable-rank-left}
then gives~\eqref{eq:accurate-left-F}, with failure probability at most
$1/4$ after increasing the same universal row constant.  The two events
have a common outcome.  Taking $A=B$ in
\eqref{eq:uniform-pencil-products} and using the largest eigenvalue
of $A^{\mathsf T}A$ also gives
\[
 (1-\varepsilon)\|A\|_{\op}^2
 \le\|PA\|_{\op}^2\le(1+\varepsilon)\|A\|_{\op}^2.
\]

For the two-sided assertion apply the preceding construction first
with accuracy $\eta=\varepsilon/3$.  The resulting space $PE$ has
largest stable rank at most $(1+\eta)\rho/(1-\eta)\le2\rho$.
Apply it a second time, at the same accuracy, to $(PE)^{\mathsf T}$.
For $\nu=\op,F$, the two squared-norm comparisons multiply to
$(1-\eta)^2\|A\|_\nu^2\le\|PAQ\|_\nu^2
\le(1+\eta)^2\|A\|_\nu^2$.
Since $\eta=\varepsilon/3$ and $\varepsilon<1/2$, these bounds imply
\eqref{eq:accurate-two-sided}.  Testing the Frobenius inequality on
every coefficient vector gives its Gram-matrix version.
\end{proof}

The dimension and stable-rank terms in these compression bounds are
both necessary in the worst case.  If the two squared norms of a
nonzero matrix $A$ are preserved within $1\pm\varepsilon$, then
\[
 \min\{s,t\}\ge\rank(PAQ)
 \ge\frac{\|PAQ\|_F^2}{\|PAQ\|_{\op}^2}
 \ge\frac{1-\varepsilon}{1+\varepsilon}
       \frac{\|A\|_F^2}{\|A\|_{\op}^2}.
\]
A single matrix of stable rank $\rho$ therefore requires both side
lengths to be of order at least $\rho$.  The $r$-dimensional space of
$1\times r$ rows has largest stable rank one, and injectivity of
$A\mapsto PAQ$ on that space forces $t\ge r$.  Its transpose forces
$s\ge r$.  These examples concern worst-case spaces and the dependence
on the two parameters separately.

\begin{lemma}[Outer volume under a norm comparison]
\label{lem:ovr-norm-comparison}
If symmetric convex bodies $K,J\subset\R^r$ satisfy
$\alpha J\subset K\subset\beta J$ for $0<\alpha\le\beta$, then
\begin{equation}\label{eq:ovr-norm-comparison}
 \ovr(K)\le\frac\beta\alpha\ovr(J).
\end{equation}
\end{lemma}
\begin{proof}
If $E_J^{\rm out}$ is the L\"owner ellipsoid of $J$, then
$\beta E_J^{\rm out}$ contains $K$.  The minimum-volume property and
$|K|\ge\alpha^r|J|$ give
$|E_K^{\rm out}|/|K|\le(\beta/\alpha)^r|E_J^{\rm out}|/|J|$.
\end{proof}

\begin{theorem}[Volume of an operator-norm section from its largest stable rank]
\label{thm:stable-rank-volume}
Let $A:\R^r\to\R^{a\times b}$ be an injective real linear map, put
$E=A(\R^r)$ and $K=\{x:\|A(x)\|_{\op}\le1\}$.  Then
\begin{equation}\label{eq:stable-rank-volume}
 \vr(K^\circ)\le\ovr(K)
 \le C\sqrt{\min\{r,\,1+\log(1+\rho(E)/r)\}}.
\end{equation}
The same assertion holds for real linear spaces of complex matrices,
using their complex Frobenius and operator norms, and for finite-dimensional
real spaces of Hilbert--Schmidt operators between arbitrary real or
complex Hilbert spaces.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:stable-rank-compression} gives a pencil
$\widetilde A(x)=PA(x)Q$ of size $s\times t$, with
$s+t\le C_3(r+\rho(E))$, and
$\tfrac14\|A(x)\|_{\op}\le\|\widetilde A(x)\|_{\op}
\le4\|A(x)\|_{\op}$.
Its symmetric dilation
\[
 x\longmapsto
 \begin{pmatrix}0&\widetilde A(x)\\
                 \widetilde A(x)^{\mathsf T}&0\end{pmatrix}
\]
has the same operator norm and is injective.  Apply
Theorem~\ref{thm:sparse-contact-volume} at size $D=s+t$ and then
Lemma~\ref{lem:ovr-norm-comparison}, whose distortion is at most $16$.
Since
\[
 1+\log(1+C_3(r+\rho)/r)
 \le C_4[1+\log(1+\rho/r)],
\]
the resulting estimate, together with the universal bound
$\ovr(K)\le\sqrt r$, proves the upper bound.  The inequality
$\vr(K^\circ)\le\ovr(K)$ is the symmetric Blaschke--Santal\'o inequality.

For complex matrices use the realification
\[
 \mathcal R(B)=
 \begin{pmatrix}\operatorname{Re}B&-\operatorname{Im}B\\
                 \operatorname{Im}B& \operatorname{Re}B\end{pmatrix}.
\]
It is real linear, preserves operator norm, and satisfies
$\|\mathcal R(B)\|_F^2=2\|B\|_F^2$.  Thus it doubles $\rho(E)$,
which changes the logarithmic profile by a universal factor.

Finally, let $A_1,\ldots,A_r$ be a basis of a real Hilbert--Schmidt
operator space.  Finite-rank orthogonal projections $U_n$ on the range
space and $V_n$ on the domain can be chosen so that
$U_nA_iV_n\to A_i$ in Hilbert--Schmidt norm for every $i$.
This convergence is uniform on the operator-norm unit sphere of their
finite-dimensional span.  For any $0<\varepsilon<1$ and all sufficiently
large $n$, therefore,
\[
 (1-\varepsilon)\|A(x)\|_{\op}
 \le\|U_nA(x)V_n\|_{\op}\le\|A(x)\|_{\op}
 \qquad(x\in\R^r).
\]
The truncated pencil is injective and its largest stable rank is at most
$\rho(E)/(1-\varepsilon)^2$, since orthogonal compression contracts
Hilbert--Schmidt norm.  Apply the finite-dimensional theorem and
Lemma~\ref{lem:ovr-norm-comparison}, and let $\varepsilon\downarrow0$.
\end{proof}

\begin{theorem}[Sharp profile at fixed coefficient dimension and stable rank]
\label{thm:sharp-stable-rank-profile}
For an integer $r\ge1$ and a real number $\rho\ge1$, let
\[
 \mathcal W_r(\rho)=\sup_E\ovr(B_E),
\]
where $E$ ranges over all $r$-dimensional real spaces of finite real
matrices with $\rho(E)\le\rho$, and $B_E$ is its operator-norm unit ball.
Then
\begin{equation}\label{eq:sharp-stable-rank-profile}
 c\sqrt{\min\{r,1+\log(1+\rho/r)\}}
 \le\mathcal W_r(\rho)
 \le C\sqrt{\min\{r,1+\log(1+\rho/r)\}}.
\end{equation}
When $r\le\lfloor\rho\rfloor$, diagonal matrix spaces attain the lower
order.  When $r>\lfloor\rho\rfloor$, row-matrix spaces suffice.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:stable-rank-volume} proves the upper bound.  Suppose
first that $r\le d:=\lfloor\rho\rfloor$.  Proposition~\ref{prop:diagonal-lower}
gives an $r$-dimensional quotient $L=TB_1^d$ with the asserted lower
volume-ratio order.  Its polar has the injective diagonal representation
$x\mapsto\operatorname{diag}(T^{\mathsf T}x)$, whose largest stable
rank is at most $d\le\rho$.  Moreover,
$\ovr(L^\circ)\ge\vr(L)$, and replacing $d$ by $\rho$ changes the
profile by a universal factor because $d\ge\rho/2$.
If $r>\lfloor\rho\rfloor$, then $\rho<r$ and the claimed profile is
universally bounded.  The space of $1\times r$ row matrices has stable
rank one, Euclidean operator norm and outer volume ratio one.  It gives
the required lower bound in this remaining range.
\end{proof}

\begin{example}[Equal Frobenius Gram matrices and different volume geometry]
\label{ex:equal-Gram-volume}
For $r\ge2$ put $N=2^{r-1}$ and choose the sign vectors
$\sigma\in\{-1,1\}^r$ whose first coordinate is $1$.  Consider
\[
 A(x)=\begin{pmatrix}x_1&\cdots&x_r\end{pmatrix},\qquad
 B(x)=N^{-1/2}\operatorname{diag}(\langle\sigma,x\rangle)_\sigma.
\]
Both coefficient Frobenius Gram matrices equal $I_r$, because
$N^{-1}\sum_\sigma\sigma\sigma^{\mathsf T}=I_r$.  Nevertheless,
\[
 \|A(x)\|_{\op}=\|x\|_2,\qquad
 \|B(x)\|_{\op}=N^{-1/2}\|x\|_1,
 \qquad\rho(A(\R^r))=1,\quad\rho(B(\R^r))=N.
\]
The first operator-norm ball has outer volume ratio one.  The second
is $\sqrt N B_1^r$ and has outer volume ratio of order $\sqrt r$.
The largest stable rank distinguishes these two representations even
though their coefficient Hilbert structures agree.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.45,font=\small]
\begin{scope}[xshift=-2.35cm]
 \draw[->,gray] (-1.5,0)--(1.65,0) node[right] {$x_1$};
 \draw[->,gray] (0,-1.5)--(0,1.65) node[above] {$x_2$};
 \fill[Teal!8] (0,0) circle (1);
 \draw[Teal,thick] (0,0) circle (1);
 \node at (0,-1.85) {$A(x)=(x_1\ \ x_2)$};
 \node at (0,-2.2) {$\Gamma_A=I_2$, $\rho_A=1$};
\end{scope}
\begin{scope}[xshift=2.35cm]
 \draw[->,gray] (-1.5,0)--(1.65,0) node[right] {$x_1$};
 \draw[->,gray] (0,-1.5)--(0,1.65) node[above] {$x_2$};
 \fill[Blue!7] ({sqrt(2)},0)--(0,{sqrt(2)})--({-sqrt(2)},0)--(0,{-sqrt(2)})--cycle;
 \draw[Blue,thick] ({sqrt(2)},0)--(0,{sqrt(2)})--({-sqrt(2)},0)--(0,{-sqrt(2)})--cycle;
 \draw[Coral,thick,dashed] (0,0) circle ({sqrt(2)});
 \node at (0,-1.85) {$B(x)=\frac1{\sqrt2}\operatorname{diag}(x_1+x_2,x_1-x_2)$};
 \node at (0,-2.2) {$\Gamma_B=I_2$, $\rho_B=2$};
\end{scope}
\end{tikzpicture}
\caption{The operator-norm balls in Example~\ref{ex:equal-Gram-volume}
for $r=2$.  The circle on the right is the L\"owner ellipsoid of the
diamond.  The coefficient Frobenius Gram matrices agree; the
operator-norm balls have outer volume ratios $1$ and $\sqrt{\pi/2}$.
The same construction gives a ratio of order $\sqrt r$ in dimension
$r$, with largest stable ranks $1$ and $2^{r-1}$.}
\label{fig:equal-Gram-volume}
\end{figure}

\section{Sharp rectangular quotients and representation constraints}
\label{sec:sharp-rectangular-profile}
The stable-rank estimate closes the shorter-side question for every
aspect ratio.  It also gives a quotient-specific improvement whenever
the adjoint pencil has smaller largest stable rank than its dimension
bound would allow.

\begin{theorem}[Sharp quotient profile for weighted rectangular trace class]
\label{thm:rectangular-sharp-profile}
Let
\[
 X=\bigoplus_{j=1}^{\ell}M_{a_j,b_j}(\mathbb F_j),\qquad
 \|z\|_X=\sum_{j=1}^{\ell}w_j\|z_j\|_*,\qquad
 w_j>0,\quad\mathbb F_j\in\{\R,\mathbb C\},
\]
viewed as a real normed space, and set $k_*=\sum_j\min(a_j,b_j)$.
For every $1\le r\le\dim_{\R}X$,
\begin{equation}\label{eq:rectangular-sharp-profile}
 c\sqrt{\min\{r,1+\log(1+k_*/r)\}}
 \le\mathcal V_X(r)
 \le C\sqrt{\min\{r,1+\log(1+k_*/r)\}}.
\end{equation}
Every quotient $L=MB_X$ also satisfies the same upper bound for
$\ovr(L^\circ)$.  The constants are independent of all aspect ratios,
the number of blocks and the positive weights.  For $r\le k_*$ the
lower order is attained by diagonal quotients of this same space.
Real symmetric and complex Hermitian square blocks may be included,
with their real dimensions.
\end{theorem}
\begin{proof}
The map $z_j\mapsto w_jz_j$ is an isometry onto the unweighted block
sum.  After making this change, write the real adjoint of $M$ as a
block pencil $x\mapsto(A_j(x))_j$, using the real trace pairing in
complex blocks.  Duality gives
\[
 L^\circ=\{x:\max_j\|A_j(x)\|_{\op}\le1\}.
\]
Take an adjoint of any block for which its shorter side is its range
dimension, and realify the complex blocks.  The block diagonal direct
sum is one real rectangular pencil $A(x)$ satisfying
\[
 \|A(x)\|_{\op}=\max_j\|A_j(x)\|_{\op},\qquad
 \|A(x)\|_F^2
 \le2\sum_j\min(a_j,b_j)\|A_j(x)\|_{\op}^2
 \le2k_*\|A(x)\|_{\op}^2.
\]
The pencil is injective because $M$ is surjective.  Hence
$\rho(A(\R^r))\le2k_*$, and Theorem~\ref{thm:stable-rank-volume}
proves the upper bounds.  For wholly real blocks the factor $2$ is
unnecessary.

For a rectangular block with $k_j=\min(a_j,b_j)$, define its real
diagonal map by
\[
 D_j(z_j)=(\operatorname{Re}(z_j)_{11},\ldots,
                       \operatorname{Re}(z_j)_{k_jk_j}).
\]
It sends the nuclear-norm unit ball onto $B_1^{k_j}$.
To see the contraction, choose a real diagonal
rectangular test matrix with diagonal entries equal to the signs of
these real parts and apply trace/operator duality.  Real diagonal
matrices attain every vector of the $\ell_1$ ball.  Taking all blocks
therefore maps $B_X$ onto $B_1^{k_*}$ after removing the weights.
For $r\le k_*$, compose this map with
Proposition~\ref{prop:diagonal-lower}.  For $r>k_*$, the asserted
profile is bounded, a surjection exists, and every volume ratio is
at least one.  The same diagonal maps and upper representations work
for real symmetric and complex Hermitian square blocks.
\end{proof}

\begin{corollary}[Finite-rank Hilbert-space blocks]
\label{cor:Hilbert-rectangular-profile}
Theorem~\ref{thm:rectangular-sharp-profile} remains valid for a finite
weighted sum of trace-class operator spaces $S_1(H_j,K_j)$ over real
or complex Hilbert spaces, provided
$k_j=\min\{\dim H_j,\dim K_j\}<\infty$ for every block.  Here
$k_*=\sum_j k_j$, and $r$ is any finite dimension admitting a bounded
real linear surjection from the block sum.  One side of each block
may be infinite dimensional.
\end{corollary}
\begin{proof}
Each block is reflexive: its nuclear and Hilbert--Schmidt norms are
equivalent because every operator has rank at most $k_j$.  Thus the
unit ball of the finite block sum is weakly compact, and its image
under a bounded map to $\R^r$ is a compact convex body.
The adjoint of a bounded quotient consists of finitely many bounded
operators in each block.  Since one Hilbert side has dimension $k_j$,
these operators are Hilbert--Schmidt and have rank at most $k_j$.
The proof of the upper bound therefore applies through the
Hilbert--Schmidt assertion in Theorem~\ref{thm:stable-rank-volume}.
Alternatively, their common range or common adjoint range has dimension
at most $rk_j$, giving a finite-dimensional reduction preserving the norms.
For the lower bound, choose $k_j$ orthonormal vectors on each side and
use their real diagonal matrix coefficients.  These again give the
surjection onto $B_1^{k_*}$.  The rest of the finite-dimensional proof
is unchanged.
\end{proof}

\begin{corollary}[Largest stable rank required by a direct representation]
\label{cor:representation-stable-rank}
Let $K\subset\R^r$ be a symmetric convex body and suppose an injective
real linear matrix pencil $A$ satisfies
\[
 a\|x\|_K\le\|A(x)\|_{\op}\le b\|x\|_K
 \qquad(x\in\R^r),\qquad 0<a\le b.
\]
Put $D=b/a$ and $\rho=\rho(A(\R^r))$.  There is a universal $C$ such
that
\begin{equation}\label{eq:representation-stable-rank}
 \rho\ge r\left[\exp\left(\frac{\ovr(K)^2}{C^2D^2}-1\right)-1\right]_+,
 \qquad [u]_+=\max\{u,0\}.
\end{equation}
In particular, a direct operator-norm representation of $\ell_1^r$
with distortion $D$ satisfies
\begin{equation}\label{eq:l1-stable-rank-obstruction}
 \rho\ge r[\exp(c r/D^2-1)-1]_+.
\end{equation}
For any fixed distortion, its largest stable rank grows exponentially
with $r$.  The assertions also hold for complex or Hilbert--Schmidt
representations, with universal changes in constants.
\end{corollary}
\begin{proof}
Put $J=\{x:\|A(x)\|_{\op}\le1\}$.  The assumed norm comparison is
$aJ\subset K\subset bJ$.  Lemma~\ref{lem:ovr-norm-comparison} and
Theorem~\ref{thm:stable-rank-volume} yield
\[
 \ovr(K)\le CD\sqrt{1+\log(1+\rho/r)}.
\]
Solving this inequality gives~\eqref{eq:representation-stable-rank}.
The L\"owner ellipsoid of $B_1^r$ is $B_2^r$, and
$|B_1^r|=2^r/r!$, so
\[
 \ovr(B_1^r)=\left(\frac{r!\,|B_2^r|}{2^r}\right)^{1/r}
 \ge c_2\sqrt r.
\]
This proves~\eqref{eq:l1-stable-rank-obstruction}.  The positive-part
form keeps the estimate valid at distortions of order $\sqrt r$,
where row-matrix representations of stable rank one are available.
\end{proof}

The representation in Corollary~\ref{cor:representation-stable-rank}
is the direct inverse image of an operator-norm ball under a linear
map.  The theorem therefore addresses matrix representations of the
norm itself.  A spectrahedral lift introduces auxiliary variables and
projects its feasible set, so it requires a separate complexity analysis.

For a given rectangular quotient, its adjoint space can have
largest stable rank much smaller than $k_*$.  Theorem~\ref{thm:stable-rank-volume}
then improves the universal bound without changing the quotient map.
The Fisher determinant and covariance optimization in
Theorems~\ref{SVR-thm:determinant} and~\ref{thm:optimized-det} retain
further information about the original coefficient Gram matrix and
remain available alongside this estimate.


\section{The sharp profile survives every subquotient}
\label{sec:subquotient-profile}

A subquotient of a normed space is a quotient $F/G$, where $G\subset F$
are linear subspaces and the quotient carries its quotient norm. In
finite dimension this class is closed under further subspaces and
quotients: a subspace of a quotient is the quotient of its inverse
image, and successive quotients are combined by taking inverse images
of their kernels. Thus the theorem below also controls every finite
sequence of linear sections and linear projections.

For $r\ge1$ and $\rho\ge1$, write
\[
 \Psi_r(\rho)=\sqrt{\min\{r,1+\log(1+\rho/r)\}}.
\]
The parameter $\rho$ belongs to the original matrix space. No stable
rank is assigned to an abstract quotient.

\begin{theorem}[Sharp outer volume for every subquotient]
\label{thm:stable-rank-subquotients}
Let $E$ be a real linear space of real or complex matrices, equipped
with the operator norm, and suppose
\[
 \sup_{0\ne A\in E}\frac{\|A\|_F^2}{\|A\|_{\op}^2}\le\rho.
\]
Every $r$-dimensional subquotient $X$ of $E$ satisfies
\begin{equation}\label{eq:stable-rank-subquotients}
 \vr(B_{X^*})\le\ovr(B_X)\le C\Psi_r(\rho).
\end{equation}
The constant is universal. The same conclusion holds for real linear
spaces of Hilbert--Schmidt operators, with the same uniform stable-rank
bound. For every $r\ge1$ and $\rho\ge1$, the supremum of
$\ovr(B_X)$ over this entire class has order $\Psi_r(\rho)$.
\end{theorem}

\begin{proof}
We first treat finite real matrices and write $X=F/G$, with $F\subset E$.
Let $q:F\to X$ be the quotient map and set $K=B_X=q(B_F)$.
Choose coordinates on $X$ in which the L\"owner ellipsoid of $K$ is
$B_2^r$. Equivalently, $K^\circ$ has John ellipsoid $B_2^r$.
Lemma~\ref{lem:sparse-John} gives contacts $u_1,\ldots,u_m\in K\cap S^{r-1}$
and weights $w_j>0$ such that
\begin{equation}\label{eq:subquotient-contact-covariance}
 r\le m\le4r,\qquad
 I_r\preceq S:=\sum_jw_ju_ju_j^{\mathsf T}\preceq9I_r,
 \qquad w_j\le9.
\end{equation}
For each contact choose $A_j\in F$ with
$q(A_j)=u_j$ and $\|A_j\|_{\op}\le1$. The quotient norm attains its
infimum because $F$ is finite dimensional. Each contact is lifted
individually; the argument does not require a linear right inverse of
$q$.

Put $F_0=\operatorname{span}\{A_1,\ldots,A_m\}$ and
$t=\dim F_0$. The images $u_j$ span $X$, so $r\le t\le m\le4r$.
The whole-space assumption gives $\rho(F_0)\le\rho$.
Theorem~\ref{thm:stable-rank-compression} gives multipliers $P,Q$
with both side lengths at most $C(t+\rho)$ such that
\[
 \tfrac14\|A\|_{\op}\le\|PAQ\|_{\op}
 \le4\|A\|_{\op}\qquad(A\in F_0).
\]
Use symmetric dilations of $\sqrt{w_j}PA_jQ$. Their common size is
$D\le C'(r+\rho)$ and their operator norms are at most $12$.
Lemma~\ref{lem:optimal-Gaussian} therefore gives
\begin{equation}\label{eq:subquotient-lifted-Gaussian}
 \mathbb P\left\{
 \left\|\sum_j\sqrt{w_j}g_jA_j\right\|_{\op}
 \le C_1\sqrt{r[1+\log(1+\rho/r)]}\right\}
 \ge e^{-C_2r}.
\end{equation}
Here the comparison follows from $r\le m\le4r$ and
$D\le C'(r+\rho)$; it also covers $D<m$.

Applying $q$ to the sum in~\eqref{eq:subquotient-lifted-Gaussian}
produces
\[
 Z=\sum_j\sqrt{w_j}g_ju_j\sim N(0,S).
\]
Every lifted matrix of norm at most $R$ projects into $RK$.
Consequently $\mathbb P\{Z\in RK\}\ge e^{-C_2r}$ for
$R=C_1\sqrt{r[1+\log(1+\rho/r)]}$.
Since $S\succeq I_r$, Anderson's inequality gives
$\gamma_r(RK)\ge\mathbb P\{Z\in RK\}$. Comparing the maximum
Gaussian density with $|RK|$, and then with $|B_2^r|$, yields
\[
 \ovr(K)\le C_3\sqrt{1+\log(1+\rho/r)}.
\]
John's containment gives the independent bound $\sqrt r$.
Blaschke--Santal\'o gives $\vr(K^\circ)\le\ovr(K)$.

Realification of complex matrices preserves operator norm and doubles
squared Frobenius norm. Replacing $\rho$ by $2\rho$ changes the bound
by a universal factor. For Hilbert--Schmidt operators, choose
$(1+\eta)$-optimal lifts if the quotient infimum is not attained.
Only their finite-dimensional span is used. Finite-rank orthogonal
projections approximate this span uniformly in Hilbert--Schmidt norm,
and hence uniformly in operator norm on its operator-norm unit sphere.
One such truncation preserves operator norms within fixed universal
factors and has largest stable rank at most $C\rho$. The finite-matrix
argument applies, with universal changes of constants. One may take
$\eta\le1$.

Finally, the examples in Theorem~\ref{thm:sharp-stable-rank-profile}
are already matrix subspaces, hence belong to the class of
subquotients. They attain the stated lower order for every $r,\rho$.
\end{proof}

Theorem~\ref{thm:Gaussian-subquotient-transfer} isolates the
general normed-space argument. Here the stable-rank compression
provides its Gaussian hypothesis. The sparse contact covariance
is computed after projection. Only the
contact matrices need to be chosen in the lift. Their span has dimension
at most $4r$, regardless of the dimension of the original space or of
the number of auxiliary variables.

\begin{theorem}[Complete subquotient profile of rectangular trace class]
\label{thm:trace-class-subquotient-profile}
Let
\[
 Y=\bigoplus_{j=1}^{\ell}M_{a_j,b_j}(\mathbb F_j),\qquad
 \|z\|_Y=\sum_jw_j\|z_j\|_*,\qquad
 w_j>0,\quad\mathbb F_j\in\{\R,\mathbb C\},\qquad
 k=\sum_j\min(a_j,b_j).
\]
For every $1\le r\le\dim_{\R}Y$,
\begin{equation}\label{eq:trace-class-subquotient-profile}
 \sup_{\substack{X\text{ a subquotient of }Y\\\dim_{\R}X=r}}
       \vr(B_X)\asymp\Psi_r(k).
\end{equation}
Every such $X$ also satisfies $\ovr(B_{X^*})\le C\Psi_r(k)$.
All constants are universal and independent of the positive weights,
aspect ratios and number of blocks. The conclusion includes real
symmetric and complex Hermitian blocks. It also includes finite
weighted sums of Hilbert-space trace-class blocks with one
finite-dimensional side, in every admissible finite quotient dimension.
\end{theorem}

\begin{proof}
Blockwise multiplication by $w_j$ is an isometry, so remove the weights.
The dual $Y^*$ is the corresponding maximum of operator norms. Its
block-diagonal matrix representation satisfies
\[
 \|A\|_F^2=\sum_j\|A_j\|_F^2
 \le k\max_j\|A_j\|_{\op}^2.
\]
For $X=U/V$, where $V\subset U\subset Y$, finite-dimensional duality
and Hahn--Banach identify
\begin{equation}\label{eq:dual-subquotient}
 X^*\cong V^\perp/U^\perp
\end{equation}
isometrically, where both annihilators are taken in $Y^*$.
Thus $X^*$ is a subquotient of the operator-norm space with largest
stable rank at most $k$. Apply
Theorem~\ref{thm:stable-rank-subquotients}, realifying complex blocks
when required. The same duality holds for closed subspaces in the
Hilbert-space setting; the finite-sided assumption bounds the stable
rank of the operator-norm dual by $k$.

For $r\le k$, the diagonal quotient construction in
Theorem~\ref{thm:rectangular-sharp-profile} already attains
$c\Psi_r(k)$. Every quotient is a subquotient. For $r>k$, the profile
is bounded above and below by universal constants, and every
$r$-dimensional normed space has volume ratio at least one. The stated
dimension range ensures that an $r$-dimensional subquotient exists.
Real symmetric and complex Hermitian blocks have the same diagonal
retraction and the same operator-norm dual bound.
\end{proof}

Thus diagonal quotients attain the extremal order throughout the range
where the profile grows, even after all linear sections and projections
of the matrix space are admitted.


\section{Subquotient geometry from all variance scales}
\label{sec:variance-spectral-geometry}
Let $E$ be a finite-dimensional real linear space of compact operators between real or complex Hilbert spaces, with its operator norm. Define
\begin{equation}\label{VSP-eq:source-moments}
 \Theta_p(E)=\sup_{\|A\|_{\op}\le1}\tr|A|^{2p}\quad(p\ge1).
\end{equation}
The value $+\infty$ is allowed. At $p=1$, this is the largest stable rank. The following estimates retain the two rectangular variance spectra, including their low eigenvalues.

\subsection{An exponential Gaussian bound with variance trace}

\begin{lemma}[Trace refinement of Sra's Gaussian estimate]
\label{RSH-lem:trace-small-ball}
Let $X=\sum_{i=1}^n g_iU_i$ for real symmetric matrices $U_i$, with
independent standard Gaussian coefficients.  Set
$W=\sum_iU_i^2\preceq I$ and $s=\operatorname{tr}W$.
For $R\ge83/10$,
\begin{equation}\label{RSH-eq:trace-small-ball}
 -\log\mathbb P(\|X\|_{\mathrm{op}}\le R)
 \le s\left\{\frac{160}{R^2}e^{-5329R^2/40000}
              +\frac{507}{R^2}e^{-5329R^2/20000}\right\}.
\end{equation}
There is no restriction on the coefficient rank.  In particular,
if $s>0$ and $n\ge1$, then
\begin{equation}\label{RSH-eq:radius}
 \mathbb P\left(\|X\|_{\mathrm{op}}
       \le10\sqrt{1+\log_+(s/n)}\right)\ge e^{-n}.
\end{equation}
\end{lemma}

\begin{proof}
We retain the variance trace in the proof of
\cite[Appendix B.1 and B.5--B.7]{SraDet2026}.
The curvature estimate, the matrix-weighted Poincar\'e inequality
and the resolvent continuation in that proof are dimension-free.
Only the moment and spectral-tail estimates introduce the matrix
order.  The following computation gives their trace versions.

For every integer $j\ge1$, Gaussian integration by parts gives
\begin{equation}\label{RSH-eq:trace-moments}
 \mathbb E\operatorname{tr}X^{2j}
 \le(2j-1)!!\,\|W\|_{\mathrm{op}}^{j-1}
                \operatorname{tr}W
 \le(2j-1)!!\,s.
\end{equation}
Indeed, the integration-by-parts expansion is a sum, over
$0\le\ell\le2j-2$, of
$\mathbb E\sum_i\operatorname{tr}
(U_iX^\ell U_iX^{2j-2-\ell})$.
In an eigenbasis of $X$, weighted arithmetic--geometric mean and
the symmetry of $|(U_i)_{uv}|^2$ bound each summand in absolute
value by
$\mathbb E\operatorname{tr}(W|X|^{2j-2})$.
This is at most
$\|W\|_{\mathrm{op}}\mathbb E\operatorname{tr}|X|^{2j-2}$.
Induction starts with $\mathbb E\operatorname{tr}X^2=s$.

If Gaussian coefficient measure is tilted by an even convex
potential, every nonnegative even convex observable has smaller
expectation.  To verify the assertion, apply the Gaussian
correlation inequality to a convex symmetric sublevel set of the
observable and to each convex symmetric superlevel set of the
tilting density, then integrate the latter sets and the resulting
tail comparison.  Apply this to $\operatorname{tr}X^{2j}$.
Consequently, for $Y_t=tX/R$ under every even convex tilt used below,
\begin{equation}\label{RSH-eq:tilt-trace}
 \mathbb E_\mu\operatorname{tr}Y_t^2\le st^2/R^2,
 \qquad
 \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
 \le\tfrac32s\exp[-b^2R^2/(2t^2)]
 \quad(bR/t\ge4).
\end{equation}
For the second estimate, use \eqref{RSH-eq:trace-moments} and
Markov's inequality with the integer $j$ nearest to
$b^2R^2/(2t^2)$.  The elementary bound
$(2j-1)!!\le\sqrt2(2j/e)^j$ gives the factor
$\sqrt2e^{1/60}<3/2$ when $bR/t\ge4$.

Here are the remaining quantities in the argument, so the location
of every trace factor is explicit.  For $0<b<a<1$, put
$L=(1-a)^{-1}$, $w=a-b$, and
\[
 h_a(x)=\begin{cases}
 0,&x\le a,\\
 -\log((1-x)/(1-a))-L(x-a),&a<x<1,
 \end{cases}
 \qquad v_a(x)=h_a(x)+h_a(-x).
\]
For $\beta>0$, tilt by
$\beta L^2\operatorname{tr}Y_t^2/2+
(1+\beta^{-1})\operatorname{tr}v_a(Y_t)$ on
$\|Y_t\|_{\mathrm{op}}<1$, and let $Z_t$ be its Gaussian
normalizing integral.  The clipped-resolvent calculation
\cite[Lemma B.4]{SraDet2026} gives matrix-weighted curvature
$1-L^2t^2/R^2$.  Set
\[
 z_t=\frac{t^2}{R^2-L^2t^2},\qquad
 \ell(z)=\frac{2}{1+\sqrt{1-4z}},\qquad
 \delta_t=\ell(z_t)-1.
\]
The inverse-weight test gives
$I\preceq\mathbb E_\mu(I-Y_t)^{-1}\preceq\ell(z_t)I$.
For $F_t=\min\{I,(|Y_t|-bI)_+/w\}$ and
$Q_t=(I-Y_t^2)^{-1}$, the spectral divided-difference calculation
in \cite[equation (B.11)]{SraDet2026} gives
\[
 \mathbb E_\mu\sum_i\operatorname{tr}
 ((\partial_iF_t)(I-Y_t)^{-1}(\partial_iF_t))
 \le\frac{2t^2}{R^2(1-b)^2}
       \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 +\frac{2t^2}{R^2(1-a^2)w^2}
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}.
\]
The weighted mean term is at most
$3\mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
+(3/2)\delta_t\mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)$.
Thus, writing $z=(R^2-L^2)^{-1}$ and $\delta=\ell(z)-1$, one obtains
\[
 \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 \le C_{a,b}(R)
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}},
 \qquad
 C_{a,b}(R)=
 \frac{3+2z/((1-a^2)w^2)}
      {1-3\delta/2-2z/(1-b)^2},
\]
provided the denominator is positive.  These estimates contain no
matrix-order factor.  Since
$xv_a'(x)\le2(1-x^2)^{-1}\mathbf1_{\{|x|>a\}}$,
\eqref{RSH-eq:tilt-trace} yields
\[
 -\frac{d}{dt}\log Z_t
 \le s\left\{\frac{\beta L^2t}{R^2}
 +\frac{3(1+\beta^{-1})C_{a,b}(R)}{t}
       e^{-b^2R^2/(2t^2)}\right\}.
\]
Integration and
$\int_0^1e^{-c/t^2}\,dt/t\le e^{-c}/(2c)$ show
\[
 -\log Z_1\le s[\beta A_R+(1+\beta^{-1})B_R],
 \quad A_R=\frac{L^2}{2R^2},\quad
 B_R=\frac{3C_{a,b}(R)}{b^2R^2}e^{-b^2R^2/2}.
\]
Optimizing at $\beta=\sqrt{B_R/A_R}$ gives
$s(2\sqrt{A_RB_R}+B_R)$.  Since the tilt is nonnegative,
$Z_1\le\mathbb P(\|X\|_{\mathrm{op}}\le R)$.
With $a=4/5$, $b=73/100$ and $R\ge83/10$,
$C_{a,b}(R)\le90$ gives
\eqref{RSH-eq:trace-small-ball}.  The smoothing and boundary limits
of \cite[Appendix B.7]{SraDet2026} apply unchanged: the barrier
power exceeds one, and the resolvents have first-order poles.

For $R\ge10$ the braces in \eqref{RSH-eq:trace-small-ball} are
at most $e^{-R^2/10}$. Indeed, they are bounded by
\[
 667R^{-2}e^{-5329R^2/40000}\le e^{-R^2/10},
\]
because $667/100<e^3$ and $(5329/40000-1/10)100>3$.
For $R=10\sqrt{1+\log_+(s/n)}$, therefore,
$s e^{-R^2/10}\le e^{-10}n\le n$.
This proves \eqref{RSH-eq:radius}.  The case $s=0$ is deterministic.
\end{proof}

Let $D_1,\ldots,D_N$ be compact selfadjoint operators, set
$X=\sum_i g_iD_i$, and suppose $W=\sum_iD_i^2\preceq I$. Define the spectral projections
\begin{equation}\label{VSP-eq:variance-bands}
 R_0=I,\quad R_\ell=\ind_{[0,2^{-\ell})}(W)\ (\ell\ge1),\quad
 P_\ell=R_\ell-R_{\ell+1},\quad r_\ell=\rank P_\ell.
\end{equation}
Every $r_\ell$ is finite. Empty bands contribute nothing to the sums below.

\begin{theorem}[Variance spectrum and a finite coefficient remainder]\label{VSP-thm:spectral-small-ball}
For $u_\ell\ge10$,
\begin{equation}\label{VSP-eq:spectral-small-ball}
 \mathbb P\left\{\|X\|\le2\sum_{\ell\ge0}2^{-\ell/2}u_\ell\right\}
 \ge\exp\left[-4\sum_{\ell\ge0}r_\ell e^{-u_\ell^2/10}\right].
\end{equation}
For $p,s\ge1$, this implies
\begin{equation}\label{VSP-eq:power-small-ball}
 -\log\mathbb P\{\|X\|\le Cs\sqrt p\}
 \le e^{-ps^2}\tr W^p.
\end{equation}
Infinite values on the right are permitted.

Let $n\ge1$ bound the real rank of the coefficient family. For $h\ge1$, define
\begin{align}
 b_h(W)&=\inf\left\{2\sum_{\ell\ge0}2^{-\ell/2}u_\ell:
 u_\ell\ge10,\quad4\sum_{\ell\ge0}r_\ell e^{-u_\ell^2/10}\le h\right\},
 \label{VSP-eq:full-radius}\\
 c_h(W;n)&=\inf_{L\ge0}\inf\left\{
 2\sum_{\ell<L}2^{-\ell/2}u_\ell+8\sqrt{n2^{-L}}:
 u_\ell\ge10,\quad4\sum_{\ell<L}r_\ell e^{-u_\ell^2/10}\le h/2
 \right\},\label{VSP-eq:finite-radius}\\
 \widehat b_h(W;n)&=\min\{b_h(W),c_h(W;n)\}\le8\sqrt n.
 \label{VSP-eq:combined-radius}
\end{align}
The infimum in~\eqref{VSP-eq:finite-radius} uses nonnegative integers $L$. For every $R>\widehat b_h(W;n)$ and $s\ge1$,
\begin{equation}\label{VSP-eq:all-dilations}
 -\log\mathbb P\{\|X\|\le sR\}\le h e^{-10(s^2-1)}.
\end{equation}
If $1\le h\le d$, then
\begin{equation}\label{VSP-eq:budget-scaling}
 \widehat b_h(W;n)\le
 \sqrt{1+\tfrac1{10}\log(d/h)}\,\widehat b_d(W;n).
\end{equation}
The function is increasing in the coefficient-rank bound $n$. For an arbitrary finite family of bounded selfadjoint operators with $W\preceq I$, the conclusions involving $c_h$ remain valid when the infimum uses only $L$ for which all charged bands have finite rank. The choice $L=0$ is always allowed.
\end{theorem}

\begin{proof}\label{VSP-proof:spectral-small-ball}
Put $X_\ell=R_\ell X R_\ell$ and $C_\ell=P_\ell X R_\ell$. The identity
\begin{equation}\label{VSP-eq:spectral-telescope}
 X_\ell-X_{\ell+1}=C_\ell+R_{\ell+1}XP_\ell,
 \qquad\|X_\ell-X_{\ell+1}\|\le2\|C_\ell\|
\end{equation}
separates the variance scales. For $E_{i,\ell}=P_\ell D_iR_\ell$,
\[
 \sum_iE_{i,\ell}E_{i,\ell}^*\preceq2^{-\ell}P_\ell,
 \qquad
 \sum_iE_{i,\ell}^*E_{i,\ell}\preceq2^{-\ell}R_\ell.
\]
Both traces are finite and equal, with common value at most $2^{-\ell}r_\ell$. The range of the finitely many $E_{i,\ell}$ and the span of the ranges of their adjoints are finite-dimensional. Lemma~\ref{RSH-lem:trace-small-ball}, after rescaling, therefore gives
\[
 -\log\mathbb P\{\|C_\ell\|\le2^{-\ell/2}u_\ell\}
 \le4r_\ell e^{-u_\ell^2/10}.
\]
These are symmetric convex events in the same Gaussian coefficient space. Royen's Gaussian correlation inequality~\cite{Royen} bounds their intersection probability by the product, first for finitely many bands and then by a decreasing limit. The projections $R_\ell$ tend strongly to $R_\infty=\ind_{\{0\}}(W)$, and $D_iR_\infty=R_\infty D_i=0$. Compactness gives $\|R_\ell D_iR_\ell\|\to0$. Thus~\eqref{VSP-eq:spectral-telescope} sums to~\eqref{VSP-eq:spectral-small-ball}.

Choose $u_\ell=10s\sqrt{p(\ell+1)}$. Its radius is at most $Cs\sqrt p$, whereas
\[
 \tr W^p\ge\sum_\ell r_\ell2^{-p(\ell+1)},\qquad
 4e^{-10ps^2(\ell+1)}\le e^{-ps^2}2^{-p(\ell+1)}.
\]
This proves~\eqref{VSP-eq:power-small-ball}.

For the finite remainder, rotate the Gaussian coordinates so that at most $n$ coefficients are nonzero. Row--column Cauchy--Schwarz gives
\begin{equation}\label{VSP-eq:coefficient-remainder}
 \|R_LXR_L\|\le2^{-L/2}\|g\|_2,
 \qquad g\in\R^n,
\end{equation}
because $\sum_i(R_LD_iR_L)^2\preceq2^{-L}R_L$. Intersect the first $L$ band events with $\|g\|_2\le8\sqrt n$. For $s\ge1$,
\[
 \mathbb P\{\|g\|_2>8s\sqrt n\}
 \le2^{n/2}e^{-16ns^2}\le e^{-15ns^2}.
\]
The negative logarithm of the ball probability is at most
$2e^{-15ns^2}\le(h/2)e^{-10(s^2-1)}$.
Dilating each band event by $s$ reduces its logarithmic cost by at least $e^{-10(s^2-1)}$, since $u_\ell\ge10$. Gaussian correlation and the finite telescoping identity prove~\eqref{VSP-eq:all-dilations} for~\eqref{VSP-eq:finite-radius}. The infinite-band formula follows in the same way. Approximate infima give the stated strict-radius assertion.

For~\eqref{VSP-eq:budget-scaling}, multiply every chosen $u_\ell$ by $\sqrt{1+\log(d/h)/10}$. The cost falls by at least $h/d$. The unchanged coefficient remainder is bounded by its dilation. Monotonicity in $n$ follows directly from the definition. The finite telescoping identity and the bound~\eqref{VSP-eq:coefficient-remainder} require only boundedness. They prove the last assertion whenever the charged bands are finite.
\end{proof}

For rectangular compact coefficients $A_i$, apply the theorem to
\begin{equation}\label{VSP-eq:rectangular-variance}
 D_i=\begin{pmatrix}0&A_i\\A_i^*&0\end{pmatrix},\qquad
 W=\diag\left(\sum_iA_iA_i^*,\sum_iA_i^*A_i\right).
\end{equation}
The operator event is unchanged. The two variance blocks have equal first trace when finite; higher traces need not be equal. The profile retains both spectra.

One convenient consequence of~\eqref{VSP-eq:power-small-ball} is
\begin{equation}\label{VSP-eq:moment-radius}
 b_h(W)\le C\sqrt{p+\log_+(\tr W^p/h)}\qquad(p\ge1).
\end{equation}
For example, one variance eigenvalue equal to one and $k$ eigenvalues equal to $\delta$ have bounded radius at fixed probability cost when $k\delta^2$ is bounded. Their first trace may tend to infinity. Formula~\eqref{VSP-eq:finite-radius} still applies when every positive power has infinite trace.

\begin{theorem}[The full contact spectrum and every subquotient]
\label{VSP-thm:subquotients}
Let $X$ be an $r$-dimensional Banach subquotient of $E$. Put $B_X$ in L\"owner position and choose $m\le4r$ contacts $u_i$ and weights $w_i$ such that
\begin{equation}\label{VSP-eq:contact-covariance}
 I_r\preceq\sum_iw_iu_iu_i^{\mathsf T}\preceq9I_r,
 \qquad\sum_iw_i\le9r.
\end{equation}
Lift each $u_i$ to a unit vector $A_i$ in the source subspace and set
\[
 U_i=\sqrt{w_i/(9r)}\,A_i,\qquad
 W_U=\diag\left(\sum_iU_iU_i^*,\sum_iU_i^*U_i\right).
\]
If $t\le4r$ bounds their real coefficient rank, then
\begin{equation}\label{VSP-eq:full-volume}
 \boxed{\vr(B_{X^*})\le\ovr(B_X)
 \le C\min\{\sqrt r,\widehat b_r(W_U;t)\}.}
\end{equation}
The bound may be minimized over the contact decompositions and their individual lifts. It is finite for every compact source. In particular,
\begin{equation}\label{VSP-eq:moment-volume}
 \ovr(B_X)\le C\sqrt{\min\left\{r,
 \inf_{p\ge1}\bigl[p+\log_+(\Theta_p(E)/r)\bigr]\right\}}.
\end{equation}
For a finite-dimensional space of bounded operators, the same contact construction gives~\eqref{VSP-eq:full-volume} with $c_r$ in place of $\widehat b_r$, using only finite-rank charged bands.
\end{theorem}
\begin{proof}\label{VSP-proof:subquotients}
Lemma~\ref{lem:sparse-John} gives the contacts. Each contact has a unit lift because the source is finite-dimensional. Their covariance after projection is the matrix in~\eqref{VSP-eq:contact-covariance}; a linear section is unnecessary.

The two variance operators of $(U_i)$ are at most $I$. For $R>\widehat b_r(W_U;t)$, Theorem~\ref{VSP-thm:spectral-small-ball} gives
\[
 \mathbb P\left\{\left\|\sum_i\sqrt{w_i}g_iA_i\right\|_{\op}
       \le3\sqrt rR\right\}\ge e^{-r}.
\]
Projecting gives $Z=\sum_i\sqrt{w_i}g_iu_i\sim N(0,S)$ with $S\succeq I$. Anderson's inequality implies $\gamma_r(3\sqrt rR B_X)\ge e^{-r}$. The Gaussian density bound and $|B_2^r|^{1/r}\le\sqrt{2\pi e/r}$ yield $\ovr(B_X)\le CR$. Let $R$ decrease to the profile and include John's universal bound $\sqrt r$. Symmetric Blaschke--Santal\'o gives the first inequality.

For the moment version, convexity of the Schatten-power trace gives
\[
 \tr\left(\sum_iU_iU_i^*\right)^p,
 \quad\tr\left(\sum_iU_i^*U_i\right)^p\le\Theta_p(E),
\]
since $\sum_iw_i/(9r)\le1$. In~\eqref{VSP-eq:power-small-ball}, choose
$s^2=1+p^{-1}\log_+(2\Theta_p(E)/r)$. The resulting contact radius is $C\sqrt{r[p+\log_+(\Theta_p(E)/r)]}$, proving~\eqref{VSP-eq:moment-volume}. The finite-band proof uses only bounded coefficients and gives the last assertion.
\end{proof}

Formula~\eqref{VSP-eq:moment-volume} at $p=1$ recovers the stable-rank profile. Higher moments retain information lost by that first trace. For example, the two-dimensional spaces generated by
\[
 D_N=\diag(1,d_2,\ldots,d_N),\qquad S_N=e_1v^*,
 \qquad v_1=0,\quad\|v\|_2=1,
\]
with $d_j\asymp N^{-1/4}$ and $\sum_{j\ge2}d_j^4\le1$, satisfy
$\Theta_1\asymp\sqrt N$ and $\Theta_2\le(\sqrt2+1)^2$.
Indeed, the first row bounds $\|aD_N+bS_N\|_{\op}$ below by
$\sqrt{|a|^2+|b|^2}$, while the $S_4$ triangle inequality gives the second bound. Thus the fourth-moment geometry is uniform as the trace budget grows.

The source can also be infinite-dimensional whenever the finite contact lifts have the displayed uniform bounds. Approximately optimal lifts are normalized by $1+\delta$, the finite contact argument is applied, and then $\delta\downarrow0$. Only the finite-dimensional span of those lifts enters the proof.

\section{Schatten subquotients and the change at the Hilbert exponent}
\label{sec:Schatten-subquotient-profile}

For $1\le p\le2$, let $q=p/(p-1)$, with $q=\infty$ when $p=1$.
Define
\[
 \Psi_{r,p}(k)=\sqrt{\min\{r,q,1+\log(1+k/r)\}}.
\]
The trace-class endpoint is part of one sharp profile which is uniform
in the exponent as well as in the matrix dimensions. Bounded volume
ratios for fixed $1<p\le2$ follow from classical type and cotype
methods; the commutative statement and its $\sqrt{p'}$ bound are
recorded by Gordon--Junge~\cite[p.~166]{GordonJungeLp}.
The noncommutative subquotient class also lies in the classical
theory of uniformly quadratic convexity; see Klartag--Milman
\cite[Propositions~1.2--1.3 and Section~3]{KlartagMilmanTwoConvex}.
The result here retains the finite shorter-side budget, every quotient
dimension, arbitrary rectangular blocks, and all successive subspaces
and quotients, with matching lower examples in the same fixed space.

\begin{theorem}[Sharp rectangular Schatten subquotient profile]
\label{thm:Schatten-subquotient-profile}
Fix $1\le p\le2$ and a real normed space
\[
 \begin{gathered}
 Y_p=\bigoplus_{j=1}^{\ell}M_{a_j,b_j}(\mathbb F_j),\qquad
 \|z\|_{Y_p}=\left(\sum_jw_j\|z_j\|_{S_p}^{p}\right)^{1/p},\\
 w_j>0,\quad\mathbb F_j\in\{\R,\mathbb C\},
 \qquad k=\sum_j\min(a_j,b_j).
 \end{gathered}
\]
For every $1\le r\le\dim_{\R}Y_p$,
\begin{equation}\label{eq:Schatten-subquotient-profile}
 \sup_{\substack{X\text{ a subquotient of }Y_p\\\dim_{\R}X=r}}
       \vr(B_X)\asymp\Psi_{r,p}(k).
\end{equation}
Every such $X$ satisfies $\ovr(B_{X^*})\le C\Psi_{r,p}(k)$.
The constants are universal, including as $p\downarrow1$.
For $r\le k$, quotients of the real diagonal copy of $\ell_p^k$
already attain the lower order.
The statement includes real symmetric and complex Hermitian square
blocks, and finite weighted sums of Hilbert-space Schatten blocks
having one finite-dimensional side.
\end{theorem}

The proof has two independent parts. An effective-variance Gaussian
estimate gives the upper bound after projecting sparse contact
matrices. For the lower bound, small coordinate cubes are combined
using the same $\ell_p$ norm as the source. Their block sizes reveal
the transition between $p'$ and the finite matrix budget.

\subsection{Gaussian contact matrices with a shorter-side budget}

We record the symmetry needed for rectangular matrices. If
$A\in M_{a,b}(\R)$, write
\[
 \mathcal D(A)=\begin{pmatrix}0&A\\A^{\mathsf T}&0\end{pmatrix}.
\]
For a block tuple, apply this dilation separately to every block.
All singular values are duplicated, so
$\|\mathcal D(A)\|_{S_q}=2^{1/q}\|A\|_{S_q}$, with the usual
interpretation at $q=\infty$.

\begin{lemma}[Factorization with a shorter-side variance trace]
\label{lem:rectangular-factor-trace}
Let $A_1,\ldots,A_m$ be tuples of real rectangular matrices with
block sizes $(a_j,b_j)$, and put $D_i=\bigoplus_j\mathcal D(A_{ij})$.
There are positive block-diagonal $H$ and symmetric block-diagonal
$U_i$, with each block of $U_i$ off diagonal, such that
\begin{align}
 D_i&=HU_i+U_iH,\qquad
 W:=\sum_iU_i^2\preceq I,\qquad WH=HW=H,
 \label{eq:rectangular-anticommutator}\\
 H&\preceq V:=\left(\sum_iD_i^2\right)^{1/2},\qquad
 \tr W\le2\sum_j\min(a_j,b_j).
 \label{eq:rectangular-variance-trace}
\end{align}
\end{lemma}

\begin{proof}
Maximize $\sum_i\tr(D_iU_i)$ over symmetric $U_i$ with
$\sum_iU_i^2\preceq I$. This is a compact semidefinite optimization
problem: the constraint is the Schur complement of the linear block
matrix with first row $(I,U_1,\ldots,U_m)$ and identity diagonal
blocks. Its zero point is strictly feasible.

The map taking each $U_i$ to its block-diagonal part is an average
of simultaneous conjugations by block signs. It preserves the
objective and feasibility, since the feasible set is convex. In
each rectangular block let $J_j=\operatorname{diag}(I_{a_j},-I_{b_j})$.
The further projection $U_i\mapsto(U_i-JU_iJ)/2$ is the average of
two feasible tuples; it again preserves the objective because
$JD_iJ=-D_i$. Thus an optimum exists with the asserted block and
parity symmetries.

Slater duality gives a positive multiplier $H$ satisfying
$D_i=HU_i+U_iH$ and $WH=HW=H$. Averaging $H$ over the same block
conjugations and over $H\mapsto JHJ$ preserves these equations and
makes $H$ block diagonal, with its individual rectangular blocks
even under $J_j$.
For this optimum,
\[
 T:=\sum_iU_iD_i=H+\sum_iU_iHU_i\succeq H\succeq0.
\]
The row operator $(U_1\ \cdots\ U_m)$ is a contraction. Therefore
$T^2\preceq\sum_iD_i^2$, and operator monotonicity of the positive
square root gives $H\preceq T\preceq V$.

Write the $j$th block of $U_i$ as $\mathcal D(R_{ij})$.
The two diagonal blocks of $W$ in that block are
$\sum_iR_{ij}R_{ij}^{\mathsf T}$ and
$\sum_iR_{ij}^{\mathsf T}R_{ij}$. Both are at most the appropriate
identity and their traces are equal. Their total trace is at most
$2\min(a_j,b_j)$. Summation proves the trace bound.
\end{proof}

\begin{lemma}[Schatten Gaussian contact bound]
\label{lem:Schatten-Gaussian-contacts}
Let $2\le q\le\infty$. Let $A_1,\ldots,A_m$ belong to the
unweighted rectangular block $S_q$ space with shorter-side budget
$k$. Suppose $m\le4r$ and $\|A_i\|_{S_q}\le3$.
For independent standard Gaussians $g_i$,
\begin{equation}\label{eq:Schatten-Gaussian-contacts}
 \mathbb P\left\{
  \left\|\sum_i g_iA_i\right\|_{S_q}
  \le C\sqrt{r\min\{q,1+\log(1+k/r)\}}\right\}
 \ge e^{-Cr}.
\end{equation}
The constant is independent of all aspect ratios and of $q$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:rectangular-factor-trace} on the dilations $D_i$.
The effective-trace Gaussian small-ball theorem
(Lemma~\ref{RSH-lem:trace-small-ball}) applied with mass budget $r$
and $\tr W\le2k$ gives
\[
 \mathbb P\left\{
 \left\|\sum_i g_iU_i\right\|_{\op}
 \le C_0\sqrt{1+\log(1+k/r)}\right\}\ge e^{-r}.
\]
The ideal property, the triangle inequality in $S_{q/2}$ and
$H\preceq V$ give
\[
 \left\|\sum_i g_iD_i\right\|_{S_q}
 \le2\left\|\sum_i g_iU_i\right\|_{\op}\|H\|_{S_q},
 \qquad
 \|H\|_{S_q}\le\|V\|_{S_q}
 \le\left(\sum_i\|D_i\|_{S_q}^2\right)^{1/2}\le C_1\sqrt r.
\]
After removing the dilation, this proves the logarithmic branch.

For $q<\infty$, the classical uniform smoothness inequality for
Schatten $q$~\cite[Theorem~1]{BCL} yields
\[
 \frac{\|A+B\|_{S_q}^2+\|A-B\|_{S_q}^2}{2}
 \le\|A\|_{S_q}^2+(q-1)\|B\|_{S_q}^2.
\]
Iterate this inequality over independent signs, and then condition
on the absolute values of the independent Gaussians. It follows that
\[
 \mathbb E\left\|\sum_i g_iA_i\right\|_{S_q}^2
 \le(q-1)\sum_i\|A_i\|_{S_q}^2\le36qr.
\]
Markov's inequality gives probability at least $1/2$ at radius
$C_2\sqrt{qr}$. Choose the branch with smaller radius.
Complex blocks can be realified. Dividing their realifications by
$2^{1/q}$ preserves the block $S_q$ norm, while their shorter-side
budget at most doubles. This changes only the universal constants.
\end{proof}

\subsection{The upper profile for all subquotients}

\begin{proof}[Upper bound in Theorem~\ref{thm:Schatten-subquotient-profile}]
Remove the weights by the isometry $z_j\mapsto w_j^{1/p}z_j$.
The dual is the unweighted rectangular block $S_q$ space. If
$X=U/V$ is an $r$-dimensional subquotient of $Y_p$, then
$X^*=V^\perp/U^\perp$ is a subquotient of that dual, as in
\eqref{eq:dual-subquotient}.
Put $K=B_{X^*}$ in L\"owner position. Sparse contacts provide
$r\le m\le4r$, $u_i\in K\cap S^{r-1}$ and $w_i\le9$ with
\[
 I_r\preceq S:=\sum_iw_iu_iu_i^{\mathsf T}\preceq9I_r.
\]
Lift each $u_i$ to a matrix tuple $B_i$ of $S_q$ norm at most one.
Apply Lemma~\ref{lem:Schatten-Gaussian-contacts} to
$A_i=\sqrt{w_i}B_i$.
On its event, the projected Gaussian
$Z=\sum_i\sqrt{w_i}g_iu_i\sim N(0,S)$ belongs to $RK$, where
\[
 R=C\sqrt{r\min\{q,1+\log(1+k/r)\}}.
\]
Anderson's inequality transfers its mass to $\gamma_r(RK)$.
The maximum Gaussian density then gives
\[
 \ovr(K)\le C'\sqrt{\min\{q,1+\log(1+k/r)\}}.
\]
John's containment gives the remaining $\sqrt r$ branch, and
Santal\'o gives $\vr(B_X)\le\ovr(K)$.

Symmetric and Hermitian blocks are subspaces of the rectangular
spaces just treated. For finite-sided Hilbert-space blocks, choose
approximately optimal contact lifts. On their finite-dimensional
span, finite-rank truncation on the infinite side approximates
every $S_q$ norm, including $q=\infty$, uniformly on its unit
sphere. It leaves the shorter-side budget unchanged. The same
contact argument, with universal factors, therefore applies.
\end{proof}

\subsection{Explicit lower examples in the same space}

\begin{lemma}[John ellipsoid and volume of an $\ell_p$ sum of cubes]
\label{lem:lp-cube-sum}
Let $1\le p\le2$, let $b_1+\cdots+b_m=r$ with positive integers
$b_j$, and set
\[
 L_p=\left\{(x^{(1)},\ldots,x^{(m)}):
       \sum_j\|x^{(j)}\|_\infty^p\le1\right\}.
\]
Its John ellipsoid has block covariance
\begin{equation}\label{eq:lp-cube-John}
 Q_j=\left(\frac{b_j}{r}\right)^{2/p-1}I_{b_j},
\end{equation}
and
\begin{equation}\label{eq:lp-cube-volume}
 |L_p|=2^r\frac{\prod_j\Gamma(1+b_j/p)}{\Gamma(1+r/p)}.
\end{equation}
In particular, uniformly in $p$,
\begin{equation}\label{eq:lp-cube-volume-ratio}
 \vr(L_p)\ge c\prod_j b_j^{b_j/(2r)}.
\end{equation}
\end{lemma}

\begin{proof}
Coordinate sign changes and permutations within each block force
the John covariance to be $Q_j=t_jI_{b_j}$. For $p<2$, maximizing
over the ellipsoid shows that its inclusion in $L_p$ is equivalent to
\[
 \sum_j t_j^{p/(2-p)}\le1.
\]
Indeed, for the upper bound replace each block $\ell_\infty$ norm
by its Euclidean norm and apply H\"older; equality uses a single
coordinate in each block. Maximizing $\prod_jt_j^{b_j/2}$ under
the displayed constraint gives
$t_j^{p/(2-p)}=b_j/r$. For $p=2$, the inclusion condition is
$\max_jt_j\le1$, giving the same formula.

Each block cube of radius $s$ has volume $2^{b_j}s^{b_j}$.
Substitution $u_j=s_j^p$ and the Dirichlet integral over
$u_j\ge0$, $\sum u_j\le1$, give~\eqref{eq:lp-cube-volume}.
Divide it by the ellipsoid volume
\[
 |B_2^r|\prod_j(b_j/r)^{b_j(1/p-1/2)}.
\]
The elementary uniform bounds
$\Gamma(1+t)\ge(t/e)^t$ and
$\Gamma(1+t)\le(Ct)^t$ for $t\ge1/2$, together with
$|B_2^r|^{1/r}\le C'/\sqrt r$, give
\eqref{eq:lp-cube-volume-ratio}. The powers of $r$ and $p$ cancel,
leaving the displayed geometric mean of $\sqrt{b_j}$.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:Schatten-subquotient-profile}]
Suppose first $r\le k$ and set
\[
 t=\min\left\{r,\lfloor q\rfloor,
       1+\left\lfloor\log_2(k/r)\right\rfloor\right\},
\]
where the middle term is omitted for $q=\infty$.
Partition $r$ into $m=\lceil r/t\rceil$ positive integers $b_j$
differing by at most one. Then $1\le b_j\le t$, and $b_j\ge t/3$
when $t\ge2$. Let $N_j=2^{b_j-1}$ and $N=\sum_jN_j$.
As in the trace-class construction, $N\le r2^{t-1}\le k$.

For each block choose one representative of every antipodal pair
of signs in $\{-1,1\}^{b_j}$. Map $x^{(j)}$ to the $N_j$
coordinates $N_j^{-1/q}\langle\sigma,x^{(j)}\rangle$ of
$\ell_q^{N_j}$. For $q<\infty$,
\[
 2^{-b_j/q}\|x^{(j)}\|_1
 \le\left(N_j^{-1}\sum_\sigma
       |\langle\sigma,x^{(j)}\rangle|^q\right)^{1/q}
 \le\|x^{(j)}\|_1.
\]
The lower bound uses the sign matching all coordinates. Since
$b_j\le q$, its first factor is at least $1/2$.
For $q=\infty$, the sign maximum equals $\|x^{(j)}\|_1$.
The blockwise map therefore embeds
$\bigoplus_q\ell_1^{b_j}$ into $\ell_q^N$ with distortion at most
two. Duality gives a quotient of $\ell_p^N$ whose unit ball is
within a factor two of the $\ell_p$ sum of cubes in
Lemma~\ref{lem:lp-cube-sum}. Volume ratio changes by at most that
factor. Consequently its volume ratio is at least $c\sqrt t$.

Append zero coordinates to obtain a quotient of $\ell_p^k$.
The integer $t$ is universally comparable to
$\min\{r,q,1+\log(1+k/r)\}$, so this is the required lower order.
Real diagonal projection maps the unit ball of $Y_p$ onto
$B_p^k$: diagonal pinching is contractive for every Schatten norm,
and real diagonal matrices attain every vector in that ball.
The same diagonal retraction is available for symmetric,
Hermitian and finite-sided Hilbert-space blocks.

If $r>k$, the profile is bounded by a universal constant, while
every $r$-dimensional normed space has volume ratio at least one.
The admissible dimension range guarantees such a subquotient.
This completes the proof for all $r$ and all $1\le p\le2$.
\end{proof}

At $p=1$, the formula recovers the sharp trace-class subquotient
profile. At $p=2$, every subquotient is Hilbert and the extremal
volume ratio equals one. For $1<p<2$, the formula identifies
the entire transition: the $p'$ branch is reached only after the
ratio of the shorter-side budget to the output dimension becomes
exponential in $p'$.

\subsection{The upper Schatten range and the dimensions of the blocks}
\label{sec:upper-Schatten-boundary}

For $p>2$, the shorter-side budget and the final dimension no longer
determine the extremal profile. This already occurs for rank-one
rectangular blocks, each of which is a Hilbert space for every Schatten
norm. Their volume ratio identifies the additional dependence.

\begin{theorem}[Volume formula for Hilbert blocks]
\label{thm:Hilbert-block-volume}
Let $2\le p\le\infty$, let $n_1,\ldots,n_k$ be positive integers,
and put
\[
 r=\sum_{j=1}^k n_j,\qquad
 Y_p=\left(\bigoplus_{j=1}^k\ell_2^{n_j}\right)_p,
 \qquad \lambda_j=\frac{n_j}{r},\qquad
 H(\lambda)=\sum_{j=1}^k\lambda_j\log\frac1{\lambda_j}.
\]
The John ellipsoid of $B_{Y_p}$ is $B_2^r$, and
\begin{equation}\label{eq:Hilbert-block-exact-volume}
 \vr(B_{Y_p})^r
 =\frac{\Gamma(1+r/2)}{\Gamma(1+r/p)}
   \prod_{j=1}^k
      \frac{\Gamma(1+n_j/p)}{\Gamma(1+n_j/2)}.
\end{equation}
At $p=\infty$, the terms with denominator $p$ are zero and their
gamma factors are one. Uniformly in $p$, the block dimensions and $k$,
\begin{equation}\label{eq:Hilbert-block-entropy-error}
 \left|\log\vr(B_{Y_p})
       -\left(\frac12-\frac1p\right)H(\lambda)\right|
 \le\frac{C}{r}
   \left(\log(2+r)+\sum_{j=1}^k\log(2+n_j)\right).
\end{equation}
Consequently,
\begin{equation}\label{eq:Hilbert-block-entropy-profile}
 \vr(B_{Y_p})\asymp
 \exp\left[\left(\frac12-\frac1p\right)H(\lambda)\right]
\end{equation}
with universal comparison constants. All formulas apply after arbitrary
positive weighting of the blocks, since that weighting is removed by
an invertible linear map.
\end{theorem}

\begin{proof}
Uniqueness of the John ellipsoid and invariance under the product of
the orthogonal groups show that its covariance is
$\operatorname{diag}(t_j^2I_{n_j})$. Inclusion in $B_{Y_p}$ forces
$t_j\le1$, by testing a vector supported in the $j$th block.
Conversely, if $t_j\le1$, then
\[
 \left(\sum_j(t_j\|z^{(j)}\|_2)^p\right)^{1/p}
 \le\left(\sum_j\|z^{(j)}\|_2^2\right)^{1/2}
\]
for $p\ge2$, with the usual maximum at $p=\infty$.
The largest admissible ellipsoid therefore has $t_j=1$ for every $j$.

For finite $p$, integrating $\exp(-\|x\|_{Y_p}^p)$ first by blocks
and then by radial dilation gives
\[
 \Gamma(1+r/p)|B_{Y_p}|
 =\prod_j\Gamma(1+n_j/p)|B_2^{n_j}|.
\]
Insert $|B_2^n|=\pi^{n/2}/\Gamma(1+n/2)$ and divide by
$|B_2^r|$. At $p=\infty$, $B_{Y_p}$ is the Cartesian product of
the Euclidean balls, which gives the same formula directly.

For every $t\ge0$, the elementary uniform form of Stirling's estimate is
\[
 \log\Gamma(1+t)=t\log t-t+E(t),
 \qquad |E(t)|\le C_0\log(2+t),
\]
where $0\log0=0$. On $0\le t\le1$ this follows from continuity,
and for $t\ge1$ it is the usual two-sided Stirling estimate.
Substitution into \eqref{eq:Hilbert-block-exact-volume} cancels all
linear terms and all terms involving $\log2$ or $\log p$.
The remaining leading term, divided by $r$, is
\[
 \left(\frac12-\frac1p\right)
 \left(\log r-\sum_j\frac{n_j}{r}\log n_j\right)
 =\left(\frac12-\frac1p\right)H(\lambda).
\]
The error is bounded by the right side of
\eqref{eq:Hilbert-block-entropy-error}, since $p\ge2$.
Finally, $n_j\ge1$ and $\sum_jn_j=r$ imply
$\log(2+r)+\sum_j\log(2+n_j)\le C_1r$.
Exponentiation proves \eqref{eq:Hilbert-block-entropy-profile}.
\end{proof}

\begin{corollary}[Extremal Hilbert-block dimensions]
\label{cor:Hilbert-block-majorization}
Fix integers $r\ge k\ge1$ and $2<p\le\infty$.
For positive integer vectors $n=(n_1,\ldots,n_k)$ with
$\sum_jn_j=r$, the volume ratio of
$B_{(\oplus_j\ell_2^{n_j})_p}$ is strictly Schur-concave in $n$:
making the block dimensions more balanced increases the volume ratio.
More precisely, if the nonincreasing rearrangements of $n$ and $m$
satisfy
\[
 \sum_{j=1}^{\ell}n_j\ge\sum_{j=1}^{\ell}m_j
 \quad(1\le\ell<k),\qquad \sum_jn_j=\sum_jm_j=r,
\]
then the volume ratio for $n$ is at most that for $m$, with equality
if and only if the two dimension vectors are permutations of one another.

Write $r=ak+b$, where $a\ge1$ and $0\le b<k$. The maximum is
attained by $b$ blocks of dimension $a+1$ and $k-b$ blocks
of dimension $a$. The minimum is attained by
$(r-k+1,1,\ldots,1)$, up to permutation. Their values are
given by \eqref{eq:Hilbert-block-exact-volume}. At $p=2$ every
dimension vector gives volume ratio one.
\end{corollary}
\begin{proof}
At fixed $r$, the logarithm of
\eqref{eq:Hilbert-block-exact-volume} depends on the block dimensions
through $\sum_j f_p(n_j)$, where
\[
 f_p(x)=\log\Gamma(1+x/p)-\log\Gamma(1+x/2).
\]
The convergent series for the derivative of the digamma function gives
\[
 f_p''(x)
 =\sum_{m=1}^{\infty}
       \left(\frac1{(x+pm)^2}-\frac1{(x+2m)^2}\right)<0
 \qquad(x>0,\ 2<p<\infty).
\]
For $p=\infty$, the first summand in each pair is zero, so strict
concavity persists. A transfer of mass from a larger coordinate to a
smaller coordinate, stopping before the two coordinates exchange
order, strictly increases the sum of a strictly concave function
unless the transfer merely permutes the coordinates. Every
majorization comparison is a finite succession of such transfers;
this proves the stated inequality and its equality condition.

Among positive integer vectors of sum $r$, successive transfers of
one unit from a largest to a smallest coordinate terminate
when all coordinates differ by at most one. These are the stated
maximizers. Conversely, concentrating every unit above the lower
bound one into one coordinate produces $(r-k+1,1,\ldots,1)$,
which majorizes every admissible vector and is therefore the unique
minimizer up to permutation.
\end{proof}

\begin{corollary}[Identical dimension and shorter-side budget above two]
\label{cor:upper-Schatten-budget-insufficient}
For every integer $k\ge2$, set $r=k^3$. The two Schatten block spaces
\[
 Y_{p,k}^{\rm bal}
  =\left(\bigoplus_{j=1}^k M_{1,k^2}(\R)\right)_{S_p},
 \qquad
 Y_{p,k}^{\rm unbal}
  =\left(M_{1,k^3-k+1}(\R)
          \oplus\bigoplus_{j=2}^k M_{1,1}(\R)\right)_{S_p}
\]
both have real dimension $r$ and shorter-side budget $k$.
For $2\le p\le\infty$, uniformly in $p$,
\begin{align}
 \vr(B_{Y_{p,k}^{\rm bal}})
  &=k^{1/2-1/p}
       \exp\left(O\left(\frac{\log k}{k^2}\right)\right),
       \label{eq:balanced-upper-Schatten}\\
 \vr(B_{Y_{p,k}^{\rm unbal}})
  &=\exp\left(O\left(\frac{\log k}{k^2}\right)\right).
       \label{eq:unbalanced-upper-Schatten}
\end{align}
Each space is its only $r$-dimensional subquotient, up to isometry.
Hence, for every fixed $p>2$, no function of $(p,r,k)$ alone gives
the extremal volume ratios of all such fixed block spaces within
universal factors.
\end{corollary}

\begin{proof}
A real $1\times n$ matrix has a single singular value, its Euclidean
norm, so Theorem~\ref{thm:Hilbert-block-volume} applies.
For the balanced space, $\lambda_j=1/k$, so $H(\lambda)=\log k$,
and the error in \eqref{eq:Hilbert-block-entropy-error} is
$O(k\log(k^2)/k^3)=O(\log k/k^2)$.
For the unbalanced space, put $a=(k-1)/r$. Its entropy is
\[
 -(1-a)\log(1-a)+a\log r
 \le a(1+\log r)=O(\log k/k^2),
\]
where $-(1-a)\log(1-a)\le a$. The error in
\eqref{eq:Hilbert-block-entropy-error} is at most
$C(\log r+k)/r$, and therefore has the same stated upper bound.
These estimates are uniform in $p$ because $0\le1/2-1/p\le1/2$.

If $U/V$ is an $r$-dimensional subquotient of an $r$-dimensional
space $Y$, then $\dim U-\dim V=r$ forces $U=Y$ and $V=\{0\}$.
The two extremal subquotient values are thus the displayed volume
ratios. Their quotient tends to infinity as $k\to\infty$ for every
fixed $p>2$, despite identical values of $r$ and $k$.
\end{proof}

The entropy in \eqref{eq:Hilbert-block-entropy-profile} is the entropy
of the proportions of real dimensions, rather than of singular-value
counts. For $1\le p\le2$, the sharp subquotient theorem removes
this distributional dependence; the upper range already retains it
on the entire class of rank-one rectangular blocks.

\section{Centrally symmetric semidefinite lifts}
\label{sec:central-spectrahedral-lifts}

A spectrahedral lift of a body $K$ is a spectrahedron $C$ together with
an affine map $\pi$ such that $\pi(C)=K$. Here the phrase
\emph{centrally symmetric lift} means that the feasible set $C$ itself
is centrally symmetric. This is a geometric restriction on $C$.
Equivariance under a group action on the output is a separate condition;
the standard terminology and examples of equivariant lifts are
discussed in~\cite[Section~4.3]{FawziEtAlLifts}.

\begin{lemma}[Normalization at the center]
\label{lem:central-LMI-normalization}
Suppose a centrally symmetric spectrahedron $C$ has an LMI description
of size $s$ and has bounded full-dimensional image $K\subset\R^r$.
After translating its center and restricting to its affine hull, there
is a real symmetric or complex Hermitian linear pencil $A:V\to M_t$,
with $t\le s$, such that
\begin{equation}\label{eq:central-LMI-normalization}
 C=\{z\in V:\|A(z)\|_{\op}\le1\}.
\end{equation}
The image map annihilates $\ker A$, and $K$ is the unit ball of a
quotient of the matrix space $A(V)$ equipped with operator norm.
In particular, this description remains valid when the lift has
unbounded directions.
\end{lemma}

\begin{proof}
Translate a center to $0$. Its image is the center of the bounded body
$K$, so translate $K$ to $0$ as well. Work in $V=\operatorname{aff}C$,
where $0$ lies in the relative interior. Write the LMI as
$L_0+L(z)\succeq0$ with $L$ linear. If $v\in\ker L_0$, then for each
$z\in V$ a sufficiently small $\delta>0$ satisfies
$L_0\pm\delta L(z)\succeq0$. Their quadratic forms on $v$ imply
$v^*L(z)v=0$. A positive semidefinite matrix annihilates every vector
on which its quadratic form vanishes. Hence
$(L_0\pm\delta L(z))v=0$, and therefore $L(z)v=0$.
All coefficients share the kernel of $L_0$. Remove this common kernel
and conjugate by the inverse square root of the remaining positive
definite $L_0$. The LMI becomes $I_t+A(z)\succeq0$.

Central symmetry says that $I_t+A(z)\succeq0$ is equivalent, on its
feasible set, to $I_t-A(z)\succeq0$. Consequently feasibility is
equivalent to $-I_t\preceq A(z)\preceq I_t$, which is
\eqref{eq:central-LMI-normalization}. If $v\in\ker A$, then every
line $z+\R v$ through a feasible point is feasible. Boundedness of
the image forces $\pi(v)=0$. Thus $\pi$ factors through $A(V)$ and
maps its operator-norm unit ball onto $K$.
\end{proof}

\begin{theorem}[Volume and stable rank of every centrally symmetric lift]
\label{thm:central-lift-volume}
Let $K\subset\R^r$ be a symmetric convex body. Suppose a centrally
symmetric spectrahedral lift has image $L$ satisfying, after an
invertible linear change of output coordinates,
$L\subset K\subset D L$, where $D\ge1$. Let $\rho$ be the largest
stable rank of its normalized pencil from
Lemma~\ref{lem:central-LMI-normalization}. Then
\begin{equation}\label{eq:central-lift-volume}
 \ovr(K)\le CD\Psi_r(\rho).
\end{equation}
Consequently
\begin{equation}\label{eq:central-lift-stable-rank-lower}
 \rho\ge r\left[
 \exp\left(\frac{\ovr(K)^2}{C^2D^2}-1\right)-1
 \right]_+.
\end{equation}
The same lower bound holds for the LMI size. The number of auxiliary variables is unrestricted. More generally, if $E$ is the operator-norm space of the normalized pencil, then
\begin{equation}\label{eq:central-lift-all-moments}
 \ovr(K)\le CD\sqrt{\min\left\{r,
 \inf_{p\ge1}\bigl[p+\log_+(\Theta_p(E)/r)\bigr]\right\}},
\end{equation}
and every $p\ge1$ satisfies
\begin{equation}\label{eq:central-lift-moment-lower}
 \Theta_p(E)\ge r\left[
 \exp\left(\frac{\ovr(K)^2}{C^2D^2}-p\right)-1\right]_+.
\end{equation}
\end{theorem}

\begin{proof}
The normalization lemma writes $L$ as the unit ball of a quotient of
the matrix space of the entire lift pencil. Apply
Theorem~\ref{thm:stable-rank-subquotients} and then
Lemma~\ref{lem:ovr-norm-comparison}. Solving the logarithmic upper
bound for $\rho$ gives~\eqref{eq:central-lift-stable-rank-lower}.
The normalized pencil has matrix size at least $\rho$, and that size
is at most the original LMI size. Apply Theorem~\ref{VSP-thm:subquotients} to the same quotient and use the norm-comparison lemma to obtain~\eqref{eq:central-lift-all-moments}. If $\ovr(K)^2/(C^2D^2)>p$, rearranging its $p$-th branch gives $\Theta_p(E)\ge r\exp(\ovr(K)^2/(C^2D^2)-p)$; otherwise~\eqref{eq:central-lift-moment-lower} has zero right side.
\end{proof}

\begin{corollary}[Cross-polytopes and trace-norm balls]
\label{cor:central-lift-l1}
A centrally symmetric spectrahedral lift that represents $B_1^r$
within distortion $D$ has largest normalized-pencil stable rank and
LMI size at least
\begin{equation}\label{eq:central-lift-l1}
 r\left[\exp\left(\frac{cr}{D^2}-1\right)-1\right]_+.
\end{equation}
For the real $d\times d$ nuclear-norm ball, the same assertion holds
with $r$ replaced by $d$. More generally, if $1\le p\le2$, a
centrally symmetric lift of the Schatten $p$-norm ball on
$a\times b$ matrices, within distortion $D$, satisfies the lower bound
\begin{equation}\label{eq:central-lift-Sp}
 k\left[\exp\left(\frac{c k^{2/p-1}}{D^2}-1\right)-1\right]_+,
 \qquad k=\min(a,b).
\end{equation}
\end{corollary}

\begin{proof}
The L\"owner ellipsoid of $B_p^k$, $1\le p\le2$, is $B_2^k$.
Indeed the sign and permutation symmetries force a spherical
ellipsoid, the body lies in $B_2^k$, and it contains every $\pm e_i$.
The volume formula
\[
 |B_p^k|=
 \frac{2^k\Gamma(1+1/p)^k}{\Gamma(1+k/p)}
\]
and the corresponding Euclidean formula give
$\ovr(B_p^k)\ge c_0 k^{1/p-1/2}$, uniformly for $1\le p\le2$.
Apply~\eqref{eq:central-lift-stable-rank-lower}.
For a Schatten ball, restrict the output to the real diagonal
$k$-dimensional subspace. The inverse image of that subspace is still
a centrally symmetric spectrahedron of the same LMI size, with
stable rank at most that of the original pencil. Its image is the
required diagonal section, which lies between the corresponding
distorted copies of $B_p^k$.
\end{proof}

\begin{proposition}[Minimum size with unrestricted auxiliary variables]
\label{prop:exact-central-lift-size}
The smallest LMI size of a centrally symmetric spectrahedral lift of
$B_1^r$ is $2^r$. The smallest LMI size of a centrally symmetric
spectrahedral lift of the real $d\times d$ nuclear-norm ball is
$2^d$.
\end{proposition}

\begin{proof}
Let $\pi(C)=B_1^r$, with $C$ centrally symmetric about $0$.
Choose $z_i\in C$ with $\pi(z_i)=e_i$ and define
$T x=\sum_i x_i z_i$. Symmetry and convexity imply $T(B_1^r)\subset C$,
while $\pi T=I$ gives the converse implication
$Tx\in C\Longrightarrow x\in B_1^r$. Thus
\begin{equation}\label{eq:l1-projective-section}
 T^{-1}(C)=B_1^r.
\end{equation}
This is the elementary projectivity property of finite-dimensional
$\ell_1$: its quotient map has a norm-one linear right inverse.

Restrict the original LMI to the section $T(\R^r)$ and remove its
common kernel at the origin as in
Lemma~\ref{lem:central-LMI-normalization}. Its determinant is a
nonzero polynomial of degree at most the LMI size. It vanishes on
each relatively open facet of $B_1^r$, so each of the $2^r$ distinct
facet-defining linear polynomials divides it. The size is at least
$2^r$. This is the standard facet-degree obstruction; see
\cite[Lemma~5.1]{SPWRotation}. The diagonal LMI containing one
inequality $1-\langle\sigma,x\rangle\ge0$ for each
$\sigma\in\{-1,1\}^r$ attains size $2^r$.

For the nuclear-norm ball, restrict the output to diagonal matrices
and apply the first conclusion with $r=d$. The size-$2^d$ direct
spectrahedral representation of Saunderson--Parrilo--Willsky
\cite[Theorems~1.2 and~1.4]{SPWRotation} attains the bound. Its feasible
set is the nuclear-norm ball itself and is centrally symmetric.
\end{proof}

\begin{theorem}[Minimum central lift size for weighted square trace class]
\label{thm:block-trace-central-size}
Let
\[
 Z=\bigoplus_{j=1}^{\ell}M_{d_j}(\R),\qquad
 \|z\|_Z=\sum_{j=1}^{\ell}w_j\|z_j\|_*,
 \qquad w_j>0,\qquad k=\sum_{j=1}^{\ell}d_j.
\]
The least LMI size of an centrally symmetric feasible lift of
$B_Z$ is $2^k$, regardless of the number of auxiliary variables.
A direct spectrahedral representation attains that size.
There is an ordinary semidefinite lift of size $2k$.
\end{theorem}
\begin{proof}
The blockwise change $z_j\mapsto w_jz_j$ removes the weights.
The real diagonal section of $B_Z$ is $B_1^k$. If $\pi(C)=B_Z$
and $C$ is centrally symmetric, then
$C\cap\pi^{-1}(\text{diagonal subspace})$ is a centrally symmetric
spectrahedral lift of this section with the same LMI size.
Proposition~\ref{prop:exact-central-lift-size} gives the lower bound
$2^k$.

For each square block, the direct representation of
Saunderson--Parrilo--Willsky~\cite[Theorem~1.2]{SPWRotation} gives a
real symmetric linear pencil
$L_j:M_{d_j}(\R)\to\Sym_{2^{d_j}}(\R)$ with
\[
 \{z_j:L_j(z_j)\preceq I\}=\{z_j:\|z_j\|_*\le1\}.
\]
Positive homogeneity of the two gauges implies
$\lambda_{\max}(L_j(z_j))=\|z_j\|_*$ for every $z_j$.
Set $m_j=2^{d_j}$ and define the Kronecker sum
\[
 L(z)=\sum_{j=1}^{\ell}
       I_{m_1}\otimes\cdots\otimes I_{m_{j-1}}
       \otimes L_j(z_j)\otimes
       I_{m_{j+1}}\otimes\cdots\otimes I_{m_\ell}.
\]
The summands act on separate tensor factors. Their eigenvalues add,
so
\[
 \lambda_{\max}(L(z))=\sum_j\lambda_{\max}(L_j(z_j))
                     =\sum_j\|z_j\|_*.
\]
Thus $I_{2^k}-L(z)\succeq0$ represents $B_Z$ directly. Its feasible
set is centrally symmetric because it is the norm ball $B_Z$.

For the ordinary lift, introduce symmetric $d_j\times d_j$
matrices $X_j,Y_j$ and require
\[
 \bigoplus_{j=1}^{\ell}
 \begin{pmatrix}X_j&z_j\\z_j^{\mathsf T}&Y_j\end{pmatrix}\succeq0,
 \qquad
 \sum_j(\tr X_j+\tr Y_j)=2.
\]
The nuclear-norm variational identity
$2\|z_j\|_*=
\min\{\tr X_j+\tr Y_j:
 \left(\begin{smallmatrix}X_j&z_j\\z_j^{\mathsf T}&Y_j\end{smallmatrix}\right)
 \succeq0\}$
shows that the projected body is $B_Z$. Any unused trace is added
to a diagonal block. The positive semidefinite block has total size
$2\sum_jd_j=2k$.
\end{proof}

The same parameter $k$ therefore governs two different scales:
the sharp subquotient volume profile depends logarithmically on
$1+k/r$, while an centrally symmetric feasible lift of the
whole real square trace-class ball has size $2^k$.

The direct nuclear-norm representation and the facet-degree argument
are established results. Proposition~\ref{prop:exact-central-lift-size}
applies them after the section given by projectivity, allowing an
arbitrary centrally symmetric feasible lift.

The geometric restriction on the lift is essential. The classical
polyhedral lift
\[
 B_1^r=\left\{x:\exists t,\quad
    \sum_i t_i=1,\quad -t_i\le x_i\le t_i\ (1\le i\le r)\right\}
\]
has only $2r$ inequalities~\cite[Example~1.1]{FawziEtAlLifts}.
Its feasible set is a simplex. The nuclear-norm ball likewise has
the size-$2d$ lift
\[
 \left\{Z:\exists X,Y,\quad
 \begin{pmatrix}X&Z\\Z^{\mathsf T}&Y\end{pmatrix}\succeq0,
 \quad\tr X+\tr Y=2\right\},
\]
as recorded in~\cite[Example~1.5]{SPWRotation}. For $r,d\ge2$, respectively,
these feasible sets are not centrally symmetric. In particular, central symmetry of the
output body does not impose central symmetry on its lift.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=1.5,
 x={(1cm,0cm)},y={(.35cm,.48cm)},z={(0cm,.85cm)}]
\begin{scope}
\coordinate (a) at (1,0,1);\coordinate (b) at (0,1,1);
\coordinate (c) at (-1,0,1);\coordinate (d) at (0,-1,1);
\coordinate (aa) at (1,0,-1);\coordinate (bb) at (0,1,-1);
\coordinate (cc) at (-1,0,-1);\coordinate (dd) at (0,-1,-1);
\fill[Blue!7] (a)--(b)--(c)--(d)--cycle;
\draw[gray!65] (a)--(b)--(c)--(d)--cycle;
\draw[gray!65] (aa)--(bb)--(cc)--(dd)--cycle;
\draw[gray!65] (a)--(aa) (b)--(bb) (c)--(cc) (d)--(dd);
\filldraw[fill=Teal!20,draw=Teal,thick]
 (1,0,0)--(0,1,0)--(-1,0,0)--(0,-1,0)--cycle;
\fill[Coral] (0,0,0) circle (.025);
\node[align=center] at (0,0,1.9)
 {Centrally symmetric feasible set};
\node[align=center] at (0,0,-1.8)
 {$T^{-1}C=B_1^2$\\a linear section realizes the output};
\end{scope}
\begin{scope}[shift={(3.6,0,0)}]
\coordinate (p) at (1,0,1);\coordinate (q) at (-1,0,1);
\coordinate (u) at (0,1,-1);\coordinate (v) at (0,-1,-1);
\fill[Amber!8] (p)--(u)--(v)--cycle;
\draw[gray!65] (p)--(q)--(u)--(p)--(v)--(q);
\draw[gray!65,dashed] (u)--(v);
\filldraw[fill=Amber!25,draw=Amber,thick]
 (.5,.5,0)--(-.5,.5,0)--(-.5,-.5,0)--(.5,-.5,0)--cycle;
\fill[Coral] (0,0,0) circle (.025);
\node[align=center] at (0,0,1.9)
 {The ordinary simplex lift};
\node[align=center] at (0,0,-1.8)
 {$|x|\le(1+z)/2,\quad |y|\le(1-z)/2$\\
 $\exists z$ gives $|x|+|y|\le1$};
\end{scope}
\end{tikzpicture}
\caption{The two-dimensional cross-polytope illustrates the geometric
distinction. On the left a central diamond section of a symmetric prism
is a linear copy of the projected diamond. On the right the tetrahedron
with vertices $(\pm1,0,1)$ and $(0,\pm1,-1)$ projects to the same diamond;
its middle section is the indicated square. In dimension $r$, centrally
symmetric feasible lifts require LMI size $2^r$, while the ordinary
simplex lift uses $2r$ scalar inequalities.}
\label{fig:central-versus-simplex-lift}
\end{figure}

\begin{theorem}[Quantitative asymmetry of a small lift]
\label{thm:lift-asymmetry}
Let a spectrahedron $C$ have image $K\subset\R^r$, where $K=-K$ is a
convex body. Suppose $z_0\in\operatorname{relint}C$ projects to $0$
and, for some $a\ge1$,
\begin{equation}\label{eq:lift-asymmetry-assumption}
 -(C-z_0)\subset a(C-z_0).
\end{equation}
Normalize the LMI at $z_0$ by removing its common kernel and whitening
its constant term, and let $\rho$ be the largest stable rank of the
resulting linear pencil. Then
\begin{equation}\label{eq:lift-asymmetry}
 \ovr(K)\le Ca\Psi_r(\rho).
\end{equation}
If the lift has size $s$, one may replace $\rho$ by $s$.
In particular, every such lift of $B_1^r$ satisfies
\begin{equation}\label{eq:crosspolytope-asymmetry}
 a\ge c\sqrt{\frac{r}{\min\{r,1+\log(1+s/r)\}}}.
\end{equation}
\end{theorem}

\begin{proof}
Put $C_0=C-z_0$ and $D=C_0\cap(-C_0)$.
Equation~\eqref{eq:lift-asymmetry-assumption}, after multiplication
by $-1/a$, implies $a^{-1}C_0\subset-C_0$.
Convexity and $0\in C_0$ also give $a^{-1}C_0\subset C_0$.
Therefore
\[
 a^{-1}C_0\subset D\subset C_0,
 \qquad a^{-1}K\subset\pi(D)\subset K.
\]
The kernel reduction at an interior point uses the same two-sided
local perturbation argument as
Lemma~\ref{lem:central-LMI-normalization}. If the normalized inequality
for $C_0$ is $I+A(z)\succeq0$, then
$D=\{z:\|A(z)\|_{\op}\le1\}$. Thus $\pi(D)$ is a quotient of the
operator-norm pencil and Theorem~\ref{thm:stable-rank-subquotients}
applies. The two inclusions and the norm-comparison lemma prove
\eqref{eq:lift-asymmetry}. Use $\rho\le s$ and
$\ovr(B_1^r)\ge c_0\sqrt r$ for the last assertion.
\end{proof}

The infimum of admissible $a$ at a fixed center is the Minkowski
asymmetry at that center. Under the hypotheses of
Theorem~\ref{thm:lift-asymmetry}, the entropy construction in
\cite[Theorem~B and Corollary~7.2]{ErcanLifts} gives
\begin{equation}\label{eq:lift-asymmetry-combined}
 \ovr(K)\le C\min\left\{\sqrt r,\ a\Psi_r(\rho),\
                    \sqrt{(a+1)\log s}\right\}.
\end{equation}
The stable-rank term retains information about the normalized pencil
and remains useful alongside the entropy term. For example, when
$s\asymp\rho\asymp r$, these two terms have orders $a$ and
$\sqrt{(a+1)\log r}$, respectively, and control different asymmetry
regimes. The entropy estimate also holds for every Banach subquotient,
with its output dimension in the first term.

For the cross-polytope, the companion proves the full joint
logarithmic profile~\cite[Theorem~A]{ErcanLifts}:
\begin{equation}\label{eq:crosspolytope-joint-profile}
 \log s_*(r,D,a)\asymp\log(1+r)+\frac{r}{aD^2},
 \qquad r\ge1,\quad a,D\ge1.
\end{equation}
Here $s_*$ is the minimum size of a polyhedral, real semidefinite,
or complex semidefinite lift satisfying
\eqref{eq:lift-asymmetry-assumption} at a relative-interior point
over zero and $B_1^r\subset\pi(C)\subset DB_1^r$; each of the three
minima has the displayed order. The approximating image may be
nonsymmetric. Every such lift obeys
$\log s\ge r/(2aD^2)$, and balanced block lifts give the matching
logarithmic upper bound. Thus polynomial-size exact lifts require
$a=\Omega(r/\log r)$, and this asymmetry order permits polynomial
size. The exact polynomial prefactors and the optimum asymmetry
at a prescribed linear size are not determined by
\eqref{eq:crosspolytope-joint-profile}.

\begin{proposition}[Approximate upper construction]
\label{prop:crosspolytope-approx-upper}
There is a universal $C$ such that, for $r\ge2$ and
$1\le D<\sqrt r$, there is an injective diagonal matrix pencil
$B:\R^r\to\R^{N\times N}$ satisfying
\begin{equation}\label{eq:crosspolytope-approx-upper}
 D^{-1}\|x\|_1\le\|B(x)\|_{\op}\le\|x\|_1,
 \qquad
 N\le Cr\log(2D)\exp(Cr/D^2).
\end{equation}
Its largest stable rank is at most $N$, and its norm ball has a
centrally symmetric LMI description of size $2N$. For
$D\ge\sqrt r$, a row-matrix Euclidean representation has stable rank
one and distortion at most $D$.
\end{proposition}

\begin{proof}
For $1\le D<8$, use one representative of each antipodal pair of
signs in $\{-1,1\}^r$ as the diagonal linear forms. The resulting
norm equals $\|x\|_1$, and $N=2^{r-1}$ satisfies the stated
upper bound after increasing $C$.

Suppose $8\le D<\sqrt r$, and set $h=\lceil16r/D^2\rceil$.
Then $1\le h\le r$ and $h\le17r/D^2$.
Partition $[r]$ into $h$ blocks of size at most
$\lceil r/h\rceil\le2r/h$. For a fixed $x$, a Rademacher sum on a
nonzero block, with variance $v^2$, has fourth moment at most $3v^4$.
Paley--Zygmund applied to its square and symmetry give
\[
 \mathbb P\left\{\sum_{i\in I}\epsilon_ix_i\ge v/\sqrt2\right\}
 \ge1/24.
\]
For a zero block the required event has probability one. On the
intersection of these independent block events,
\[
 \sum_i\epsilon_ix_i
 \ge\frac1{\sqrt2}\sum_I\|x_I\|_2
 \ge\frac12\sqrt{h/r}\,\|x\|_1
 \ge\frac2D\|x\|_1.
\]
Thus the event has probability at least $\pi=24^{-h}$, uniformly in
the fixed vector $x$.

Take a $1/D$-net $\mathcal N$ of the $\ell_1$ unit sphere in its
own norm, with $|\mathcal N|\le(1+2D)^r$. Choose
\[
 N=\left\lceil\pi^{-1}\bigl(r\log(1+2D)+1\bigr)\right\rceil
\]
independent sign vectors. A union bound shows that with positive
probability every $x\in\mathcal N$ has one selected sign vector
with inner product at least $2/D$. Each sign functional has
$\ell_1$ dual norm one. Approximating an arbitrary unit vector by
a net point therefore gives maximum absolute inner product at
least $1/D$. Place these sign functionals on the diagonal of $B$.
The upper inequality in~\eqref{eq:crosspolytope-approx-upper} is
automatic, and the lower inequality proves injectivity.
The row count follows from $h\le17r/D^2$.

Finally, $x\mapsto x^{\mathsf T}$ has operator norm $\|x\|_2$ and
stable rank one, while
$\|x\|_1/\sqrt r\le\|x\|_2\le\|x\|_1$.
\end{proof}

Together, Corollary~\ref{cor:central-lift-l1} and
Proposition~\ref{prop:crosspolytope-approx-upper} identify the exponential
$r/D^2$ scale whenever it dominates the logarithms of the displayed
prefactors. The lower bound applies to all centrally symmetric lifts;
the upper construction uses diagonal matrices and no auxiliary
variables.

The corresponding interpolation for a single real $d\times d$
nuclear-norm ball remains open: does its minimum lift size satisfy
$\log s_*\asymp\log(1+d)+d/(aD^2)$ uniformly in $a,D\ge1$?
The diagonal section supplies the lower bound, while
Theorem~\ref{thm:block-trace-central-size} gives the exact central
endpoint. The ordinary trace-two lift has size $2d$ and asymmetry
$2d-1$; see~\cite[Corollary~4.2 and Section~8]{ErcanLifts}.
The cross-polytope block construction establishes
\eqref{eq:crosspolytope-joint-profile} without supplying this
interpolation for the full matrix ball.

\section{Every matrix level and the coefficient trace form}
\label{sec:complete-matrix-levels}

For a complex linear matrix space $E$, write $M_k(E)$ for block matrices
with entries in $E$. A linear map $T:E\to F$ acts entrywise at level
$k$; this map is denoted $T^{(k)}$. The operator norms are the ordinary
operator norms of these block matrices. A map is a complete contraction
if every $T^{(k)}$ has norm at most one. The scalar compression theorem
controls $k=1$. The following construction controls every $k$
simultaneously and retains the Hilbert--Schmidt inner product.

Finite-dimensional subspaces of compact operators admit arbitrarily
accurate matrix models in completely bounded distance, as explained
by Pisier~\cite[pp.~162--163]{PisierExact}. Dimension alone does not
bound the size of a fixed-distortion model even within the class of
one-exact operator spaces~\cite[p.~176]{PisierExact}. Here the largest
stable rank of the given Hilbert--Schmidt representation gives a
quantitative additional parameter; the trace form is also retained.

\begin{theorem}[Complete embedding with the trace inner products]
\label{thm:complete-trace-embedding}
Let $E\subset S_2(H,K)$ be a complex linear space of
Hilbert--Schmidt operators between arbitrary Hilbert spaces, with
complex dimension $r\ge1$ and largest stable rank at most $\rho$. For $0<\varepsilon<1$, there is a
complex linear map $T:E\to M_{s,t}(\mathbb C)$ with
\begin{equation}\label{eq:complete-side-count}
 s,t\le C\varepsilon^{-1}r^2\rho
\end{equation}
such that, for every $k\ge1$ and every $X\in M_k(E)$,
\begin{align}
 (1-\varepsilon)\|X\|_{\op}
 &\le\|T^{(k)}X\|_{\op}\le\|X\|_{\op},
 \label{eq:complete-op-embedding}\\
 \|T^{(k)}X\|_F&=\|X\|_F.
 \label{eq:complete-F-embedding}
\end{align}
In particular, $\tr(T(A)^*T(B))=\tr(A^*B)$ for every $A,B\in E$.
The same result holds for real Hilbert--Schmidt operator spaces at real matrix levels.
Complexification of a real matrix space changes $\rho$ by at most a
factor of two, so it gives the corresponding complex-level statement.
\end{theorem}

\begin{proof}
Choose an operator-norm Auerbach basis $A_1,\ldots,A_r$ with coordinate functionals $\phi_i$ of norm one. Scalar functionals have complete norm equal to their norm: evaluate $\phi^{(k)}(X)$ between unit vectors and apply $\phi$ to their compression of $X$. Hence, for $X=\sum_iX_i\otimes A_i$,
\begin{equation}\label{eq:coordinate-amplification}
 \|X_i\|_{\op}\le\|X\|_{\op},\qquad
 \left\|\sum_iX_i^*X_i\right\|_{\op},\quad
 \left\|\sum_iX_iX_i^*\right\|_{\op}\le r\|X\|_{\op}^2.
\end{equation}
Put $V_L=\sum_iA_iA_i^*$, $V_R=\sum_iA_i^*A_i$, and $\zeta=2\varepsilon-\varepsilon^2$. Both variance traces are at most $r\rho$. Let $P,Q$ be their spectral projections on eigenvalues at least $\zeta/(2r)$. Then
\[
 \rank P,\rank Q\le2r^2\rho/\zeta.
\]
Row--column factorization, with tensor factors interchanged on the left, gives
\[
 \|(I\otimes(I-P))X\|_{\op}^2\le\tfrac\zeta2\|X\|_{\op}^2,
 \quad\|X(I\otimes(I-Q))\|_{\op}^2\le\tfrac\zeta2\|X\|_{\op}^2.
\]
The orthogonal range splitting and then the orthogonal domain splitting imply
\[
 \|X\|_{\op}^2\le
 \|(I\otimes P)X(I\otimes Q)\|_{\op}^2+\zeta\|X\|_{\op}^2.
\]
Thus $T_0(A)=PAQ$ is completely contractive with lower bound $1-\varepsilon$ at every level.

Its trace deficit $b(A,B)=\tr(A^*B)-\tr(T_0(A)^*T_0(B))$ is positive. Factor it as $b(A,B)=\sum_{j=1}^{\ell}\overline{f_j(A)}f_j(B)$, where $\ell\le r$ and $\|f_j\|^2\le\rho$. For each nonzero $f_j$, take $n_j=\lceil\|f_j\|^2\rceil$ diagonal copies of $f_j/\sqrt{n_j}$. Their direct sum $D$ is completely contractive and has trace form $b$. It uses at most $\ell(1+\rho)\le2r\rho$ diagonal entries. The map $T=T_0\oplus D$ preserves the original trace form and retains the complete lower bound. Therefore
\[
 s,t\le\frac{2r^2\rho}{2\varepsilon-\varepsilon^2}+2r\rho
 \le4\varepsilon^{-1}r^2\rho.
\]
Equality of coefficient trace forms gives the amplified Hilbert--Schmidt equality by summing over matrix entries.

For a real source use a real Auerbach basis and real scalar functionals. Complexification satisfies
\[
 \|A+iB\|_F^2\le\rho(\|A\|_{\op}^2+\|B\|_{\op}^2)
 \le2\rho\|A+iB\|_{\op}^2,
\]
which proves the final assertion.
\end{proof}

The map in Theorem~\ref{thm:complete-trace-embedding} is a linear
embedding. Its additional trace-restoring block means that it need
not have the pure form $A\mapsto PAQ$.

\begin{corollary}[Every matrix-level quotient norm]
\label{cor:complete-quotient-embedding}
With $T$ as above, let $F\subset E$ be any linear subspace. At every
matrix level, $T$ induces an isomorphism from $E/F$ to $T(E)/T(F)$
whose norm is at most one and whose inverse norm is at most
$(1-\varepsilon)^{-1}$. The same bounds hold after further linear
subspaces and quotients.
\end{corollary}
\begin{proof}
Apply~\eqref{eq:complete-op-embedding} to $X+Y$ for every
$Y\in M_k(F)$, and take the infimum over $Y$. Restrictions preserve
the inequalities, and quotienting preserves them by the same
argument.
\end{proof}

Scalar stable rank alone does not permit the scalar side count
$O(r+\rho)$ while preserving trace inner products and every matrix
level. The following example makes the distinction quantitative.

\begin{proposition}[An amplification obstruction]
\label{prop:amplified-stable-rank-obstruction}
For every integer $r\ge2$ there are an integer $N$ and a real diagonal
$r$-dimensional matrix space $E\subset M_N(\R)$ such that
\begin{equation}\label{eq:amplified-scalar-rank}
 \frac Nr\le\rho(E)\le\frac{64N}{49r},
\end{equation}
whereas the following holds. If a linear map
$T:E_{\mathbb C}\to M_{s,t}(\mathbb C)$ preserves Hilbert--Schmidt
inner products and satisfies
$\|T^{(k)}X\|_{\op}\le L\|X\|_{\op}$ at every level, then
\begin{equation}\label{eq:amplified-side-lower}
 \min\{s,t\}\ge N/L^2.
\end{equation}
Thus all-level trace-preserving embeddings can require a side of
order $r\rho(E)$, even for a diagonal source space.
\end{proposition}

\begin{proof}
Choose a finite $1/2$-net of the Euclidean unit sphere of $\R^r$ and
close it under all coordinate sign changes and permutations. Write
the resulting set, without repeated points, as $u_1,\ldots,u_N$.
Its symmetries and unit vector lengths imply
\[
 \sum_{j=1}^N u_ju_j^{\mathsf T}=\frac Nr I_r.
\]
Define $A(x)=\operatorname{diag}(\langle u_j,x\rangle)_{j=1}^N$.
For a Euclidean unit vector $x$, some net point is within $1/2$ of
$x$, and its inner product with $x$ is at least $7/8$. Therefore
\[
 \tfrac78\|x\|_2\le\|A(x)\|_{\op}\le\|x\|_2,
 \qquad \|A(x)\|_F^2=\tfrac Nr\|x\|_2^2,
\]
which proves~\eqref{eq:amplified-scalar-rank}.

There are complex Hermitian matrices $\Gamma_1,\ldots,\Gamma_r$ of
a common size $k$ with
\[
 \Gamma_i\Gamma_j+\Gamma_j\Gamma_i=2\delta_{ij}I_k.
\]
For completeness, set $k=2^m$, $m=\lceil r/2\rceil$, and use the
first $r$ matrices in
\[
 Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(m-j)},\qquad
 Z^{\otimes(j-1)}\otimes Y\otimes I^{\otimes(m-j)}
 \quad(1\le j\le m),
\]
where $X,Y,Z$ are the Pauli matrices.
Put $A_i=A(e_i)$ and $W=\sum_i\Gamma_i\otimes A_i$.
Up to a permutation of tensor factors, $W$ is block diagonal with
blocks $\sum_i(u_j)_i\Gamma_i$. Every such block squares to $I_k$.
Hence $\|W\|_{\op}=1$ and $\|W\|_F^2=kN$.
Preservation of coefficient inner products gives
$\|T^{(k)}W\|_F^2=kN$, while the assumed level bound gives
$\|T^{(k)}W\|_{\op}\le L$. Its rank is at most $k\min(s,t)$.
The inequality $\|B\|_F^2\le\rank(B)\|B\|_{\op}^2$ proves
\eqref{eq:amplified-side-lower}.
\end{proof}

The subquotient-volume theorem uses scalar Gaussian combinations and retains the scalar compression size $O(r+\rho)$. The complete model preserves every block-matrix norm and the full trace form; its proof uses the two variance spectra before restoring the missing form.

\section{Logarithmic small balls and effective variance rank}\label{RRS-sec:hereditary}
\begin{theorem}[Small balls with effective variance rank]
\label{RRS-thm:hereditary}
For every $\tau>0$ there is $\kappa_\tau>0$ such that the following holds. Let $B_1,\ldots,B_m$ be real symmetric matrices of any common finite size. Suppose
\[
 Q=\sum_iB_i^2\preceq vI,\qquad \tr Q\le sv,
 \qquad v>0,\quad s>0.
\]
With $\mathcal L_m(s)=1+\log(2\max\{m,s\}/m)$,
\begin{equation}\label{RRS-eq:hereditary}
 \gamma_m\left\{x:\left\|\sum_i x_iB_i\right\|_{\op}
 <\kappa_\tau\sqrt v\,\mathcal L_m(s)\right\}\ge e^{-\tau m}.
\end{equation}
For $Q\ne0$, one may take $v=\|Q\|_{\op}$ and $s=\tr Q/\|Q\|_{\op}$.
\end{theorem}

The proof refines the matrix interpolation of Akbas--Sra and Song--Zhang. Song--Zhang already integrate the independent derivative directions through completely positive maps before estimating the remaining common Gaussian factors \cite[Proposition~5.1, equations~(33)--(38); Lemma~6.16, equations~(52)--(56)]{SongZhang}. Their Lemma~8.41 retains a trace-sensitive barrier estimate. Here the variance trace is kept in the diagonal endpoint as well, and the parameter choice closes the bound uniformly in the effective-rank ratio $s/m$.

\begin{lemma}[Gaussian trace moments]\label{lem:trace-moment}
Let $Z=\sum_i g_iC_i$ be a real symmetric Gaussian matrix series, and suppose $Q_C=\sum_iC_i^2\preceq uI$. For every integer $p\ge1$,
\begin{equation}\label{eq:trace-moment}
 \E\tr|Z|^{2p}\le(2p-1)!!\,u^{p-1}\tr Q_C.
\end{equation}
\end{lemma}
\begin{proof}
The case $p=1$ is equality. Gaussian integration by parts gives, for $p\ge2$,
\[
 \E\tr Z^{2p}=\sum_i\sum_{\ell=0}^{2p-2}
 \E\tr(C_iZ^\ell C_iZ^{2p-2-\ell}).
\]
Put $k=2p-2$ and diagonalize $Z$. Weighted Young's inequality and symmetry of $|(C_i)_{ab}|^2$ show that
\[
 \left|\tr(C_iZ^\ell C_iZ^{k-\ell})\right|
 \le\sum_{a,b}|(C_i)_{ab}|^2
 \left(\frac\ell k|\lambda_b|^k+\frac{k-\ell}k|\lambda_a|^k\right)
 =\tr(C_i^2|Z|^k).
\]
Summing gives $\E\tr Z^{2p}\le(2p-1)u\E\tr|Z|^{2p-2}$. Iteration proves the claim.
\end{proof}

\begin{lemma}[Independent factors in a matrix product]\label{lem:independent-factors}
Let a word $W=Z_1\cdots Z_q$ contain $j$ independent centered symmetric Gaussian matrix factors and $r=q-j$ fixed symmetric factors. Each Gaussian factor occurs in one position, has variance norm at most $u$, and has variance trace at most $T$. If $r>0$, then
\begin{equation}\label{eq:independent-product}
 \E\|W\|_F^2\le u^j\prod_{\ell:\,Z_\ell\text{ fixed}}\|Z_\ell\|_{S_{2r}}^2.
\end{equation}
If $r=0$, the upper bound is $Tu^{q-1}$.
\end{lemma}
\begin{proof}
A Gaussian factor $Z=\sum_i g_iC_i$ defines the positive map $\Phi(X)=\sum_iC_iXC_i$. For $X\succeq0$, this map satisfies
\begin{equation}\label{eq:CP-contraction}
 \|\Phi(X)\|_{S_p}\le u\|X\|_{S_p}\qquad(1\le p\le\infty).
\end{equation}
Indeed, $\Phi(I)\preceq uI$ and $\Phi$ is self-adjoint for the trace pairing. If $0\preceq E\preceq I$ and $\tr E=k$, then $0\preceq\Phi(E)\preceq uI$ and $\tr\Phi(E)\le uk$. Ky Fan's variational formula implies $s(\Phi(X))\prec_w u s(X)$, proving \eqref{eq:CP-contraction}.

Compute $\E(W^*W)$ from its innermost pair of factors. Starting with $X_0=I$, a fixed factor replaces $X$ by $ZXZ$, while an independent Gaussian factor replaces it by $\Phi(X)$. Each intermediate matrix is positive. If $r>0$, start at Schatten exponent $\infty$ and increase its reciprocal by $1/r$ at each fixed factor. H\"older's inequality gives
\[
 \|ZXZ\|_{S_p}\le\|Z\|_{S_{2r}}^2\|X\|_{S_{p_0}},
 \qquad \frac1p=\frac1{p_0}+\frac1r.
\]
There are $r$ such steps, so the last exponent is $1$. The Gaussian steps cost at most $u$ by \eqref{eq:CP-contraction}. This proves \eqref{eq:independent-product}. If $r=0$, the first Gaussian step gives a matrix of trace at most $T$, and each later step contracts the trace by at most $u$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=Blue,fill=Blue!7,rounded corners,minimum width=2cm,minimum height=.65cm] (a) at (-2.5,0) {$A(g)$};
\node[draw=Amber,fill=Amber!9,rounded corners,minimum width=2cm,minimum height=.65cm] (h) at (0,0) {$H(h)$};
\node[draw=Blue,fill=Blue!7,rounded corners,minimum width=2cm,minimum height=.65cm] (b) at (2.5,0) {$B(g)$};
\node[anchor=east] at (-3.7,0) {$W=$};
\node[above=3pt of h] {independent direction};
\draw[-{Latex},Amber,thick] (h.south)--(0,-.9);
\node[align=center] at (0,-1.45) {$\E_h\|A(g)H(h)B(g)\|_F^2
 =\tr\!\bigl(B(g)\,\Phi(A(g)^2)\,B(g)\bigr)$\\[5pt]
 $\displaystyle\le u\,\|A(g)\|_{S_4}^2\|B(g)\|_{S_4}^2$};
\end{tikzpicture}
\caption{One independent derivative direction in a word of length three. Integrating that direction first replaces its two occurrences in $W^*W$ by the positive map $\Phi$, whose Schatten norm is at most $u$. Only four common Gaussian factors remain in the moment estimate. Lemma~\ref{lem:independent-factors} repeats this contraction for every derivative direction.}\label{fig:independent-directions}
\end{figure}

For $|z|<1$, define
\[
 \ell(z)=-\log(1-z^2),\qquad
 r_q(z)=\sum_{k=q}^{\infty}\frac{z^{2k}}k,
 \qquad v_{q,a,b}(z)=b\ell(z)+(a-b)r_q(z),
\]
and set the potential to $+\infty$ outside $(-1,1)$. Let $B(g)=\sum_i g_iM_i$, write $B_{\rm d}$ and $B_{\rm o}$ for its diagonal and off-diagonal parts in a fixed basis, and put
\[
 B_t=B_{\rm d}+tB_{\rm o},\quad Y=B_{\rm o},\quad
 F(t)=\log\E\exp\{-\tr v_{q,a,b}(B_t)\}.
\]
The tilted Gaussian law is denoted by $\mu_t$.

\begin{lemma}[The matrix-weighted analytic input]\label{lem:AS-weighted}
There are universal $a_*,b_*,c_*,C_*>0$ such that the following holds when
\begin{equation}\label{eq:barrier-conditions}
 a>4,\quad a\ge b>0,\quad a\ge a_*,\quad ab\ge b_*,\quad
 q\in\mathbb N,\quad q\ge2,\quad q^2\eta\le c_*,\quad \sum_iM_i^2\preceq\eta I.
\end{equation}
For $\rho\in\{-1,1\}$ define
\[
 \mathcal Q_{\rho,t}(P)=
 \E_{\mu_t}\operatorname{vec}(P)^{\mathsf T}
 \bigl((I+\rho B_t)^{-1}\otimes(I+\rho B_t)^{-1}\bigr)
 \operatorname{vec}(P).
\]
Every polynomial matrix field $P$ satisfies
\begin{equation}\label{eq:AS-Poincare}
 \mathcal Q_{\rho,t}(P)
 \le C_*\E_{\mu_t}\|P\|_F^2
      +C_*\sum_i\mathcal Q_{\rho,t}(\partial_iP).
\end{equation}
Moreover, $F\in C^2([0,1])$, $F'(0)=0$, and
\begin{equation}\label{eq:AS-curvature-form}
 F''(t)\ge-C_*\sum_{\rho=\pm1}
 \left[b\mathcal Q_{\rho,t}(Y)+aq\mathcal Q_{\rho,t}(B_t^{q-1}Y)\right].
\end{equation}
\end{lemma}
Equation~\eqref{eq:AS-Poincare} is Akbas--Sra's dimension-free Proposition~3.8. The curvature expression is the calculation in their Lemma~3.13, equations~(3.47)--(3.50), and differentiability is their Lemma~3.12 \cite{AkbasSraMatrix}. The factor $4$ in the off-diagonal variance is absorbed in the constants. These are the imported weighted analytic inputs. The completely positive derivative argument below is the one already present in Song--Zhang; the displayed trace bookkeeping and diagonal-endpoint calculation give the effective-rank formulation used here.

\begin{lemma}[Refined derivative and interpolation estimates]\label{lem:refined-interpolation}
Under \eqref{eq:barrier-conditions}, put $T=\tr\sum_iM_i^2$. There is a universal $C$ such that, for $P=B_t^{q-1}Y$ and $0\le j\le q$,
\begin{equation}\label{eq:derivative-improvement}
 \E_{\mu_t}\|\nabla^jP\|_{HS}^2
 \le\frac T\eta(Cq^2\eta)^q.
\end{equation}
Consequently,
\begin{equation}\label{eq:refined-curvature}
 F''(t)\ge-CbT-Caq\frac T\eta(Cq^2\eta)^q.
\end{equation}
\end{lemma}
\begin{proof}
Diagonal pinching is a unital completely positive map, so Kadison's inequality gives $\sum_iM_i(t)^2\preceq\eta I$. Orthogonality of diagonal and off-diagonal parts in Hilbert--Schmidt norm gives $\tr\sum_iM_i(t)^2\le T$. For the off-diagonal coefficients,
\[
 \sum_iM_{i,\rm o}^2\preceq4\eta I,\qquad
 \sum_i\tr M_{i,\rm o}^2\le T.
\]
The first inequality follows from $(X-Z)^2\preceq2X^2+2Z^2$ and $\sum_iM_{i,\rm d}^2\preceq\eta I$.

Let $h_1,\ldots,h_j$ be independent standard Gaussian vectors, independent of $g$. Then
\[
 \|\nabla^jP(g)\|_{HS}^2
 =\E_h\|D^jP(g)[h_1,\ldots,h_j]\|_F^2.
\]
The derivative is a sum of at most $q^j$ words of length $q$. Each direction $h_\ell$ occurs in one factor, and $r=q-j$ factors remain evaluated at $g$. Conditional on $g$, Lemma~\ref{lem:independent-factors} gives, when $r>0$,
\[
 \E_h\|W\|_F^2\le(4\eta)^j
 \prod_{\ell=1}^r\|Z_\ell(g)\|_{S_{2r}}^2.
\]
The potential is even and convex. Harg\'e's theorem \cite[Theorem~1.1]{Harge} therefore dominates $\mu_t$ by the standard Gaussian for convex tests. Apply it to $g\mapsto\tr|Z_\ell(g)|^{2r}$, then use Lemma~\ref{lem:trace-moment} and ordinary H\"older to obtain
\[
 \E_{\mu_t,h}\|W\|_F^2
 \le\frac T\eta(4\eta)^j(Cr\eta)^r.
\]
For $r=0$, the bound is $T(4\eta)^{q-1}$. Cauchy--Schwarz across the at most $q^j$ words now gives
\[
 \E_{\mu_t}\|\nabla^jP\|_{HS}^2
 \le\frac T\eta q^{2j}(C\eta)^j(Cr\eta)^r
 \le\frac T\eta(Cq^2\eta)^q,
\]
where the $r=0$ expression is interpreted by its preceding separate estimate.

Iterating \eqref{eq:AS-Poincare} until the polynomial vanishes bounds $\mathcal Q_{\rho,t}(P)$ by
\[
 \sum_{j=0}^q C_*^{j+1}\E_{\mu_t}\|\nabla^jP\|_{HS}^2
 \le\frac T\eta(Cq^2\eta)^q,
\]
after increasing $C$. For $Y$, the same iteration has only degrees one and zero. Harg\'e domination gives $\E_{\mu_t}\|Y\|_F^2\le T$, and its squared gradient norm is at most $T$, so $\mathcal Q_{\rho,t}(Y)\le CT$. Substitution in \eqref{eq:AS-curvature-form} proves \eqref{eq:refined-curvature}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{RRS-thm:hereditary}]
By homogeneity assume $v=1$. Set $s_0=\max(m,s)$, $u=s_0/m\ge1$, $L=1+\log(2u)$, and
\[
 R=\kappa L,\qquad M_i=B_i/R,\qquad
 \eta=\frac1{\kappa^2L^2},\qquad
 T=\tr\sum_iM_i^2\le s_0\eta.
\]
Fix $\delta=\min\{\tau,1\}/4$. Choose $b_0\ge\max\{b_*,1\}$ and then $a_0\ge\max\{a_*,5,\sqrt{b_0}\}$ so large that $(C+2)b_0/a_0\le\delta$, where $C$ is the constant in \eqref{eq:refined-curvature}. Choose $c\ge2$ such that $6a_0e^2 4^{-c}\le\delta$, and put
\[
 q=\lceil cL\rceil,\qquad
 a=a_0\max\{1,u\eta\},\qquad b=b_0/a.
\]
Taking $\kappa$ sufficiently large ensures \eqref{eq:barrier-conditions}, $\eta\le1/8$, and
\[
 q^2\eta\le4c^2/\kappa^2,
 \qquad Cq^2\eta\le4Cc^2/\kappa^2=:\theta<1.
\]
The first error in \eqref{eq:refined-curvature} is at most $Cb_0m/a_0\le\delta m$. Since $au\le a_0u^2\le a_0e^{2L}$, the second error divided by $m$ is at most
\[
 2Ca_0cL e^{2L}\theta^{cL}.
\]
Choose $\kappa$ so that $x=e^2\theta^c\le e^{-1}$ and $2Ca_0cx\le\delta$. The inequality $Lx^L\le x$ for $L\ge1$ then gives
\begin{equation}\label{eq:Fsecond-new}
 F''(t)\ge-2\delta m.
\end{equation}

To bound $F(0)$, write $B_0=\operatorname{diag}(\zeta_1,\ldots,\zeta_D)$ and $\Sigma=\operatorname{Cov}(\zeta)$. Its coordinate variances $u_j$ satisfy $u_j\le\eta$ and $\sum_j u_j\le T$. For $|z|\le1/2$,
\[
 \ell(z)\le2z^2,\qquad r_q(z)\le6q^{-1}4^{-q}z^2.
\]
Thus on $E=\{\max_j|\zeta_j|\le1/2\}$ the potential is at most $c_1|\zeta|^2$, where $c_1=2b+6aq^{-1}4^{-q}$. The quadratic Gaussian tilt has normalizer
\[
 \det(I+2c_1\Sigma)^{-1/2}\ge e^{-c_1T}
\]
and covariance at most $\Sigma$. Since $u\mapsto e^{-1/(8u)}/u$ is increasing on $(0,1/8]$, its coordinate tail probabilities obey
\[
 p_j\le2e^{-1/(8u_j)}
 \le2(u_j/\eta)e^{-1/(8\eta)}.
\]
Zero-variance coordinates contribute zero. Increase $\kappa$ so that $p_j\le1/2$. The Gaussian strip inequality \cite[Corollary~1]{Sidak} gives
\[
 \widetilde{\mathbb P}(E)\ge\prod_j(1-p_j)
 \ge\exp\{-4(T/\eta)e^{-1/(8\eta)}\}.
\]
This remains valid for singular $\Sigma$, either directly or by approximation. Consequently,
\begin{equation}\label{eq:Fzero-new}
 F(0)\ge-2bT-6aTq^{-1}4^{-q}
             -4(T/\eta)e^{-1/(8\eta)}.
\end{equation}
The first term costs at most $\delta m$. The second divided by $m$ is at most $6a_0e^{2L}4^{-cL}\le\delta$. The last divided by $m$ is at most
\[
 4u e^{-\kappa^2L^2/8}\le4e^{-\kappa^2/16},
\]
which is at most $\delta$ after another increase of $\kappa$. Thus $F(0)\ge-3\delta m$. Taylor's formula, \eqref{eq:Fsecond-new}, and $F'(0)=0$ imply $F(1)\ge-4\delta m\ge-\tau m$. Since the potential is nonnegative and infinite outside the operator-norm unit ball, its partition function is at most the probability of that ball. This proves \eqref{RRS-eq:hereditary}.
\end{proof}

\section{John normalization and the determinant bound}
Put $k=\min(a,b)$ and $L=MB_{S_1}^{a\times b}$ in John position, so that $E_L=B_2^r$. Let $K=L^\circ$ and set
\begin{equation}\label{SVR-eq:coefficients}
 A_i=M^*e_i,\qquad
 \mathcal A_i=\begin{pmatrix}0&A_i\\ A_i^{\mathsf T}&0\end{pmatrix},\qquad
 G_{ij}=\tr(\mathcal A_i\mathcal A_j)=2\tr(A_i^{\mathsf T}A_j).
\end{equation}
The adjoint here is computed after the change to John coordinates. Set
\[
 v=\left\|\sum_{i=1}^r\mathcal A_i^2\right\|_{\rm op}.
\]

\begin{theorem}[Determinant bound]\label{SVR-thm:determinant}
Let $\eta>0$ and $\Lambda>0$ be the universal constants in the Fisher estimate of Lemma~\ref{SVR-lem:Fisher}. In the notation above,
\begin{align}
 \vr(L)&\le\ovr(K)
 \le\det\left(\frac{v}{\eta r}I_r+\frac{\Lambda}{r}G\right)^{1/(2r)},
 \label{SVR-eq:determinant}\\
 v&\le r,\qquad \tr G\le 2rk.
 \label{SVR-eq:trace-bounds}
\end{align}
In particular, $\vr(L)\le\ovr(K)\le\sqrt{\eta^{-1}+2\Lambda k/r}$.
\end{theorem}

\begin{corollary}[Reis's volume-ratio conjecture]\label{SVR-cor:Reis}
For every surjective real linear map $M:\R^{d\times d}\to\R^d$, the body $MB_{S_1}^{d\times d}$ has volume ratio bounded by a universal constant.
\end{corollary}

\subsection{John contacts control both matrix variances}
The polar of $L=MB_{S_1}^{a\times b}$ has the description
\begin{equation}\label{SVR-eq:polar}
 K=\{x\in\R^r:\|M^*x\|_{\rm op}\le1\}.
\end{equation}
Indeed, the support function of $L$ is the operator norm of $M^*x$, by duality of the nuclear and operator norms. Surjectivity of $M$ makes $M^*$ injective, so $K$ is a bounded, full-dimensional convex body.

\begin{lemma}[Contact normalization]\label{SVR-lem:John}
In John coordinates for $L$, the matrices in \eqref{SVR-eq:coefficients} satisfy
\begin{equation}\label{SVR-eq:rowcolumn}
 \sum_i A_iA_i^{\mathsf T}\preceq rI_a,
 \qquad
 \sum_i A_i^{\mathsf T}A_i\preceq rI_b,
 \qquad
 \sum_i\|A_i\|_{\rm F}^2\le rk.
\end{equation}
Their symmetric dilations therefore satisfy \eqref{SVR-eq:trace-bounds}.
\end{lemma}
\begin{proof}
John's contact decomposition gives unit vectors $u_j\in L\cap K\cap S^{r-1}$ and positive weights $c_j$ with
\begin{equation}\label{SVR-eq:John}
 \sum_jc_ju_ju_j^{\mathsf T}=I_r,
 \qquad \sum_jc_j=r.
\end{equation}
We use the symmetric form recorded in~\cite[Theorem 6]{R27-ReisZonotopes}. Put $T_j=M^*u_j=\sum_i(u_j)_iA_i$. Since $u_j\in K$, equation~\eqref{SVR-eq:polar} gives $\|T_j\|_{\rm op}\le1$. Expanding the contact identity yields
\begin{align*}
 \sum_jc_jT_jT_j^{\mathsf T}
 &=\sum_{i,\ell}\left(\sum_jc_j(u_j)_i(u_j)_\ell\right)A_iA_\ell^{\mathsf T}
 =\sum_i A_iA_i^{\mathsf T},\\
 \sum_jc_jT_j^{\mathsf T}T_j&=\sum_i A_i^{\mathsf T}A_i.
\end{align*}
Both variance bounds follow from $T_jT_j^{\mathsf T}\preceq I_a$, $T_j^{\mathsf T}T_j\preceq I_b$, and $\sum_jc_j=r$. Moreover,
\[
 \sum_i\|A_i\|_{\rm F}^2
 =\sum_jc_j\|T_j\|_{\rm F}^2
 \le\sum_jc_j\,\rank(T_j)\le rk.
\]
Finally,
\[
 \sum_i\mathcal A_i^2
 =\begin{pmatrix}\sum_iA_iA_i^{\mathsf T}&0\\0&\sum_iA_i^{\mathsf T}A_i\end{pmatrix},
 \qquad \tr G=2\sum_i\|A_i\|_{\rm F}^2.
\]
This proves the claimed bounds.
\end{proof}

The normalization uses the complete contact identity. It controls the row and column variances simultaneously, although the individual coefficient matrices need not commute. The last line of the proof is also why the final estimate depends on $\min\{a,b\}$ rather than the larger dilation size $a+b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=1.2]
\begin{scope}[xshift=-2.7cm]
\fill[Blue!9] (1.414,0)--(0,1.414)--(-1.414,0)--(0,-1.414)--cycle;
\draw[Blue,thick] (1.414,0)--(0,1.414)--(-1.414,0)--(0,-1.414)--cycle;
\draw[Teal,thick] (0,0) circle (1);
\foreach \x in {-0.7071,0.7071}{\foreach \y in {-0.7071,0.7071}{\fill[Coral] (\x,\y) circle (1.8pt);}}
\node at (0,1.8) {$L=\sqrt2B_1^2$};\node at (0,-1.8) {John ellipsoid $B_2^2$};
\end{scope}
\begin{scope}[xshift=2.7cm]
\fill[Teal!9] (-.7071,-.7071) rectangle (.7071,.7071);
\draw[Teal,thick] (-.7071,-.7071) rectangle (.7071,.7071);
\draw[Blue,thick] (0,0) circle (1);
\foreach \x in {-0.7071,0.7071}{\foreach \y in {-0.7071,0.7071}{\fill[Coral] (\x,\y) circle (1.8pt);}}
\node at (0,1.8) {$K=2^{-1/2}B_\infty^2$};\node at (0,-1.8) {L\"owner ellipsoid $B_2^2$};
\end{scope}
\node[align=center] at (0,-2.65) {$u=(\pm1,\pm1)/\sqrt2$,\quad $c_u=1/2$,\quad $\sum_uc_uuu^{\mathsf T}=I_2$\\[4pt]$A_1=\sqrt2\operatorname{diag}(1,0)$,\quad $A_2=\sqrt2\operatorname{diag}(0,1)$};
\end{tikzpicture}
\caption{A contact decomposition for the diagonal $2\times2$ example. The four marked points support the John ellipsoid of $L$ and lie on the L\"owner ellipsoid of $K$. Here $T_j=M^*u_j=\operatorname{diag}(\pm1,\pm1)$, so the same identity gives $\sum_iA_i^2=2I_2$. This is the normalization used in Lemma~\ref{SVR-lem:John}.}\label{fig:contacts}
\end{figure}

\section{Fisher information and support volume}
For a probability density $p$ on $\R^r$, write
\[
 J(p)=\int_{\{p>0\}}\frac{\nabla p\,\nabla p^{\mathsf T}}p,
 \qquad h(p)=-\int p\log p.
\]
The first quantity is its Fisher information matrix; the second is its differential entropy.

A lower entropy bound limits how small the support can be. The matrix form matters: an affine change of variables turns the trace Fisher inequality into a determinant bound, retaining every coefficient direction. For symmetric coefficients $B_i$, put $B(x)=\sum_i x_iB_i$ and define
\begin{equation}\label{eq:density}
 p_t(x)=Z_t^{-1}\exp\!\left(-\frac{|x|^2}{2t^2}+28\tr B(x)^2\right)
 \det(I-B(x)^2)^{32}\ind_{\{\|B(x)\|_{\op}<1\}}.
\end{equation}
Here $Z_t$ is the normalizing constant. Its required regularity and the following matrix estimate are the Akbas--Sra input.
\begin{lemma}[Regularity of the matrix reference; Akbas--Sra]\label{SVR-lem:Fisher}
There are universal constants $\eta,\Lambda>0$ such that, for real symmetric $B_1,\ldots,B_r$ with
$\|\sum_iB_i^2\|_{\rm op}\le\eta/t^2$, let $p_t$ be the density in \eqref{eq:density}, and put $H_{ij}=\tr(B_iB_j)$. Its extension by zero across $\|\sum_i x_iB_i\|_{\rm op}=1$ is $C^2$, belongs to $W^{1,1}(\R^r)$, and has finite Fisher information with
\begin{equation}\label{SVR-eq:Fisher}
 J(p_t)\preceq t^{-2}I_r+\Lambda H.
\end{equation}
\end{lemma}
This is \cite[Lemma 3.3]{AkbasSraBSB}; $\Lambda=64C_R$ is an admissible choice with the constants of its Lemma~2.4, derived from \cite[Proposition 3.8]{AkbasSraMatrix}.

\begin{lemma}[Entropy and the determinant of Fisher information]\label{SVR-lem:entropy}
Suppose $p$ is a bounded, compactly supported probability density in $W^{1,1}(\R^r)$ with finite positive-definite Fisher information matrix. Then
\begin{equation}\label{SVR-eq:Stam-matrix}
 h(p)\ge\frac r2\log(2\pi e)-\frac12\log\det J(p).
\end{equation}
If $p$ is supported on a measurable set $\Omega$ of finite volume, then
\begin{equation}\label{SVR-eq:volume-Fisher}
 |\Omega|\ge\frac{(2\pi e)^{r/2}}{\sqrt{\det J(p)}}.
\end{equation}
\end{lemma}
\begin{proof}
We record the entropy--Fisher calculation, including its matrix dependence. The Gaussian logarithmic Sobolev inequality~\cite{Gross1975} for $\gamma_\sigma=N(0,\sigma^2I_r)$ gives
\[
 D(p\|\gamma_\sigma)\le\frac{\sigma^2}{2}I(p\|\gamma_\sigma).
\]
The finite-Fisher Sobolev form follows by approximation from the smooth form. Bounded compact support makes $h(p)$ and the second moment finite. Integration by parts gives $\int x\cdot\nabla p=-r$. Consequently,
\begin{align*}
 D(p\|\gamma_\sigma)
 &=-h(p)+\frac r2\log(2\pi\sigma^2)
                 +\frac{\mathbb E\|X\|^2}{2\sigma^2},\\
 I(p\|\gamma_\sigma)
 &=\tr J(p)-\frac{2r}{\sigma^2}
                 +\frac{\mathbb E\|X\|^2}{\sigma^4}.
\end{align*}
The second-moment terms cancel. Choosing $\sigma^2=r/\tr J(p)$ yields
\begin{equation}\label{SVR-eq:Stam-trace}
 h(p)\ge\frac r2\log\left(\frac{2\pi e\,r}{\tr J(p)}\right).
\end{equation}
Let $Y=J(p)^{1/2}X$. Its Fisher information matrix is $I_r$, while
\[
 h(Y)=h(X)+\tfrac12\log\det J(p).
\]
Apply \eqref{SVR-eq:Stam-trace} to $Y$ to obtain \eqref{SVR-eq:Stam-matrix}. Finally, comparison with the uniform density on $\Omega$ gives $h(p)\le\log|\Omega|$, which proves \eqref{SVR-eq:volume-Fisher}.
\end{proof}

\begin{proposition}[Volume of an operator-norm section]\label{SVR-prop:sectionvolume}
Let $B_1,\ldots,B_r$ be linearly independent real symmetric matrices and put
\[
 \Omega=\left\{x:\left\|\sum_i x_iB_i\right\|_{\rm op}<1\right\},
 \qquad v=\left\|\sum_i B_i^2\right\|_{\rm op},
 \qquad H_{ij}=\tr(B_iB_j).
\]
Then
\begin{equation}\label{SVR-eq:sectionvolume}
 |\Omega|\ge
 \frac{(2\pi e)^{r/2}}
 {\sqrt{\det\bigl((v/\eta)I_r+\Lambda H\bigr)}}.
\end{equation}
\end{proposition}
\begin{proof}
Linear independence makes $\Omega$ bounded and gives $v>0$. Choose $t^2=\eta/v$ in Lemma~\ref{SVR-lem:Fisher}. The resulting density has compact support in $\overline\Omega$, is bounded, and satisfies
\[
 J(p_t)\preceq(v/\eta)I_r+\Lambda H.
\]
Its Fisher information is positive definite. Indeed, a zero quadratic form in a nonzero direction would give a zero weak derivative in that direction, so an integrable compactly supported density would be constant along almost every parallel line and hence vanish. Lemma~\ref{SVR-lem:entropy}, monotonicity of determinant on positive-definite matrices, and the zero volume of the boundary of a convex body give \eqref{SVR-eq:sectionvolume}.
\end{proof}

This is the step that converts the reference into a geometric statement. The directional bounds used for signing are entries of $J(p_t)$. Keeping the determinant instead bounds the volume required to support the whole density. The argument retains every coefficient direction before taking the trace.

\subsection{Optimizing the Gaussian covariance}
The determinant estimate can use an anisotropic Gaussian. This gives a strictly convex optimization problem whose solution is unique for every bounded operator-norm section.

\begin{theorem}[The optimal covariance in the Fisher determinant]\label{thm:optimized-det}
Let $B_1,\ldots,B_r\in\Sym_D(\R)$ be linearly independent, set
\[
 \Omega=\{x:\|\sum_i x_iB_i\|_{\op}<1\},\qquad
 G_{ij}=\tr(B_iB_j),\qquad
 \Phi(T)=\sum_{i,j}T_{ij}B_iB_j
\]
for symmetric $r\times r$ matrices $T$. For every $T\succ0$ with $\Phi(T)\preceq I_D$,
\begin{equation}\label{eq:optimized-volume}
 |\Omega|\ge
 \frac{(2\pi e)^{r/2}}
 {\sqrt{\det(\eta^{-1}T^{-1}+\Lambda G)}}.
\end{equation}
The function $T\mapsto\log\det(\eta^{-1}T^{-1}+\Lambda G)$ is strictly convex on the positive-definite cone. It has a unique minimizer $T_*$ over this feasible set, and $\|\Phi(T_*)\|_{\op}=1$.

Let $A=\Lambda G$ and $a=\eta^{-1}$. A feasible $T$ is this unique minimizer if and only if there is $Y\succeq0$ satisfying
\begin{equation}\label{eq:covariance-KKT}
 \Phi^*(Y)=T^{-1}-(T+aA^{-1})^{-1},\qquad
 \tr Y(I_D-\Phi(T))=0,
\end{equation}
where
$\Phi^*(Y)_{ij}=\tfrac12\tr[Y(B_iB_j+B_jB_i)]$.
\end{theorem}
\begin{proof}
Let $S=T^{1/2}$ and $C_j=\sum_i S_{ij}B_i$. Then $\sum_jC_j^2=\Phi(T)\preceq I_D$ and the Gram matrix of the $C_j$ is $SGS$. Apply Lemmas~\ref{SVR-lem:Fisher} and~\ref{SVR-lem:entropy} with $t^2=\eta$ to the pencil $\sum_j y_jC_j$. Under $x=Sy$, its unit section maps onto $\Omega$, so
\[
 |\Omega|\ge
 \frac{\det(S)(2\pi e)^{r/2}}
 {\sqrt{\det(\eta^{-1}I_r+\Lambda SGS)}}
 =\frac{(2\pi e)^{r/2}}{\sqrt{\det(\eta^{-1}T^{-1}+\Lambda G)}}.
\]

Linear independence gives $G\succ0$. The objective has the identity
\[
 f(T)=\log\det A+\log\det(T+aA^{-1})-\log\det T.
\]
For a nonzero symmetric direction $H$, its second derivative is
\[
 D^2f(T)[H,H]=\tr(PHPH)-\tr(QHQH),
 \quad P=T^{-1},\quad Q=(T+aA^{-1})^{-1}.
\]
Since $P\succ Q\succ0$, the matrix
\[
 P\otimes P-Q\otimes Q=(P-Q)\otimes P+Q\otimes(P-Q)
\]
is positive definite. The displayed Hessian is its quadratic form at $\operatorname{vec}H$, proving strict convexity.

The feasible closure $\{T\succeq0:\Phi(T)\preceq I_D\}$ is bounded because
\[
 \lambda_{\min}(G)\tr T\le\tr(GT)=\tr\Phi(T)\le D.
\]
It is closed, and contains a strictly feasible $\varepsilon I_r\succ0$ for sufficiently small $\varepsilon$. On this bounded set, $f(T)\ge-r\log\eta-\log\det T$ tends to $+\infty$ at a singular boundary point. Hence a minimizer exists and is positive definite; strict convexity gives uniqueness. Increasing $T$ by a scalar factor strictly decreases the objective until the constraint becomes active, which proves $\|\Phi(T_*)\|_{\op}=1$. Finally, the finite-dimensional Slater condition and differentiation of $f$ give \eqref{eq:covariance-KKT}; convexity makes these conditions sufficient as well as necessary.
\end{proof}

For a John-normalized quotient $L$ with polar $K$ and dilation coefficients $\mathcal A_i$, the theorem gives the individual bound
\begin{equation}\label{eq:optimized-ovr}
 \vr(L)\le\ovr(K)
 \le\min_{\substack{T\succ0\\\sum_{i,j}T_{ij}\mathcal A_i\mathcal A_j\preceq I}}
 \det\left(\frac{\eta^{-1}T^{-1}+\Lambda G}{r}\right)^{1/(2r)}.
\end{equation}
Indeed, combine \eqref{eq:optimized-volume} with \eqref{SVR-eq:ballvolume} and the polarity argument below. The isotropic choice $T=v^{-1}I_r$ recovers Theorem~\ref{SVR-thm:determinant}. The new minimum retains the interaction between the matrix variance and the Gram eigenvectors.

\section{Quotients and symmetric spectrahedra}
\begin{proof}[Proof of Theorem~\ref{SVR-thm:determinant} and Corollary~\ref{SVR-cor:Reis}]
Put $L=MB_{S_1}^{a\times b}$ in John position and form $K$, $\mathcal A_i$, $v$, and $G$ as above. Symmetric dilation preserves the operator norm:
\[
 \left\|\sum_i x_i\mathcal A_i\right\|_{\rm op}=\|M^*x\|_{\rm op}.
\]
Thus Proposition~\ref{SVR-prop:sectionvolume} applies to $\operatorname{int}K$ and gives
\begin{equation}\label{SVR-eq:K-volume}
 |K|^{1/r}\ge
 \frac{\sqrt{2\pi e}}
      {\det\bigl((v/\eta)I_r+\Lambda G\bigr)^{1/(2r)}}.
\end{equation}
The polar of a John ellipsoid is the L\"owner ellipsoid of the polar body, so $E_K^{\rm out}=B_2^r$. Also
\begin{equation}\label{SVR-eq:ballvolume}
 |B_2^r|^{1/r}\le\sqrt{\frac{2\pi e}{r}}.
\end{equation}
For completeness, integrate $e^{-t\|x\|^2}\ge e^{-t}$ on $B_2^r$, and optimize $|B_2^r|\le e^t(\pi/t)^{r/2}$ at $t=r/2$. Combining \eqref{SVR-eq:K-volume} and \eqref{SVR-eq:ballvolume} proves
\[
 \ovr(K)\le\det\left(\frac{v}{\eta r}I_r+\frac\Lambda rG\right)^{1/(2r)}.
\]
The symmetric Blaschke--Santal\'o inequality~\cite{R27-BianchiKelly} gives $|L||K|\le|B_2^r|^2$, and therefore
\[
 \vr(L)=\left(\frac{|L|}{|B_2^r|}\right)^{1/r}
 \le\left(\frac{|B_2^r|}{|K|}\right)^{1/r}=\ovr(K).
\]
This proves the determinant estimate. Finally, apply the arithmetic--geometric mean inequality to its eigenvalues and use Lemma~\ref{SVR-lem:John}:
\begin{align*}
 \vr(L)^2
 &\le\frac{v}{\eta r}+\frac\Lambda{r^2}\tr G\\
 &\le\eta^{-1}+2\Lambda\frac{k}{r}.
\end{align*}
This proves the square-root ratio term in \eqref{SVR-eq:main}. Setting $a=b=r=d$ proves Corollary~\ref{SVR-cor:Reis}.
\end{proof}

\begin{corollary}[Symmetric matrices and spectrahedra]\label{SVR-cor:spectrahedra}
For a surjective map $M:\operatorname{Sym}_d\to\R^r$,
\[
 \vr\bigl(MB_{S_1}^{\operatorname{Sym}_d}\bigr)
 \le\sqrt{\eta^{-1}+\Lambda d/r}.
\]
Let $\mathcal K=\{x\in\R^r:\|\sum_i x_iB_i\|_{\rm op}\le1\}$ be bounded, where the $B_i$ are symmetric $d\times d$ matrices. Then
\begin{equation}\label{SVR-eq:ovr}
 \ovr(\mathcal K)\le\sqrt{\eta^{-1}+\Lambda d/r}.
\end{equation}
In particular, centrally symmetric spectrahedra of this form with matrix size proportional to their dimension have bounded outer volume ratio.
\end{corollary}
\begin{proof}
For symmetric matrices no dilation is required. John contacts give $\sum_iA_i^2\preceq rI_d$ and $\tr G\le rd$, so the same proof removes the factor two. The second claim applies that proof to the polar of $\mathcal K$, whose support function is $\|\sum_i x_iB_i\|_{\rm op}$. Equivalently, it is the image of the symmetric nuclear-norm ball under the adjoint of $x\mapsto\sum_i x_iB_i$.
\end{proof}

The spectrahedron is described by the two linear matrix inequalities $I_d\pm\sum_i x_iB_i\succeq0$. The conclusion compares the volume of the body with the volume of its minimum containing ellipsoid. For fixed $\theta>0$, the estimates hold for every image or section with $r\ge\theta d$.

\subsection{The trace-sensitive quotient bound and retained envelope}
The trace bound in John position also allows the effective-rank small-ball theorem to remove the ambient matrix size from the interpolation argument.

\begin{theorem}[Rectangular quotients and the combined envelope]
\label{SVR-thm:main}
Let $M:\R^{a\times b}\to\R^r$ be surjective, put $k=\min(a,b)$, and let $L=MB_{S_1}^{a\times b}$. If $D$ is the sum of the dimensions of the joint row and column supports of the adjoint pencil, then
\begin{equation}\label{SVR-eq:main}
 \vr(L)\le\ovr(L^\circ)\le
 C\min\left\{\sqrt r,\sqrt{1+k/r},\,
 1+\log(1+k/r),\,\sqrt{\log(2k)},\,
 \sqrt{1+\log(1+D/r)}\right\}.
\end{equation}
One always has $D\le a+b$ and $D\le(r+1)k$. Weighted sums of real or complex rectangular trace-class spaces retain the first four terms with $k=\sum_j\min(a_j,b_j)$, and the last term with the size of their compressed real symmetric dilation. The determinant and optimized covariance estimates below can improve each of these universal bounds for an individual quotient.
\end{theorem}

\begin{theorem}[Logarithmic volume ratios]\label{thm:quotient-log}
Let $M:\R^{a\times b}\to\R^r$ be surjective and put $k=\min(a,b)$. Then
\begin{equation}\label{eq:quotient-log}
 \vr(MB_{S_1}^{a\times b})\le\ovr((MB_{S_1}^{a\times b})^\circ)
 \le C[1+\log(1+k/r)].
\end{equation}
In combination with the determinant estimate, John containment and the Gaussian moment bound, this proves the full minimum in Theorem~\ref{SVR-thm:main}.
\end{theorem}
\begin{proof}
Put $L=MB_{S_1}^{a\times b}$ in John position and let $K=L^\circ$. The coefficients from \eqref{SVR-eq:coefficients} satisfy
\[
 Q=\sum_{i=1}^r\mathcal A_i^2\preceq rI,\qquad \tr Q\le2rk.
\]
Apply Theorem~\ref{RRS-thm:hereditary} with $m=r$, $v=r$, $s=2k$ and $\tau=1$. Since $\|\sum_i x_i\mathcal A_i\|_{\op}=\|M^*x\|_{\op}$, it gives
\[
 \gamma_r(RK)\ge e^{-r},\qquad R=\kappa_1\sqrt r\,\mathcal L_r(2k).
\]
The Gaussian density is at most $(2\pi)^{-r/2}$, and therefore
\[
 |K|^{1/r}\ge\frac{\sqrt{2\pi}}{eR},\qquad
 \ovr(K)\le e\sqrt e\,\kappa_1\mathcal L_r(2k).
\]
The elementary comparison $\mathcal L_r(2k)\le C[1+\log(1+k/r)]$ proves \eqref{eq:quotient-log}. The inequality for $\vr(L)$ follows from Blaschke--Santal\'o, as above.

For completeness, two useful bounds have different parameter ranges. Symmetric John containment gives $r^{-1/2}B_2^r\subset K\subset B_2^r$, hence $\ovr(K)\le\sqrt r$. For the Gaussian estimate choose an integer $p\ge\log(4k)$, with $p\le C\log(2k)$. Lemma~\ref{lem:trace-moment} gives
\[
 \E\tr\left|\sum_i g_i\mathcal A_i\right|^{2p}
 \le 2k(2p-1)!!\,r^p\le2k(2pr)^p.
\]
Markov's inequality at radius $R_0=\sqrt{8pr}$ gives
$\gamma_r(R_0K)\ge1-2k4^{-p}\ge1/2$. The same volume argument yields
\[
 \ovr(K)\le\sqrt{2\pi e/r}\,(2\pi)^{-1/2}R_0\,2^{1/r}
 \le C\sqrt{\log(2k)}.
\]
The square-root ratio term comes from Theorem~\ref{SVR-thm:determinant}. These four estimates and Corollary~\ref{cor:compressed-quotient} prove the full envelope in~\eqref{SVR-eq:main}.
\end{proof}

\begin{corollary}[Logarithmic outer volume ratios of symmetric spectrahedra]\label{cor:spectrahedra-log}
For linearly independent $B_1,\ldots,B_r\in\Sym_D(\R)$ and
$K=\{x:\|\sum_i x_iB_i\|_{\op}\le1\}$,
\[
 \ovr(K)\le C\sqrt{\min\{r,1+\log(1+D/r)\}}.
\]
The coefficient Gram matrix and optimized covariance give the refinements \eqref{SVR-eq:determinant} and \eqref{eq:optimized-ovr} after placing $K^\circ$ in John position.
\end{corollary}
\begin{proof}
The symmetric nuclear-norm quotient representation of $K^\circ$ needs no dilation. John contacts give variance at most $rI_D$ and variance trace at most $rD$. Theorem~\ref{thm:sparse-contact-volume} gives the sharper square-root logarithm. The trace and determinant conclusions remain available from the preceding proof with $s=D$.
\end{proof}

\section{A second proof with explicit constants}
The matrix small-ball theorem of Akbas and Sra~\cite[Theorem~1.4]{AkbasSraMatrix} gives a second proof with explicit constants. For $C_i\in\operatorname{Sym}_D$ and $\sum_i C_i^2\preceq I_D$, its quantitative form is
\begin{equation}\label{SVR-eq:smallball}
 \mathbb P\left\{\left\|\sum_i g_iC_i\right\|_{\rm op}<4\right\}\ge\beta^D,
 \quad
 \beta=\frac34\left(\frac{1020\sqrt3-1671}{128}\right)^8>0,
\end{equation}
where the $g_i$ are independent standard Gaussians. The displayed choice follows from its rank-one pinching proof; $-\log\beta=2.614861\ldots$.

\begin{proposition}[Explicit dimension-comparable estimate]\label{SVR-prop:explicit}
In the rectangular setting,
\begin{equation}\label{SVR-eq:explicit}
 \vr(L)\le\ovr(L^\circ)\le4\sqrt e\,\beta^{-(a+b)/r}.
\end{equation}
Consequently, Corollary~\ref{SVR-cor:Reis} holds with $C<1232$. For symmetric $d\times d$ matrices with $r=d$, the same argument gives $C=4\sqrt e\,\beta^{-1}$.
\end{proposition}
\begin{proof}
Use the John-normalized dilations and apply \eqref{SVR-eq:smallball} to $C_i=\mathcal A_i/\sqrt r$, whose variance is at most the identity by Lemma~\ref{SVR-lem:John}. With $D=a+b$,
\[
 \gamma_r(4\sqrt r\,K)\ge\beta^D.
\]
The standard Gaussian density is at most $(2\pi)^{-r/2}$, so
\[
 |K|^{1/r}\ge\frac{\sqrt{2\pi}}{4\sqrt r}\,\beta^{D/r}.
\]
Equation~\eqref{SVR-eq:ballvolume} and Blaschke--Santal\'o prove \eqref{SVR-eq:explicit}. For $a=b=r=d$, the constant is $4\sqrt e\,\beta^{-2}=1231.535442\ldots<1232$. Symmetric matrices require no dilation and give the last assertion.
\end{proof}

The determinant and logarithmic arguments prove the dependence in Theorem~\ref{SVR-thm:main}, uniformly in the longer matrix dimension. Proposition~\ref{SVR-prop:explicit} gives a second complete deduction of the dimension-comparable conjecture from a different stated analytic input.

\section{Complex matrices and weighted direct sums}\label{sec:blocks}
The contact argument works block by block. It therefore gives a quotient theorem for finite sums of trace-class spaces, including weighted noncommutative $L^1$ norms on finite-dimensional matrix algebras.

\begin{theorem}[Weighted direct sums]\label{thm:blocks}
Let
\[
 \mathcal X=\bigoplus_{j=1}^s\mathbb F_j^{a_j\times b_j},\qquad
 \|X\|_{\mathcal X}=\sum_{j=1}^s w_j\|X_j\|_*,\qquad w_j>0,
\]
where each $\mathbb F_j$ is $\R$ or $\mathbb C$, and regard $\mathcal X$ as a real vector space. Put $k_* =\sum_j\min(a_j,b_j)$. For every surjective real linear map $M:\mathcal X\to\R^r$,
\begin{equation}\label{eq:blocks}
 \vr(MB_{\mathcal X})\le\ovr((MB_{\mathcal X})^\circ)
 \le C\min\{\sqrt r,\sqrt{1+k_*/r},1+\log(1+k_*/r),\sqrt{\log(2k_*)}\}.
\end{equation}
The square-root term has the explicit form $\sqrt{\eta^{-1}+4\Lambda k_*/r}$. For real blocks, $4\Lambda$ may be replaced by $2\Lambda$. For real symmetric blocks the coefficient is $\Lambda$ and $k_* =\sum_jd_j$. The Gram determinant and covariance optimization also apply. In addition, if $D_*$ is the size of the compressed real symmetric dilation of the complete adjoint pencil, then
\begin{equation}\label{eq:blocks-sparse}
 \vr(MB_{\mathcal X})\le\ovr((MB_{\mathcal X})^\circ)
 \le C\sqrt{\min\{r,1+\log(1+D_*/r)\}}.
\end{equation}
One may take $D_*=\sum_{j:\mathbb F_j=\R}(a_j+b_j)+2\sum_{j:\mathbb F_j=\mathbb C}(a_j+b_j)$ before compression.
\end{theorem}
\begin{proof}
The invertible change $X_j\mapsto w_jX_j$ reduces to $w_j=1$. Put $L=MB_{\mathcal X}$ in John position and write $A_{ij}$ for block $j$ of $M^*e_i$. The adjoint is taken for the real Hilbert--Schmidt inner products $\operatorname{Re}\tr(X^*Y)$. Duality gives
\[
 K=L^\circ=\{x:\max_j\|\sum_i x_iA_{ij}\|_{\op}\le1\}.
\]
Let $u_\ell,c_\ell$ be a John contact decomposition and set $T_{\ell j}=\sum_i(u_\ell)_iA_{ij}$. For each block, $\|T_{\ell j}\|_{\op}\le1$, and the calculation of Lemma~\ref{SVR-lem:John} yields
\[
 \sum_i A_{ij}A_{ij}^*\preceq rI_{a_j},\qquad
 \sum_i A_{ij}^*A_{ij}\preceq rI_{b_j},\qquad
 \sum_i\|A_{ij}\|_F^2\le r\min(a_j,b_j).
\]
Form the direct sum, over $j$, of the Hermitian dilations
\[
 \mathcal A_{ij}=\begin{pmatrix}0&A_{ij}\\A_{ij}^*&0\end{pmatrix}.
\]
Realify each complex Hermitian block by
\[
 \mathcal R(H)=\begin{pmatrix}\operatorname{Re}H&-\operatorname{Im}H\\
 \operatorname{Im}H&\operatorname{Re}H\end{pmatrix}.
\]
This map preserves products and the operator norm, and doubles the real trace. The resulting real symmetric coefficients $C_i$ satisfy
\[
 K=\{x:\|\sum_i x_iC_i\|_{\op}\le1\},\qquad
 \Bigl\|\sum_iC_i^2\Bigr\|_{\op}\le r,\qquad
 \sum_i\tr C_i^2\le4rk_*.
\]
The determinant proof gives the asserted square-root estimate. Theorem~\ref{RRS-thm:hereditary} with $m=r$, $v=r$ and $s=4k_*$ gives the logarithmic term as in Theorem~\ref{thm:quotient-log}. Its Gaussian moment argument gives the $\sqrt{\log(2k_*)}$ term, while John containment gives $\sqrt r$. Real blocks require no realification and give trace bound $2rk_*$. Real symmetric blocks require neither dilation nor realification and give $rk_*$. Theorem~\ref{thm:optimized-det} applies to the resulting coefficient pencil, proving the covariance refinement. Theorem~\ref{thm:sparse-contact-volume} applied to that same pencil gives~\eqref{eq:blocks-sparse}; common row and column compression can be performed before taking its size.
\end{proof}

\begin{corollary}[Finite-dimensional noncommutative $L^1$ quotients]\label{cor:algebras}
Let $\mathcal A=\bigoplus_jM_{d_j}(\mathbb C)$ carry any faithful trace $\tau(X)=\sum_jw_j\tr X_j$, and equip it with $\|X\|_1=\tau(|X|)$. Every real $r$-dimensional quotient of this normed space has bounded volume ratio whenever $r\ge\theta\sum_jd_j$, with a bound depending only on $\theta>0$. For arbitrary $r$, its volume ratio is bounded by $C\sqrt{\min\{r,1+\log(1+(\sum_jd_j)/r)\}}$, and this order is sharp for the family of all $r$-dimensional quotients of this fixed algebra.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:algebra-sharp-profile} to these complex square blocks. The weights disappear under an invertible blockwise change of variables.
\end{proof}

\section{Spectral preservation and direct matrix representations}
\label{sec:spectral-preservation}\label{sec:rectangular-boundary}
The following consequence of a polynomial-image sketching theorem
specifies a stronger spectral comparison available when the
shorter-side dimension is retained.  Its analytic input and logarithmic
row count are due to Zhang--Kileel~\cite[Theorem~2.7 and Example~2.9]{ZhangKileel}.

\begin{proposition}[Polynomial-image preservation of every pencil Gram matrix]
\label{prop:all-singular-value-sketch}
Let $E\subset\R^{a\times k}$ have real dimension $r$.  For every
$0<\varepsilon<1/2$, there exists $P\in\R^{s\times a}$ with
\[
 s\le C\varepsilon^{-2}(r+k)\log(2(r+k))
\]
such that
\begin{equation}\label{eq:pencil-Loewner-sketch}
 (1-\varepsilon)A^{\mathsf T}A
 \preceq A^{\mathsf T}P^{\mathsf T}PA
 \preceq(1+\varepsilon)A^{\mathsf T}A
 \qquad(A\in E).
\end{equation}
Consequently every singular value of every $A\in E$ is preserved
within the factors $\sqrt{1-\varepsilon}$ and
$\sqrt{1+\varepsilon}$.  The same two factors compare every
unitarily invariant norm, interpreted through its symmetric gauge
on the singular-value sequence with zeros appended.
\end{proposition}
\begin{proof}
Choose a basis $A_1,\ldots,A_r$ and consider the degree-two polynomial map
\[
 f:\R^r\times\R^k\to\R^a,\qquad
 f(x,v)=\left(\sum_{i=1}^r x_iA_i\right)v.
\]
Zhang--Kileel's theorem, applied with polynomial degree two and
failure probability $1/4$, gives a Gaussian sketch $P$ with the
asserted row count such that
\[
 (1-\varepsilon)\|f(x,v)\|_2^2
 \le\|Pf(x,v)\|_2^2
 \le(1+\varepsilon)\|f(x,v)\|_2^2
 \qquad(x\in\R^r,\ v\in\R^k).
\]
The event has positive probability, so fix one such matrix.  Testing
the quadratic form on every $v$ gives~\eqref{eq:pencil-Loewner-sketch}.
The eigenvalue min--max principle gives the singular-value comparisons;
monotonicity of symmetric gauges on the nonnegative orthant gives
the assertion for all unitarily invariant norms.
\end{proof}

The proposition controls every source direction $Av$.  The dimension
bound in Theorem~\ref{thm:uniform-pencil-products}, by comparison,
depends on the largest stable rank of the entire pencil and controls
mixed Gram products with additive spectral error.  The latter estimate
is what yields the sharp volume profile without an additional
logarithmic loss in the coefficient dimension.

The exponential ambient-size obstruction for direct matrix
representations of $\ell_1^r$ also has a classical derivation.  If
$a\|x\|_1\le\|\sum_i x_iA_i\|_{\op}\le b\|x\|_1$ for square
$D\times D$ matrices, the noncommutative Khintchine inequality
\cite[Appendix~A.2, Theorem~7]{CNW} gives
\[
 ar\le\E\left\|\sum_i\varepsilon_iA_i\right\|_{\op}
 \le Cb\sqrt{r\log(2D)},
\]
where the $\varepsilon_i$ are independent uniform signs.  One can
obtain the displayed bound by using a Schatten exponent of order
$\log(2D)$.  Thus $\log(2D)\ge c r(a/b)^2$.
Corollary~\ref{cor:representation-stable-rank} gives the
volume-based bound for the largest stable rank itself, and applies
to every symmetric body through its outer volume ratio.  Its
positive-part expression retains the whole distortion range.


\section{The upper-range subquotient profile}
The Hilbert-block formula determines the volume from the distribution of the block dimensions. Its strict Schur concavity identifies the largest and smallest values at fixed dimension and block count. Rectangular Schatten blocks have both a Hilbert dimension and a singular-value dimension, and sections and quotients can mix their contributions.

\begin{question}\label{question:upper-Schatten-profile}
For $2<p\le\infty$ and a fixed rectangular block space
$Y_p=(\bigoplus_j S_p^{a_j\times b_j})_p$, what is the sharp order, in every admissible dimension $r$, of
\[
 \sup_{\substack{X\text{ a subquotient of }Y_p\\\dim_{\mathbb R}X=r}}
 \vr(B_X)
\]
as a function of the full block dimensions $(a_j,b_j)$?
\end{question}
Theorem~\ref{thm:Hilbert-block-volume} answers the full-dimensional Hilbert-block case, while Theorem~\ref{thm:Schatten-subquotient-profile} settles the entire lower exponent range. The contact-spectrum bound~\eqref{VSP-eq:full-volume} retains spectral information under arbitrary quotient maps and gives a quantitative input for the remaining upper-range problem.

\end{document}